\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.04in]{geometry}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,tikz,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!30!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Subquadratic value queries for exact submodular minimization},pdfsubject={Working proof of a proposed subquadratic value-query bound}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\newcommand{\E}{\mathbb E}

\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\definecolor{ink}{HTML}{163452}
\definecolor{accent}{HTML}{006C6E}
\definecolor{ember}{HTML}{AE4222}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}

\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\Nav}[1]{\mathcal N\!\left(#1\right)}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\clip}{\operatorname{clip}}

\newcommand{\eps}{\varepsilon}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\rej}{R_{\rm bad}}
\newcommand{\Db}{D_0}
\newcommand{\Ds}{D_*}
\newcommand{\Jb}{J_0}
\newcommand{\Js}{J_*}

\newcommand{\fquot}{f^{\sharp}}
\newcommand{\Fquot}{F^{\sharp}}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\dd}{\,\mathrm d}

\allowdisplaybreaks[2]

\title{\sffamily\bfseries Subquadratic value queries for exact\\ submodular minimization}
\author{Working paper}
\date{13 December 2026}

\begin{document}
\maketitle
\begin{abstract}
\noindent
We propose a bounded-error randomized algorithm that finds an
exact minimizer of a real-valued submodular function on $n$ elements
in $O(n^{1.999999})$ value queries. We allow unrestricted computation
between queries. The argument studies an unknown minimizer under a
finite prior. We bound the slack in a greedy lower bound in two
ways. Signed price samples give an upper bound when queries reveal
little about the minimizer. Sliding one list across a random ordering of another gives
a lower bound in terms of the cost of exchanging elements between
the lists. We show how to measure these costs at many scales while
reusing most of the queries as the posterior changes. A finite
comparison argument removes the prior without assuming a minimum
gap between distinct values.
\end{abstract}

\section{The problem and the model}\label{sec:front}
A value query names $S\subseteq[n]$ and returns $f(S)$ exactly.
The only promise on the fixed table $f:2^{[n]}\to\R$ is
\[
       f(S\cup T)+f(S\cap T)\le f(S)+f(T)
                      \qquad(S,T\subseteq[n]).
\]
We seek any one set of minimum value. Values may be negative,
minimizers need not be unique, and $f(\varnothing)$ is arbitrary.

\medskip
\noindent\textbf{Main claim (Theorem~\ref{closing:result}).}
\emph{For all sufficiently large $n$ a randomized algorithm using
at most $\ceil{n^{2-1/1000000}}$ value queries on every run returns
an exact minimizer with probability at least $2/3$ on every input.}

\medskip
The two quantifiers matter. The cost cap applies even when the
algorithm fails. A single distribution on query trees works for all
legal real inputs of a given size. Trees compare rational affine
forms of answers already obtained. The proof gives a terminating
search for the trees. Appendix~\ref{sec:compile} bounds this
one-time search by doubly exponential time and the number of
arithmetic steps along a stored path by a polynomial.

The exponent saving is small. The question it addresses is whether
a fixed power of $n$ can be saved at all without a bound on the
values, their precision or the size of a minimizer. We first explain
why measuring only a few changes of a greedy order might suffice.
\clearpage

\begingroup
\small
\tableofcontents
\subsection*{How to read the proof}
After the guide, see \S\ref{sec:basics} for the ordering identities
and Lemma~\ref{closing:progress} for their use in the algorithm.
The two estimates it combines are the permutation test in
\S\ref{sec:pressure} and the slack estimate in \S\ref{sec:tilted}.
The last cost table in \S\ref{sec:closing} gives a separate route
through the proof for readers interested in the query count.

\paragraph{Notation.}
Write $P$ for a polylogarithmic factor and $L_n$ for a factor
$n^{o(1)}$. Each may increase a fixed number of times.
Take $k=n^{1/1000}$ and $\rho=k^{1/1000}=n^{1/1000000}$.
Thus $L_n=o(\rho)$ and $\rho^{100}=o(k)$. Round $k$ up
for counts. Auxiliary scales can use powers of two within constant
factors with suitable margins. All estimates hold for sufficiently
large $n$, with the finite initial range handled in \S\ref{sec:transfer}.
\endgroup
\clearpage

\section*{Guide to the proof}
\phantomsection
\addcontentsline{toc}{section}{Guide to the proof}
\label{guide}
\subsection*{What the prices would tell us}
Subtract $f(\varnothing)$ once. For this discussion use a finite
prior on the table. In each possible world choose a minimizer $X$
by the same tie rule, and use $X$ also for its indicator vector.
At the present history let $p=\E X$. A high $p_i$ means that the
unknown optimum probably includes $i$.

Sort the elements by decreasing $p_i$. Starting with the empty
set, add them in that order and let $g_i$ be the increase in $f$
when $i$ is added. The prices $g_i$ vary with the unknown table.
By diminishing returns $g(S)=\sum_{i\in S}g_i\le f(S)$, with equality
at every prefix. For a uniform $t\in[0,1]$ set $S_t=\{i:p_i\ge t\}$.
The Lov\'asz extension at $p$ is
$F(p)=\E_t f(S_t)=g\cdot p$. Consequently, in each world,
\begin{equation}\label{guide:price}
  g\cdot(p-X)=
  \underbrace{F(p)-f(X)}_{\text{loss of a random threshold}}
        +\underbrace{f(X)-g(X)}_{\text{slack of the price bound}} .
\end{equation}
Both terms are nonnegative. If all worlds still possible gave
the same prices, the left side would have expectation zero.
Every threshold set occurring with positive probability would then
minimize every remaining table. More generally, subtract any known
vector $y$ from $g$ on the left before taking expectations. The
expected sum of the two errors is at most $\E\|g-y\|_1$.

A tiny positive loss can still mean a wrong answer. Already
on one element, the two prices $+\epsilon$ and $-\epsilon$ give
opposite unique minimizers. Reading all the prices costs a chain of $n$ queries and
changes the probabilities we just sorted. A chain at each of
order $n$ histories would already exhaust a quadratic budget.
We need both a scale for measuring progress and a way of reusing
earlier chains.

\paragraph{A two-element calculation.}
Suppose the orders $i,j$ and $j,i$ differ by a single adjacent swap
after a prefix $P$. The price of $j$ goes up, and that of $i$ goes
down, by the same nonnegative amount
\[
   c=f(P+i)+f(P+j)-f(P)-f(P+i+j).
\]
The slack on $X$ changes by $c(X_i-X_j)$. Thus an exchange matters
precisely when it carries positive mass and the optimum separates
the pair. For example, take $f(\{i\})=3$, $f(\{j\})=-1$ and
$f(\{i,j\})=0$. The minimizer is $\{j\}$. The price vectors in
coordinates $(i,j)$ are $(3,-3)$ and $(1,-1)$, and the slack
falls from $2$ to $0$. The four entries recover the size of
the change without querying the minimizer as such.

For two lists there may be quadratically many pairs, but their
total exchange mass still costs four calls. Splitting the rectangle
of pairs allows us to sample one pair in logarithmically many
calls. This is how we turn a change of order into a cheap experiment.

\paragraph{What is learned.}
Give the table in the example probability $1/2$, and otherwise
interchange $i$ and $j$. Now $p_i=p_j=1/2$. The empty and full
sets both cost zero in both worlds, so querying them leaves all
probabilities unchanged. For the order $i,j$, the loss of threshold
rounding is $1$ in both worlds. The price slack is $2$ or $0$,
and the left side of \eqref{guide:price} is $3$ or $1$.
One additional query at $\{i\}$ reads the first price and identifies
the world. The proof seeks a quantitative substitute for this
last inference when no single price determines the minimizer.
\clearpage

\subsection*{What forces progress}
Let $q$ stand for the scores actually used to order the labels.
They approximate the current probabilities but remain fixed on
large parts of the order through many observations. For an arbitrary
order $\pi$ the identity behind \eqref{guide:price} becomes
\[
 F(q)-f(X)+\underbrace{f(X)-g^\pi(X)}_{\Delta_\pi}
       =\underbrace{F(q)-g^\pi\cdot q}_{\ell(q,\pi)}
                          +g^\pi\cdot(q-X).
\]
The full argument allows groups of labels to move together. The
prices on such a group have to be distributed among its members
before evaluating $\Delta_\pi$. To replace $q$ by a posterior
mean in the last pairing, we shift individual thresholds by
the estimated probability change on each group. Small gaps kept
clear at group boundaries protect their measured costs. A further
shift along a transport dual bounds the cost of sampling prices
(Lemma~\ref{slabs:comparison}).

Consider the possible experiments at one history. Only one
needs to be performed before updating the probabilities. To
analyze each alternative, average first over its random choices
on a fixed input, then reverse the order and condition on its
transcript. If every short experiment reveals little about $X$,
we obtain two consequences for the same family of orders.
\begin{enumerate}
\item \textbf{Prices bound slack.}
If $Y$ is an observed sample of a price vector then
\[
          \E[Y\cdot(X-p)]=\E[Y\cdot(\E[X\mid Y]-p)] .
\]
A signed sample of size $a$ on $i,j$ tests the change of
$p_i-p_j$ with multiplier $a$. We choose which differences to
sample using the probabilities that the optimum separates the
two labels. This keeps the product small. We use the same idea
within groups, where two members can have large opposite
prices. The proof allows finite precision in the observation of
$Y$ and divides every price by the same measured scale.
\item \textbf{Slack bounds exchange mass.}
Shuffle one list in blocks of labels likely to agree. Slide
a second list across the shuffled blocks, recording in the proof
the slack $D_j$ after passing $j$ blocks. Each difference
$D_{j-1}-D_j$ is a sum of signed exchanges. Its value depends on
the current block and the \emph{set} of earlier blocks. We use
this symmetry to replace the sign of a block by a weighted sum
of signs whose coefficients vary slowly with rank. This preserves
the expected pairing. Summation by parts now
bounds that pairing by the slacks themselves.
Conversely, sampling a single exchange reveals little about
$X$, so the two endpoints still have a substantial chance of
disagreeing. This bounds the same pairing from below.
Section~\ref{sec:pressure} gives the permutation argument.
\end{enumerate}

Let $b'$ denote the expected normalized mass of the measured
exchanges and local widths, and $\Lambda$ the largest expected
normalized slack, with a small floor. We prove
\[
        \Lambda\le P b'+k^{-2},\qquad
        b'\le P\rho^{-1/4}\Lambda .
\]
Thus both quantities are small. The first inequality also
controls the other two terms of the common scale
$\Theta=B+B_{\rm sl}+g_0 A_{\rm tot}+\kappa M$. In order, the
terms measure exchanges, local widths, boundary costs above the
incumbent and a cap on prices. Their ratios to $\Theta$ sum to one. This contradiction forces an
informative test whenever the scale is positive. At zero we
can return an already queried set, subject to the stated error
events.
\clearpage

\subsection*{Where the query saving comes from}
The contradiction concerns a single history. Two costs matter
when applying it over a sequence of histories.

\paragraph{Paying for tests.}
At several scales, we track signed differences of bits likely to
agree, together with a flag $G$ for inputs retained in the
analysis. Their realizations are hidden. The endpoint comparison
uses the posterior mean conditional on $G$. A potential built from the
entropies of these records also accounts for motion of the
probabilities in a dense cluster. After charging for new records
its total expected drop is at most $Pn$. An experiment of
cost $Q$ is profitable if the expected drop exceeds $Q\rho^2/n$.
This pays for at most $Pn^2/\rho^2$ queries in expectation.
The strategy for a prior can search for a profitable experiment
by averaging over possible inputs.

\paragraph{Removing the prior.}
Round the sampling probabilities only after fixing this strategy.
Finitely many comparisons now suffice to determine its behavior
and to tell whether its answer is correct. Give extra weight to
the comparison patterns on which it fails, and repeat with the
new prior. Section~\ref{sec:transfer} shows that a uniform pick
from the resulting list of trees works on every input.

\paragraph{Paying for measurements.}
Repeat the preparation from scratch only when the disagreement
probabilities $d_{ij}=\Prb(X_i\ne X_j)$ change substantially
or when too many small changes accumulate. Between these
restarts, labels with similar probabilities share an ordering
score. We measure many changes of order by their effects on a
much smaller collection of threshold sets. A change in a few
scores requires new measurements only where the old subsets
might change.

The largest term in the final cost table is, up to $n^{o(1)}$,
\[
 \underbrace{n\rho^{3/4}}_{\text{expected epoch starts}}
 \ \cdot\
 \underbrace{n/\rho^2}_{\text{measurements per start}}
       = n^2/\rho^{5/4}.
\]
Sections~\ref{sec:geometry}--\ref{sec:updating} control the
number and locations of changes. Sections~\ref{sec:boost}--\ref{sec:sparse}
bound the cost of preparing and repairing the measurements.
Section~\ref{sec:closing} counts all charges up to the hard stop
at $\ceil{n^2/\rho}$.

\subsection*{Related bounds}
Jiang~\cite[Theorem 1.7(b)]{Jiang} states an $O(n^2\log n)$
query bound. A greedy subgradient may be nonzero at a minimizer,
a distinction discussed in \cite[Remark 6.13]{JLSZ}.
Our smaller subproblems use a direct stopping argument
(Lemma~\ref{basics:centerpoint}). Ene and Nguyen~\cite[Theorem 1]{EN}
give a strongly polynomial randomized algorithm using
$O(n^2\log n)$ queries with high probability.
Subquadratic bounds with other guarantees include the bounded-integer
and additive problems of Chakrabarty et al.~\cite{CLSW}, the additive
algorithm of Axelrod, Liu and Sidford~\cite{ALS}, and the sparse
minimizer algorithm of Graur, Jiang and Sidford~\cite{GJS}.
Chakrabarty et al.~\cite{CGJS} prove a deterministic
$\Omega(n\log n)$ lower bound. The recent manuscript of
Fox~\cite{Fox} proves $\Omega(n\log n)$ expected queries for
bounded-error randomized search, even for checking a prescribed
candidate. A large gap remains between the bounds.
\clearpage

\subsection*{One visit to the algorithm}

\paragraph{What is known.}
For the analysis against a finite prior, imagine a list with one
row for every possible input. Each row contains a table and its
designated minimizer. The strategy knows the list and the weights.
It does not know which row supplies the oracle answers. There are
three ways a quantity can enter the argument.

\begin{itemize}
\item \textbf{Public.} The observed history determines the weights.
The strategy can compute $p_i$ and $d_{ij}$ by summing over rows.
It can also compute probabilities conditional on $G$ by restricting
these sums to the retained rows. It can choose the next test by
calculating its expected benefit over the list.
\item \textbf{Measured.} Evaluations already paid for give expressions
such as the cost of exchanging two blocks. The strategy records
prescribed comparison signs. It can draw proportionally to measured
masses by a sequence of binary choices, recording only the outcomes.
It cannot use an arbitrary real answer as a row identifier.
\item \textbf{Hidden.} The actual $X$, the event $G$ and the price
slack on the true row are used in proofs. A bound conditional on
$G$ must be accompanied by a bound on the probability that the
true row has been discarded.
\end{itemize}

\paragraph{Which tests are compared.}
An epoch fixes a decomposition of the interval of membership
probabilities. In a small well-separated interval, called a treated
slab, the strategy groups labels likely to agree into atoms. It
can measure an order on whole atoms while the minimizer may
still use only part of an atom. The two kinds of price test
account for precisely this distinction.

\begin{center}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Experiment & Quantity controlled & Fresh calls\\
\midrule
One exact slab minimum (\S\ref{sec:hidden})
  & Risk of a split in an improving slab & $O(k^3)$\\
One exchange cell (\S\ref{sec:pressure})
  & Mass of exchanges across two lists & $P$\\
One representative price (\S\ref{sec:exterior})
  & Correlation with representative bits & $P$\\
One pair within a slab (\S\ref{sec:slabs})
  & Local widths hidden by a common score & $L_n k^5$\\
One internal price (\S\ref{sec:tilted})
  & Correlation with differences inside atoms & $P k^4$\\
\bottomrule
\end{tabular}
\end{center}

The first test is available during the initial checks. Once none
of these tests for individual minima pays for itself, the strategy
makes the exclusion in Lemma~\ref{hidden:filter}. The remaining
tests use the current measurements. A zero scale certifies the
incumbent on the retained rows. At positive scale,
Lemma~\ref{closing:progress} guarantees a profitable choice. Executing
one test changes the weights, so the next visit starts with checks
on the records. The initial measurements and their repairs have a
separate budget in \S\ref{sec:closing}.

\paragraph{One exchange in the second test.}
Slide the list $(u,v)$ past $c$ in $(a,b,c,d)$, with singleton tiles.
The two orders have local slacks $D_2$ and $D_3$.
\begin{center}
\begin{tikzpicture}[x=6.6mm,y=6mm, every node/.style={font=\small}]
\foreach \offset/\lab in {0/2,8.8/3}{
  \node[anchor=east] at (\offset-.1,0) {$D_{\lab}$};
  \foreach \i/\letter in {0/a,1/b,5/d}
    \node[draw=ink!65,fill=ink!4,minimum width=6mm,minimum height=6mm]
          at (\offset+.5+\i,0) {$\letter$};
}
\foreach \i/\letter in {2/u,3/v,11.8/u,12.8/v}
  \node[draw=accent,fill=accent!11,minimum width=6mm,minimum height=6mm]
        at (\i+.5,0) {$\letter$};
\foreach \i in {4,10.8}
  \node[draw=ember,fill=ember!12,minimum width=6mm,minimum height=6mm]
        at (\i+.5,0) {$c$};
\draw[->,thick,ink] (6.3,0)--(7.55,0);
\end{tikzpicture}
\end{center}
The difference $D_2-D_3$ sums two signed exchanges. Their prefixes
are $\{a,b\}$ for $(c,u)$ and $\{a,b,u\}$ for $(c,v)$. Reversing
$a,b$ leaves this difference unchanged, even when both slacks change.
This is the symmetry used in \eqref{pressure:identity}.
\clearpage

\section{Prices, mixtures and four-corner queries}\label{sec:basics}

We use $f$ for a submodular function on a finite set $V$ of size at most $n$.
We query and subtract $f(\varnothing)$ once. Thus $f(\varnothing)=0$.
We also use this convention in a minor, where we fix a prefix $P$,
allow elements of a disjoint set $C$, and work with
$f_C(S)=f(P\cup S)-f(P)$, $S\subseteq C$. An element of a quotient
can represent a nonempty set of old elements, called an atom. Atoms
are disjoint. Evaluation on the quotient takes their union, adds
the fixed prefix and uses one original query after normalization.
Both operations preserve submodularity. We write $\fquot,\Fquot$ for a
quotient function and its extension when the distinction matters.

\subsection{The cost of an ordering}
For an order $\pi$ let $P_i$ be the set strictly before $i$, and write
\[
 g_i^\pi=f(P_i+i)-f(P_i),\qquad
 F(z)=\max_\pi g^\pi\cdot z,\qquad z\in\R^V .
\]
We call a coordinate of this greedy vector a price. Write $y(S)=\sum_{i\in S} y_i$.
By diminishing returns, $g^\pi(S)\le f(S)$, with equality at all prefixes
of $\pi$, including $V$. Any such dominated vector $y$ with $y(V)=f(V)$
is a base. Summation by parts proves $y\cdot z\le F(z)$ and shows that
any order sorting $z$ in decreasing order attains equality. In particular,
if $l\le\min_i z_i\le\max_i z_i\le u$, the Lov\'asz extension satisfies
\begin{equation}\label{basics:extension}
 F(z)=l f(V)+\int_l^u f(\{i:z_i\ge t\})\dd t.
\end{equation}
It is convex, sublinear, and its minimum on the unit cube is the
minimum of $f$. We choose a fixed tie rule unless a stable sort or a
particular maximizing order is specified. If $y$ is a base, $f-y$
is a nonnegative submodular function vanishing at both endpoints.
Its extension is $F(z)-y\cdot z$.

The symmetric width of a cut $S$ and the maximum symmetric width are
\[
 D_f(S)=f(S)+f(V\setminus S)-f(V),\qquad D_f^{\max}=\max_S D_f(S).
\]
The width is the range of $g^\pi(S)$ over all orders, by placing $S$
first and last. It follows that
$\max_{\pi,\sigma}\|g^\pi-g^\sigma\|_1=2D_f^{\max}$.
The same bound holds between any two bases. At a center $q$ define
\[
 \ell(q,\pi)=F(q)-g^\pi\cdot q,\qquad
 J_q(v)=F(q+v)+F(q-v)-2F(q).
\]
Both quantities are nonnegative. They are invariant under adding a
constant vector to $q$, and $J_q$ is invariant under adding a constant
vector to $v$. If $g=g^q$ is a chosen greedy vector at $q$, the two
nonnegative residuals $(F-g)(q\pm v)$ sum to $J_q(v)$, where a vector
subtracted from a function denotes its linear form.

Consider disjoint consecutive intervals $C$ of an order $\pi$. Use
as prefix in each minor the entire preceding set. Then
\begin{equation}\label{basics:local}
 \sum_C \big(F_C(z|_C)-g^\pi|_C\cdot z|_C\big)
 \le F(z)-g^\pi\cdot z .
\end{equation}
Indeed the left side is the improvement from sorting within the
intervals. In particular this applies to $z=\ind_X$ for an arbitrary
set $X$. It also bounds the sum of the restrictions' symmetric widths
on a \emph{common} cut by the global width, by using both the cut and
its complement. In general a sum of maxima over intervals can be
bounded by choosing their maximizing cuts simultaneously.

\paragraph{Splitting the slack.}
A version on individual labels allows an atom to be only partly
selected. Group an ordered partition into atoms $C$ into consecutive
blocks $I$. For either kind of part $A$, let
$h_A(X)=f(P_A\cup(X\cap A))-f(P_A)$, using the full preceding
set $P_A$. Choose any base $b_C$ of each atom minor. Then
\begin{equation}\label{basics:parts}
 \sum_C b_C(X\cap C)\ \le\ \sum_C h_C(X)\
       \le\ \sum_I h_I(X)\ \le\ f(X).
\end{equation}
The first inequality is domination. The next two hold separately
within each block and then on the whole set. Adding only the
selected parts of earlier atoms or blocks can only increase the
next marginal. Thus refining a block splits its slack into
nonnegative terms, even when $X$ cuts through many atoms.

\subsection{Moving a block}

\begin{lemma}[Querying a rectangle]\label{basics:grid}
For disjoint $P,U,V'$ put
\[
 \Delta^P(U,V')=f(P\cup U)+f(P\cup V')-f(P)-f(P\cup U\cup V').
\]
It is nonnegative and, at a fixed prefix, nondecreasing in either
side. Splitting either side into consecutive parts adds their masses,
using earlier parts in the prefix of each later part. For given orders
of $U,V'$, the resulting grid of singleton masses $c_{ij}$ has the
following properties.
\begin{enumerate}
\item Every contiguous subrectangle has a four-query mass. One can
sample a cell proportionally to mass in $O(\log(2n))$ queries, returning
zero at zero total. The sampled cell can be further split in this way
when either endpoint is an atom.
\item Interleaving the sides without changing their internal orders,
starting from $U$ then $V'$, changes the greedy vector by
\[
 \sum_{i\in U,\ j\in V':\, j\text{ moved before }i} c_{ij}(e_j-e_i).
\]
In particular stable promotion of a set $S$ to the front of an order
moves mass $f(S)-g^\pi(S)$ into $S$. This is at most $D_f(S)$.
\item For simultaneous stable separations on disjoint intervals
of an order, a single grid of the entire cut suffices. Retain cells only
when the two endpoints are in the same affected interval and form
one of the required comparisons.
\end{enumerate}
\end{lemma}
\begin{proof}
Splitting telescopes directly, and gives monotonicity by ordering
new labels last. The prefix for $c_{ij}$ consists of $P$ and the two
strict side prefixes. A subrectangle uses its two earlier prefixes
in the same manner. Binary subdivision with probabilities given by the
two child masses proves the sampling assertion. The adjacent exchange
of $i,j$ changes exactly two prices, by the displayed signed amount.
In a stable interleaving each inverted pair passes once at precisely
the given prefix. The promotion mass is the gain on $S$, now a prefix.
For the full grid take the induced orders on the two sides. At endpoints
in the same interval the union of preceding side prefixes includes all
earlier intervals and no later element, giving exactly the local prefix.
\end{proof}

We also use the order of magnitude of the number of \emph{layers}
in a stable sort. A layer consists of exchanges of adjacent blocks
on disjoint consecutive intervals. Any stable sort can be done in
$O(\log^2(2n))$ such layers exchanging only inverted pairs. Sort the
two halves in parallel. Split their combined target ranks at the
median and exchange the late suffix of the first half with the early
prefix of the second. Merge recursively in parallel within each
of the two rank intervals. Each merge takes $O(\log(2n))$ layers, and
there are logarithmically many merge levels. Resolve equal target keys
by the starting order.

\subsection{Transport norms}

\begin{lemma}\label{basics:transport}
Let $D$ be a pseudometric on a finite set $V$. For $\sum_i y_i=0$,
\[
 W_D(y)=\max_{|z_i-z_j|\le D_{ij}} z\cdot y
\]
equals the minimum cost of transporting the negative part to the
positive part of $y$, at cost $D_{ij}$ per unit. For any $y$ one can
append a dummy of price $-\sum_i y_i$, obtaining $\widetilde y$.
With dummy edge lengths $\rho_i\ge0$, denote the shortest path
pseudometric after adjoining the dummy by $\bar D$. Then
\[
 W_{\bar D}(\widetilde y)=
 \max\{z\cdot y:\ |z_i|\le\rho_i,\ |z_i-z_j|\le D_{ij}\}.
\]
\end{lemma}
\begin{proof}
For no labels both values are zero. Otherwise use the minimum
cost flow linear program with balance equations and
all directed edges of cost $D$. The balances sum to zero, so
matching supplies to demands gives a feasible flow. Costs are
nonnegative. The zero potential is feasible, and fixing any one
potential to zero leaves a compact dual polytope. Thus both optima
are attained and agree by finite linear programming duality. Remove cycles and
shorten paths by the triangle inequality. In the augmented graph fix
the dummy potential to zero. Edge constraints imply all shortest path
constraints and conversely.
\end{proof}

For a family of greedy vectors write
$\mathcal W_D(f)=\max_{\pi,\sigma}W_D(g^\pi-g^\sigma)$ for its
diameter when all orders are allowed. Equivalently this is the maximum
of $F(z)+F(-z)$ over $1$-Lipschitz functions for $D$.
We repeatedly use that arbitrary changes of orders inside disjoint
intervals preserve their totals. Thus each difference can be
transported inside its own interval. An upper bound on the sum of
these local costs can be stronger than a bound on their global sum
measured after cancellation.

\subsection{A small exact subroutine}

We only solve exact subproblems on small sets of labels. A cubic
bound is enough, so we give a direct argument that works at ties.

\begin{lemma}\label{basics:centerpoint}
On $k$ labels one can find an exact minimizer in at most
$(k+1)(k^2+1)$ queries. All tests are signs of integer linear
combinations of the queried values.
\end{lemma}
\begin{proof}
Maintain a set $C$ of candidate indicator vectors, initially the
whole binary cube. Call $D\subseteq C$ large if
$(k+1)|D|>k|C|$. As long as $C$ is nonempty, take a point $z$
in the convex hull of every large $D$. Indeed any collection of at most
$k+1$ large sets has a common candidate, since each omits fewer than
$|C|/(k+1)$ points. Helly's theorem gives the claim for their
convex hulls. The constraints are rational in barycentric
coordinates and can be solved by elimination.

Query the $k+1$ prefixes in decreasing order of $z$, keeping
the best set queried so far. Let $m$ be the smallest value on
this chain and $g$ its greedy prices. Retain just
\[
            C'=\{x\in C:f(\varnothing)+g\cdot x<m\}.
\]
Every candidate strictly better than the recorded best survives,
by the base inequalities. On the other hand,
$f(\varnothing)+g\cdot z\ge m$, since it is an average of
the chain's values. The open halfspace defining $C'$ excludes
$z$, so $C'$ cannot be large. For $k>0$ the number of remaining
candidates falls by at least half every $k$ rounds, since
$(1+1/k)^k\ge2$. After $k^2$ rounds at most one remains.
One further chain empties the family. This also covers $k=0$.
The best queried set must now be optimal.

For completeness, the finite Helly assertion follows by taking
a minimal family of convex sets with empty intersection and,
for each member, a point in all the others. If there are more
than $k+1$ points, split an affine dependence into its positive
and negative parts and normalize. The resulting convex
combinations have disjoint supports and the same value.
Each set contains at least one whole support, a contradiction.
\end{proof}

\section{From a posterior argument to finite query trees}\label{sec:transfer}

We use finite priors on genuine real tables. This alone would
not justify a worst-case conclusion. For example, on a finite
list of inputs an algorithm might recognize the input from one
exact number. We specify in advance which information the strategy
is allowed to retain.

\subsection{A finite observation rule}
Fix $n$. Choose two finite lists, independent of the prior.
After querying some entries we retain every listed sign
supported on those entries, including signs combining old and new
answers. We also allow a second operation on the measured entries.
\begin{enumerate}
\item Read the sign of a rational affine form.
\item Request a bit with probability $A/B$ of being one, for a
listed pair of rational affine forms with $0\le A\le B$ and
$B>0$. Use zero on invalid arguments. Keep the implementing
uniform random variable private and record only the bit.
\end{enumerate}
We call the second operation a \emph{ratio coin}. A measured
quantity is an expression in entries already queried. Its exact
magnitude need not be known from the recorded history. A public
quantity is a function of the history and prior. The strategy
may also use randomness independent of the table. Conditional on
the finite history such randomness merely mixes the available
decisions. For fixed $n$ all numbers of queries, coins and
decisions are bounded. We place no efficiency requirement on
the calculation of a policy for a prior.

\begin{lemma}[Finite transfer]\label{transfer:tree}
Suppose that for every finite prior there is a strategy with
the same observation lists, using at most $d$ queries and $H$
ratio coins on every path, with average success at least $4/5$.
Then one uniform distribution on a power-of-two list of deterministic
trees of depth at most $d$ succeeds with probability at least $2/3$
on every input. Depth counts queries only. The trees use only
rational affine sign comparisons and can be found by a terminating
search given $n,d$.
\end{lemma}
\begin{proof}
Take $\delta=2^{-r}<1/(100(H+1))$ with $r$ a positive integer. Form a full signature of
the table from the listed signs, all pairwise comparisons of
entries, and the signs of $B$ and $A-j\delta B$ for every listed
coin and integer $0\le j\le1/\delta$. Select one legal representative
of every realizable signature.

For any weights on these representatives take the strategy for
the resulting prior. Keep its decisions after each history and
round its coin probabilities down to multiples of $\delta$.
Couple the two runs up to their first different bit. The probability
of any discrepancy is at most $H\delta$. In particular the new
policy still succeeds with weighted probability greater than $3/4$.
The extra comparisons implement the rounded coins only. We do
not recompute a posterior or a policy after this rounding.
Fix all randomness by averaging. The resulting tree sees only
the signs supported on entries it has queried, and has weighted
error at most $1/4$.

For completeness, give each of the $m$ representatives weight one.
Repeatedly choose such a tree and double the weights of its errors.
After $k$ rounds the total weight is at most $m(5/4)^k$.
A representative missed on more than a third of the rounds has
weight greater than $2^{k/3}$. This is impossible for any
power of two $k$ with
\[
                 (128/125)^k>m^3 .
\]
Uniform choice among these $k$ trees works on representatives,
hence throughout their signatures. In fact both the path and
the validity of its answer are constant on each signature.

Finally enumerate finite lists of trees of the stated form.
Failure on some legal input reduces to finitely many rational
linear feasibility problems, including strict inequalities.
Eliminate variables by comparing lower with upper bounds, keeping
strictness when either bound is strict. The search needs no
oracle calls and need not find the prior policies or even the
original observation lists.
\end{proof}

\subsection{Which measurements enter the lists}\label{transfer:ratios}
In the constructions below we use the following conventions.
\begin{itemize}
\item Include the signs for zero tests, ties, ordering, comparisons
of costs and all discrete choices involving the answers. At fixed
$n$ there are only finitely many minors, prefixes, orders and
binary candidate sets in Lemma~\ref{basics:centerpoint}. A price,
width, absolute value or selected maximum is affine on each
branch. The same rule applies to the comparison of a new
slab minimum with an incumbent measured earlier.
\item Only coefficients in measured expressions require a fixed
finite range. Use the prescribed dyadic grids for scores, mesh
sizes, shifts and activation probabilities. Geometric upper and
lower estimates used as multipliers can be taken dyadic at their
indicated scales. The positive distance floors allow fixed meshes
for metric estimates, as in \S\ref{sec:boost}. Integrals of step
functions used as measurements have rational breakpoints in these
grids. A continuous random choice used solely to specify an order
or a discrete pattern can use its induced finite distribution.
For a lookup in an earlier table, refine jointly by the old
and new breakpoints. Within a constant-density interval already
chosen by its prescribed mass, select a subinterval proportionally
to its length and take an interior point. Posterior probabilities
and calculations used only to choose among the available actions
need no rounding.
\item To select proportionally to nonnegative measured affine masses,
use successive ratio coins, dividing each mass by the remaining
total. At zero total use a separate rule. This implements exact
sampling even at arbitrarily small positive scales. The calculation
in \S\ref{sec:pilot} explains how signed samples can retain affine
coefficients through nested choices.
\item For a bounded measured ratio $A/B$ include signs of $B$ and
$A-tB$ on a sufficiently fine rational grid of $t$. Test zero
exactly. Apply this rule afresh to each new denominator. Dividing
two previously rounded values could lose all precision.
\end{itemize}
When a probe returns a signed estimate, it specifies the sampled
locations and an expression in measured values. The proof can
use the exact value of this expression. Subsequent decisions
use only the listed observations, including the signs that
locate bounded ratios to the following precision.

\paragraph{Two grids with different roles.}
Before choosing a prior, list the measured expressions for
\emph{all} admissible discrete settings, including ones the
strategy will never select. For every normalized reading $A/B$
needed to estimate a correlation, include signs of $A-tB$ on
$[-n^{10},n^{10}]$ at spacing $n^{-202}$, with the exact zero
tests. We use the reading only where its stated bound holds.
For at most $n+1$ coordinates this gives total $\ell_1$ oscillation
at most $\varpi=n^{-200}$ on every recorded history. The signs
are read as soon as their entries are available. They never
become new multipliers on oracle values. Thus finer observations
can change the posterior and the next choice without requiring
a new list. No absolute mesh on the range of $f$ is needed.

The common denominator $\Theta$ used later is frozen at the
start of the probe, even if a query improves the incumbent.
Lemma~\ref{tilted:finite} and the sample caps justify the range
above before any correlation estimate is applied. In contrast,
the coin grid in Lemma~\ref{transfer:tree} is used only to
implement a policy whose decisions are already fixed. Its extra
signs never enter a posterior.

\subsection{Conditioning on what was recorded}
At a particular recorded history the posterior can be written
explicitly. Discard prior atoms inconsistent with a listed sign
or a recorded virtual outcome. On the implemented path we
substitute success for each such outcome. For each remaining table $f$ its
weight is proportional to
\[
 \Prb_{\rm prior}(f)\,
          \prod_{r:\,b_r=1}p_r(f)\prod_{r:\,b_r=0}(1-p_r(f)),
\]
where $b_r$ is the recorded bit and $p_r(f)$ its probability of
one at that node. Independent choices have common likelihood
factors. A latent event is imposed only
for the conditional calculations explicitly using it.

A convenient rule avoids treating a measured coefficient as public.
Let $T$ be a transcript and suppose $Z$ has oscillation at most
$\varpi$ on each fiber of $T$. If $\|W\|_\infty\le K$, then
\begin{equation}\label{transfer:proxy}
 \left|\E[Z\cdot W]-\E[Z\cdot\E(W\mid T)]\right|
                   \le K\varpi .
\end{equation}
Indeed, redraw $Z'$ independently from its conditional law given
$T$. The difference is $\E[(Z-Z')\cdot W]$. This proof also
works inside a fixed conditional law. For a scalar $Z$ almost
constant before a test, it gives
$|\E[ZW]-\E Z\,\E W|\le K\varpi$.
We shall use the notation
\[
             [A]=A/\Theta,\qquad
             \Nav{A}=\E_G\left(A/\Theta\right)
\]
at a fixed history with a positive measured scale. All divisions
are on the same input. The expectation uses the retained law
defined in \S\ref{sec:conditional}.

We only need to test profitability among finite policies with a
prescribed query allowance and a fixed polynomial bound on
ratio coins per test. Take that bound large enough for every experiment below,
including all truncated repetitions, at the fixed $n$. Each probe
uses finitely many choices among the lists just described. Hence
there are finitely many policies once the independent tape is
fixed. If none is profitable, the same non-strict gain bound holds
for each proposed experiment with its independent tape retained,
by averaging over that tape. The uniforms inside ratio coins
remain unrecorded. The latent variables in the potential are held
fixed during this comparison. Pay separately for changes in those
variables. A positive allowance is charged even for a test that
uses only old answers.

The procedure stops at a polynomial horizon, so the bound on
coins per test together with the finite preparations gives a
common $H$ in Lemma~\ref{transfer:tree}. Histories of probability
zero take a default action. The finite initial range of $n$ below
the asymptotic estimates can use one query per entry of the table.
A sufficiently large fixed threshold can be hard-coded. Appendix~\ref{sec:compile} gives a time bound for a finite
search that avoids computing the policies for priors.

\section{What a short list of width measurements controls}\label{sec:support}

A public coordinate is a real function on the labels. In applications
we measure centered widths on a list of such coordinates. The cost of
measuring a width depends on the number of \emph{distinct} scores.
We want to use coarse coordinates for measurement and finer, smoother
ones when perturbing a greedy order. The next comparison permits just
this. It is one-sided in the metric hypothesis.

\begin{lemma}[Comparison at a prescribed center]\label{support:comparison}
Let $v^1,\ldots,v^N$ be coordinates and $D$ a pseudometric on at most
$n$ labels, with
\[
 D_{ij}\le C\max_a |v_i^a-v_j^a|,\qquad C,N\ge1.
\]
Put $\beta=1/(3CN)$. If a base $g$ maximizes at $q$ and
$\Lip_D u\le\beta$, then
\[
 (F-g)(q+u)\le J_q(u)\le \frac1N\sum_{a=1}^N J_q(v^a).
\]
The same assertion holds in any minor, with its own center and
maximizing base. It needs no bound on the aspect ratio of $D$ or
on the Lipschitz constants of the measured coordinates.
\end{lemma}

\begin{proof}
The two nonnegative values of $F-g$ at $q\pm u$ sum to $J_q(u)$.
For the second inequality put $H(z)=J_q(z)$. It is convex, even
and invariant under constant shifts. We compare averages of $H$
over two linear images of a sphere.

Put $w^a=v^a/\sqrt N$ and $v=3\sqrt N\,u$. For each pair of labels,
\[
       (v_i-v_j)^2\le\sum_a(w_i^a-w_j^a)^2.
\]
Smooth $H$ by convolution with a smooth probability density
supported in a ball of radius $\epsilon$. Since $H$ is Lipschitz,
$H_\epsilon$ converges uniformly to $H$. The threshold formula
\eqref{basics:extension} gives lattice submodularity on real
vectors. Smoothing preserves this property and constant-shift
invariance. Thus the Hessian has nonpositive off-diagonal entries
and zero row sums. Writing $\partial_v$ for a directional derivative,
\[
 \sum_a\partial_{w^a}^2 H_\epsilon-\partial_v^2 H_\epsilon
 =\sum_{i<j}(-\partial_{ij}H_\epsilon)
 \left(\sum_a(w_i^a-w_j^a)^2-(v_i-v_j)^2\right)\ge0.
\]

Let $d=N+1$. Take $Z$ uniform on the unit sphere of $\R^d$ and $T$
uniform in the unit ball. For smooth $r$ the divergence theorem gives
\[
       \E[Z_k r(Z)]=d^{-1}\E[\partial_k r(T)] .
\]
Indeed $Z_k$ is the $k$th component of the outward normal and the
surface area is $d$ times the volume. Set
\[
 A_t z=\sqrt t\sum_{a=1}^N z_a w^a+\sqrt{1-t}\,z_d v,\qquad
 I(t)=\E H_\epsilon(A_t Z).
\]
Differentiate for $0<t<1$ and apply the identity to each directional
derivative. The result is
\[
 I'(t)=\frac1{2d}\E\left[
   \left(\sum_a\partial_{w^a}^2-\partial_v^2\right)
                        H_\epsilon(A_t T)\right]\ge0.
\]
All differentiations are on compact sets away from the two endpoints.
By continuity $I(0)\le I(1)$. Let $\epsilon$ decrease to zero.

Write $m=\E|Z_d|$. Evenness and Jensen's inequality give
\[
 H(mv)\le\E H(Z_d v)
       \le \E H\Big(\sum_a Z_a w^a\Big)
       \le \frac{m}{\sqrt N}\sum_a H(v^a).
\]
For the last step, $\sum_a|Z_a|/\sqrt N\le1$, so the argument is
a convex combination of $0$ and the signed $v^a$, with mean
weight $m/\sqrt N$ on each direction. Here $H(0)=0$.

By symmetry $\E Z_d^2=1/d$, and the same divergence identity gives
$\E Z_d^4=3\E T_d^2/d\le3/d^2$. H\"older's inequality yields
$m\ge(\E Z_d^2)^{3/2}/(\E Z_d^4)^{1/2}\ge1/\sqrt{3d}$,
while $m\le1/\sqrt d$. Thus $3m\sqrt N\ge1$.
Convexity and $J_q(0)=0$ give $J_q(u)\le J_q(mv)$, as claimed.
\end{proof}

Write $B=\sum_a J_q(v^a)$.
For $N,C\le P$, in the notation of this paper, $\beta^{-1}\le P$.
We may reduce $\beta$ further. Testing the lemma against any base
$y$ gives
\begin{equation}\label{support:test}
 \beta W_D(y-g)\le B+\ell(q,y),
 \qquad \ell(q,y)=F(q)-y\cdot q .
\end{equation}
In particular if $q'=q+u$ with $\Lip_D u\le\alpha\le\beta/4$ and
$x$ maximizes at $q'$, then
\begin{equation}\label{support:shift}
 \begin{aligned}
  \ell(q,x)&\le \alpha W_D(x-g),&
   \beta W_D(x-g)&\le 2B,\\
  (\beta-\alpha)W_D(y-x)&\le 4B+\ell(q',y).
 \end{aligned}
\end{equation}
Indeed $\ell(q,y)\le\ell(q,x)+\ell(q',y)+\alpha W_D(y-x)$, and
one applies the triangle inequality. These estimates allow all tie
choices, including changes of the tie rule between two probes.

\begin{lemma}[Layers and local comparisons]\label{support:layers}
Assume $C,N\le P$ in Lemma~\ref{support:comparison}. Let $\pi'$ be
obtained from $\pi$ by changing the orders inside disjoint consecutive
intervals $I$. Then
\begin{align}
 \sum_I B_I&\le B+2N\ell(q,\pi),\qquad
 B_I=\sum_a J_{q|_I}^{\,I}(v^a|_I),\label{support:locals}\\
 \sum_I W_{D|_I}\big((g^{\pi'}-g^\pi)|_I\big)
   &\le P\big(B+\ell(q,\pi)+\ell(q,\pi')\big).\label{support:layers2}
\end{align}
Here the superscript $I$ denotes the corresponding minor.
Consider next a stable sort into ordered classes for which
\begin{equation}\label{support:sort}
 i\text{ in a strictly earlier target class than }j
      \quad\Longrightarrow\quad q_j-q_i\le \alpha D_{ij}.
\end{equation}
It suffices to impose \eqref{support:sort} on pairs whose order
actually changes from the starting order $\sigma$.
For a sufficiently small inverse polylogarithm $\alpha$, the layered
sort of \S\ref{sec:basics} starting from $\sigma$ has total cost at most
$P(B+\ell(q,\sigma))$ in the left side of \eqref{support:layers2}
summed over all layers. Every intermediate loss satisfies the same
bound.
\end{lemma}

\begin{proof}
Replace the local maximizer at $q$ in each pair of residuals by the
starting order, increasing their sum. Use \eqref{basics:local} on both
signs, proving \eqref{support:locals}. Apply \eqref{support:test} in
every minor to both orders. The local losses sum to at most the
corresponding global losses by \eqref{basics:local}. This proves
\eqref{support:layers2} by the triangle inequality.
In a block exchange the positive part of the price change is on the
entering side and the negative part is on the receding side, by
Lemma~\ref{basics:grid}. A minimum transport between them loses at most
$\alpha$ times its cost in $q$-score, by \eqref{support:sort}, even
if this transport differs from the actual cell transport.
Let $U$ denote total cost and $M$ the maximum loss. There are
$O(\log^2(2n))$ layers, so $U\le P(B+2M)$ and
$M\le\ell(q,\sigma)+\alpha U$. Choose $\alpha$ to absorb the last
term after substitution.
\end{proof}

\section{Sampling signed prices}\label{sec:pilot}

In a normalized minor on $N\le n$ labels fix a public reference
order $\pi$ and write $y=g^\pi$ for its greedy vector.
Put $D=D_f^{\max}$, $Y=\|y\|_1$ and $M_*=Y+2D$. Every greedy
vector has norm at most $M_*$. Throughout, $P$ denotes factors
polynomial in $\log(2n)$, allowed to depend on the desired accuracy
exponent $C>0$. Calibration probabilities are for each fixed input.

\subsection{An absolute sample}

\paragraph{Averaging on a Boolean interval.}
Let $h$ be submodular, $I\subseteq Y\subseteq U$, and
$\bar Y=I\cup(U\setminus Y)$. For a uniform set $Z$ between
$I$ and $U$,
\begin{equation}\label{pilot:four}
      4\E h(Z)\ \ge\ h(I)+h(Y)+h(\bar Y)+h(U).
\end{equation}
To see this, pair the random subset of $Y\setminus I$ with
its complement in that block, fixing the other bits. Their
intersection and union set the whole block to zero and one.
By submodularity this replacement can only lower the average.
Repeat on $U\setminus Y$. The four remaining choices give
\eqref{pilot:four}.

\begin{lemma}\label{pilot:width}
With $P$ calls one obtains $D\le L_D\le 4D$ except with probability
at most $n^{-C}$. Always $0\le L_D\le4D$.
\end{lemma}
\begin{proof}
The width of a cut is itself submodular and symmetric.
Use \eqref{pilot:four} on the whole cube at a maximizing cut.
The four corner values are $0,D,D,0$. Thus a uniform cut has
mean width at least $D/2$ and reaches $D/4$ with probability
at least $1/3$. Take four times the maximum of
$O_C(\log(2n))$ independent draws.
\end{proof}

\begin{lemma}\label{pilot:absolute}
With $P$ calls one obtains a measured $M$ with
$M_*\le M\le P M_*$ except with probability at most $n^{-C}$.
On valid calibration a fresh sample $Z$ using $P$ calls satisfies
\[
    \|\E Z-y\|_1\le n^{-C}M.
\]
It is zero or a single signed coordinate of the true sign and
fixed magnitude $C_{\rm abs}=P M$. The size bound holds on every path.
\end{lemma}
\begin{proof}
Ignore the empty case. Assign labels independently to $m$ uniform
buckets $B_i\in\{1,\ldots,m\}$. Let $v$ be greedy in bucket order,
breaking ties by fixed index. Every contiguous part of a bucket has
sum available in two calls. For any fixed $i$, forcing it first or
last gives two greedy vectors independent of $B_i$ that bracket all
$v_j$, $j\ne i$, by diminishing returns. Thus
\begin{equation}\label{pilot:bucket}
 \E\sum_{j\ne i:\,B_j=B_i}|v_j|\le 2M_*/m.
\end{equation}
If $|y_i|\ge b$, $d_i=|v_i-y_i|\le b/4$ and the sum on the left
before averaging is at most $b/4$, the absolute bucket sum is at
least $b/2$. Binary search by larger absolute half-sum recovers $i$.

\paragraph{Calibration.}
Put $L=\ceil{\log_2(2n)}$. For each dyadic $1\le u\le N$ make
$1024L$ independent trials at $m=128Lu$, reading the sum $S$ in
one independent uniform bucket. Let $B$ be the largest $m|S|$
seen. Since $\E[m|S|]\le M_*$, $\E B\le1024L^2 M_*$.

If $Y>0$ and $D\le Y/(64L)$, dyadic grouping gives a rank $u$
whose $u$th largest absolute price $b$ has $ub\ge Y/L$. Among
the first $u$, at most $8D/b\le u/8$ have $d_i>b/4$ in any
trial. For each of the $u$ the other absolute mass exceeds $b/4$
with probability at most $8M_*/(mb)\le1/8$ by \eqref{pilot:bucket}.
Hence in expectation at least $3u/4$ meet both good conditions.
These occupy distinct buckets, so a trial gives $m|S|\ge64Y$
with probability at least $3/(512L)$. Consequently
$B+(64L+2)L_D$ reaches $M_*$ with probability above $.99$ given
a valid independent width record, including the large-$D$ case.
Markov's inequality gives the upper bound $P M_*$ with probability
at least $.99$. Use a median over $O_C(\log(2n))$ independent
blocks to obtain $M$.

\paragraph{Sampling.}
Assume $M\ge M_*>0$. Choose a uniform $j=1,\ldots,J$ with
$J=\ceil{(C+5)L}$ and draw the bucket order with
$b=M2^{-j}$, $m=128L2^j$. Choose fairly between the following
experiments. In either case require $b<|y_i|\le2b$, testing only
at the proposed coordinate.
\begin{enumerate}
\item Search a uniform bucket as above, failing if empty.
Require $d_i\le b/4$.
\item Stably sort the reference order into the bucket order by
promoting rank bits, least significant first. Use the ranks
$0,\ldots,N-1$ after breaking bucket ties. These fit in $L$ bits
even when $m$ is larger than $2^L$. At each of $L$ passes
use the full cut grid of Lemma~\ref{basics:grid}. Let $H_i$ be the
total mass incident to $i$ over the passes. Then $H_i\ge d_i$,
since the actual changes use a subset of the cells. Propose $i$
with probability $H_i/(2LM)$ by choosing a uniform pass, proceeding
with probability its cut width divided by $M$, sampling a full-grid
cell and taking a fair endpoint. Read $H_i$ by four-corner sums at
this endpoint. Require $d_i>b/4$ and thin by $2LM/(m H_i)\le1$.
\end{enumerate}
For $i$ in the selected scale let $\gamma_i$ be the probability
over assignments that $d_i\le b/4$ and search in its own bucket
fails to recover it. By \eqref{pilot:bucket},
$\gamma_i\le8M_*/(mb)\le1/16$. On assignments outside this event,
exactly one experiment can give $i$, with probability $1/m$ in
that experiment. On the event both fail at $i$.
Thus the overall probability, including scale, is
$(1-\gamma_i)/(2Jm)$.

On success at $i$, test the event defining $\gamma_i$ independently
until its first failure, counting that trial, with a limit of $J$
trials. For the count $N_i$ return $z e_i$ with $z=2Jm y_i N_i$.
Since $\E N_i=\sum_{a=0}^{J-1}\gamma_i^a$, the mean on each
covered coordinate is $y_i(1-\gamma_i^J)$. Omitted mass is at
most $nM2^{-J}$, proving the bias claim. Finally $|z|\le
C_{\rm abs}=512 L J^2 M$. Return $\sgn(z) C_{\rm abs}e_i$ with
probability $|z|/C_{\rm abs}$, zero otherwise. All tests use
affine signs and ratio coins. At $M=0$, on a failed proposal or
an invalid probability, return zero.
\end{proof}

\subsection{An envelope for arbitrary orders}

\begin{lemma}[Separating coordinates]\label{pilot:separate}
On a finite pseudometric space of at most $2n$ points there is a
list of $O(\log^2(2n))$ distance-to-set functions, each $1$-Lipschitz,
such that for every pair some function separates it by at least its
distance divided by $O(\log(2n))$. There is also a list of this size
with values clipped to $[0,h]$ separating every pair at distance
at least $h/2$ by $h/O(\log(2n))$.
\end{lemma}
\begin{proof}
For a pair at distance $d>0$ set $a=d$ in the first case and $a=h$
in the second. At the radii $ja/(16l)$, $0\le j\le l$,
$l=\ceil{\log_2(2n)}+1$, look at the larger of the two ball sizes.
For some consecutive radii the larger size goes from $m$ to at most
$2m$. Include points independently with dyadic probability between
$1/(4m)$ and $1/(2m)$. With constant probability we hit the larger
inner ball and miss the other outer ball, which are disjoint.
Distance to the selected subset separates the pair as claimed, even
after clipping in the second case. Take $O(\log(2n))$ independent
trials at each of the logarithmically many possible probabilities and
use a union bound. Discard empty sets. A successful list can be found
by finite public search. Reflections about $h/2$ give both orientations
in the clipped version.
\end{proof}

\begin{lemma}[Simultaneous transport sampler]\label{pilot:transport}
Partition the labels of a normalized minor into tiles. Let $Q$ send
each unit vector to that of its tile representative and $f_Q$ be the
quotient. Give the representatives a metric $D$ of polynomial aspect
ratio. With $P$ queries one obtains a measured cap $M_D$ which, except
with probability $n^{-C}$, satisfies
\[
 M_D\le P\,\mathcal W_D(f_Q).
\]
On every calibration and for arbitrary two specified actual orders,
including interleavings, a fresh sample using $P$ queries has mean
$Q(g^\pi-g^\sigma)$. It is a signed pair $\lambda(e_i-e_j)$ with
$|\lambda|D_{ij}\le M_D$. If the orders agree within each tile the
actual endpoints may be returned instead, giving mean
$g^\pi-g^\sigma$ and paying distance between their representatives.
The same calibration applies to all order pairs. A one-tile projection
has zero difference.
\end{lemma}
\begin{proof}
Return zero with zero cap if there is at most one tile.
Otherwise rescale by a power of two to put the diameter in
$[1/2,1]$ and restore the factor in the cap at the end.
In the applications all positive distances lie between
$n^{-O(1)}$ and $n^{O(1)}$, so the scaling exponent ranges over
a fixed finite set for each $n$. Take separating coordinates $z^a$ as
above, rounding down on a dyadic mesh smaller than the minimum
distance divided by a large multiple of $\log(2n)$, and divide by
two. They are still $1$-Lipschitz and separate within a logarithmic
factor. For each coordinate use nested dyadic intervals with common
random origin, starting with $[-U,2-U)$ for uniform $U\in[0,1)$.
At parent length $s=2,1,1/2,\dots$ let $A_{as}$ be the union of the
left children over all parents at this level. Process all coordinates
at each level. Stop once every pair of distinct representatives has
separated in at least one coordinate. $O(\log(2n))$ levels suffice.
In this proof sets of representatives denote unions of tiles.
Read
\[
 H=\sum_{a,s}sD_f(A_{as}).
\]
For each coordinate the symmetric width of a union of alternating
intervals is bounded by the sum of the symmetric widths of the
thresholds at their boundaries. Indeed $D_f$ is symmetric submodular,
so $D_f(A\setminus B)+D_f(B\setminus A)\le D_f(A)+D_f(B)$ by
submodularity on $A,V\setminus B$, and disjoint unions cost at most
the sum. Thus symmetric differences cost at most the sum as well.
Boundary intensity is $2/s$, so
\[
 \E[sD_f(A_{as})]\le
    2\int_{\R} D_{f_Q}(\{z^a\ge t\})\dd t
   =2(F_Q(z^a)+F_Q(-z^a))\le 2\mathcal W_D(f_Q).
\]
Here $F_Q$ is the extension on the tile quotient. Take the smallest
$H$ from $O_C(\log(2n))$ trials. Markov's inequality gives the claimed
upper bound with room for further polylogarithmic factors. The shifts
may equally be sampled from the finite intervals cut out by the
rounded coordinates.

Refine by the bits $A_{as}$ from coarse to fine, using all coordinates
at a given level before descending. In both orders stably separate
the current consecutive parents by each next bit. At a pass at scale
$s$, the representatives inside any one parent are at distance at
most $P s$, by separation. By Lemma~\ref{basics:grid} a single
full-cut grid uses the actual induced orders on both sides, and every
diagonal inverted cell gives its actual signed change. At the end,
both paths have the same tile order. Their internal orders can still
differ, but the total prices on every tile agree.

Choose one path fairly, a pass with probability $sD_f(A_{as})/H$,
and a cell proportionally to the full grid mass. Retain just the
inverted pairs in a common parent, with coefficient $\pm 2H/s$,
orienting the two paths to telescope from $\sigma$ to $\pi$ after
projection. At $H=0$ every exchange has zero mass. This proves the
law with $M_D$ a suitable fixed polylogarithmic multiple of $H$.
For a selected cell refined down to atoms, the prefix is still
the actual earlier prefix of the stable exchange.
\end{proof}

With the discrete metric on individual labels this proof gives a
signed difference sample at cap $P D_f^{\max}$. There is also a direct
variant. Stably promote the bits of the target ranks from least to
most significant. Choose one of the logarithmically many passes
uniformly and sample the full cut of that pass in the current induced
orders. Retain an inverted cell with coefficient equal to the number
of passes times that cut's width. If this variant is used inside
a mixture, first measure the widths of all the passes, select
a pass proportionally to its width and use their sum as the
coefficient and cap. For an enclosing interval the width at each pass can always be
bounded by its full-grid mass, if the two sides there extend the
specified side orders and include the interval as a diagonal block.

\paragraph{Combining samples.}
If a sum of signed estimates has measured nonnegative caps $M_i$ on
coefficient times distance, use probabilities $M_i/\sum_j M_j$,
and divide by the probability on selection. Zero caps contributing
zero can be skipped. The result has cap $\sum_jM_j$. This convention
applies also to scalar absolute caps. If a prescribed weight $p_i$
multiplies a term, use the cap $p_i M_i$ for that term. Thus the
ordinate of a selected probe need not grow with the number of terms.

Here is why the same finite observation lists work through any
nesting of this rule. At a leaf the coefficient has the form
$a_i M_i$ for a rational $a_i$ of finite range. This follows
from the final coin of Lemma~\ref{pilot:absolute}, or directly
for a rectangle of mass $H$ and the coefficient $\pm 2H/s$
above. A fixed rational change of the geometric multiplier in
the cap just changes $a_i$. To use a larger measured affine
cap $M_i'\ge M_i$ one can pad by a zero contribution of cap
$M_i'-M_i$. Equivalently return $a_i M_i'$ with probability
$M_i/M_i'$, zero otherwise, using zero if $M_i'=0$.
With $M=\sum_i p_iM_i$ the selected
coefficient after reweighting is
\[
               \frac{p_i a_i M_i}{p_i M_i/M}=a_i M .
\]
Thus on every branch the coefficient remains an affine form.
The selections use only ratio coins. When a cell is subsequently
refined, its endpoint probabilities are ratios of affine changes
to the cell mass and its signed coefficient is unchanged.

\section{What a query has to reveal}\label{sec:potentials}

Choose a designated exact minimizer $X$ on every table by a fixed
tie rule. We write $X_i$ for its membership bits, including two fixed
bits $X_{\bot}=0$ and $X_{\top}=1$. They differ from the dummy used
in transport. We always measure information on the original labels,
even when computations use a quotient. Probabilities without superscript
are conditional on the public history. In particular
\[
 p_i=\E X_i,\quad b_{ij}=p_i-p_j,\quad d_{ij}=\Prb(X_i\ne X_j).
\]
The three quantities are bounded martingales. At a fixed time $d$ is a
pseudometric and $|b_{ij}|\le d_{ij}$. The distances to the fixed
bits are $d_{i\bot}=p_i$ and $d_{i\top}=1-p_i$. Their minimum
is the minority probability.

The analysis is stopped at a deterministic polynomial horizon. We
specify the stopping rule later. At a few points we condition on a
high-probability assertion about the unknown input. The analytical
process observes its truth and stops on failure. The implementation
always takes the success branch with its corresponding conditional
law, returning an arbitrary result if this is impossible. The two
processes agree through the first failed assertion, whose probability
is charged to the error. We call these \emph{virtual observations}.
Every martingale and budget below includes these observations. A
different, latent event $G$ used later is never observed, even
virtually, by this process.

\subsection{Which differences to remember}

One observation can change many probabilities at once. At scale
$u$ we would like to remember the differences $X_i-X_j$ on all
pairs at distance at most $u$. A sparse graph suffices. We ask it
to do a little more than connect each such pair, since we will
also use it to control the number of disagreements on a matching.

\paragraph{A graph that covers crossing matchings.}
At each visit a graph on at most $N$ vertices is specified, possibly
as a function of the public history. Maintain a multigraph $H$,
initially empty. As long as some cut has a matching of $m$ current
crossing edges with $m$ greater than the number of crossing edges of
$H$, insert these $m$ edges in $H$. Use fixed priorities. At completion
$H$ dominates every current crossing matching on every cut. Earlier
dominations continue to hold.

\begin{lemma}\label{conditional:graph}
The number of edges ever inserted, with multiplicity, is at most
$4N\floor{\log_2 N}$ for $N\ge1$. This also holds for a
growing vertex set with $N$ its final size.
\end{lemma}
\begin{proof}
For a partition $\mathcal P$ let $I(H,\mathcal P)$ count stored
edges internal to its parts, and put
$\Phi(\mathcal P)=\sum_i\floor{\log_2|\mathcal P(i)|}$,
where $\mathcal P(i)$ is the part of $i$. We claim
\[
           2I(H,\mathcal P)\le |H|+4\Phi(\mathcal P).
\]
Induct on the number of batches, simultaneously for all partitions.
The empty case is immediate. Suppose $r$ of the last $m$ edges
are internal. If $2r\le m$ apply induction unchanged.
Otherwise refine the partition by the cut that led to this batch.
Fewer than $m$ earlier internal edges are separated. Also $\Phi$
falls by at least $r$. Indeed each of the $r$ matching edges has
a distinct endpoint in a piece of at most half its old size.
Induction on the old edges with the refined partition now gives
\[
  2I(H,\mathcal P)\le |H|-m+4(\Phi(\mathcal P)-r)+2m+2r
                    \le |H|+4\Phi(\mathcal P).
\]
Use the one-part partition. This bounds every finite prefix, hence
also proves termination. Future vertices count as earlier isolates.
\end{proof}

For every dyadic $u$ from just below $n^{-3}$ to $2$, maintain
such a graph on all $n+2$ labels, including the fixed bits. Its
current edges are the pairs with $d_{ij}\le u$. Keep all
insertions throughout the run. Each current edge has endpoints
in the same component of the stored graph, since otherwise a
component cut would violate the rule. The vector $Y_u$ of signed
differences on the stored edges therefore determines every
current signed difference by summing along a path. Only the
edges are public. Their differences are latent.

\subsection{A potential for the ordinary posterior}

Use Shannon entropy in natural units. An insertion adds at most
$P u$ to $H(Y_u)$, since the new entry is nonzero with probability
at most $u$ and has only two nonzero possibilities. Put $b=k^{-30}$
and set
\begin{equation}\label{potentials:ordinary}
 \begin{aligned}
 \mathcal V_0&=\sum_u H(Y_u)/u-\frac1n\sum_{i,j}\phi_b(b_{ij}),\\
 \phi_b(x)&=\begin{cases}
 x^2/(2b)& |x|\le b,\\
 |x|-b/2& |x|>b .
 \end{cases}
 \end{aligned}
\end{equation}
The second term has range $O(n)$. All drops in a potential
refer to the same records on the two sides of an observation.
By telescoping and Lemma~\ref{conditional:graph}, the total
expected drops are at most $Pn$ after paying for insertions.
The same bound applies to disjoint stopped intervals with
records fixed at their starts. To see this, complete the insertions
at the starting node. At every subsequent observation, first
compute the drop for the records held by the parent, then charge
new entries at each child. The starting record is a projection
of the parent's record. By the chain rule its expected entropy
drop is at most that of the parent record. Summing over nodes
in an interval telescopes for the starting record. The second
term of \eqref{potentials:ordinary} telescopes directly.
We will add one further record in \S\ref{sec:conditional}.

\begin{lemma}[Simultaneous movement]\label{potentials:movement}
Start just after completing the graph insertions for the current
posterior at every scale. For one observation, possibly a transcript
through a bounded stopping time, denote the new quantities by primes.
There is a nonnegative
transcript variable $J$ with mean equal to the conditional expected
decrease of \eqref{potentials:ordinary} for the fixed records, such
that simultaneously
\begin{align}
 |d'_{ij}-d_{ij}|+|b'_{ij}-b_{ij}|
    &\le O(\sqrt J+J)d_{ij}
       &&(d_{ij}\ge n^{-3}), \label{potentials:rel}\\
 \sum_{i,j} D_{\phi_b}(b'_{ij},b_{ij})&\le nJ,
       &&D_\phi(x,y)=\phi(x)-\phi(y)-\phi'(y)(x-y).\label{potentials:huber}
\end{align}
The same first bound holds for changes in the two oriented mismatch
probabilities with the same $d_{ij}$ on the right. If $m'\ge1$ labels $k$
satisfy $|b_{ik}|,|b_{jk}|\le b/2$ before the observation, then
\begin{equation}\label{potentials:dense}
 |b'_{ij}-b_{ij}|\le
   O\big(\sqrt{bnJ/m'}+nJ/m'\big).
\end{equation}
\end{lemma}
\begin{proof}
Take $J$ equal to the sum over $u$ of the posterior-to-prior
relative entropies of $Y_u$ divided by $u$, plus the left side
of \eqref{potentials:huber} divided by $n$. Each term is
nonnegative. The mean has the stated value by the entropy
identity and cancellation of the linear terms.
Choose $u\in[d_{ij},2d_{ij}]$ in the list. The two oriented events
are functions of $Y_u$. For either event with old and new probabilities
$a,a'$, data processing for relative entropy gives
\[
 \frac{(a'-a)^2}{2\max(a,a')}
   \le \KL(\operatorname{Ber}(a')\Vert\operatorname{Ber}(a))\le uJ.
\]
Use zero for a zero numerator at zero. The lower bound follows by
integrating the second derivative $1/(x(1-x))$ on the segment.
Thus $|a'-a|\le O(\sqrt{a u J}+uJ)$. Sum the two estimates.
For \eqref{potentials:dense}, from $|x|\le b/2$ a change of magnitude
$t$ incurs at least $c\min(t^2/b,t)$ in $D_{\phi_b}$ by integrating
through the quadratic region. For each witness one of the two
contrasts changes by at least half the claimed left side. Sum these
nonnegative charges and solve for the change.
\end{proof}

\subsection{Separate stopping times for each label}

A common interval estimate does not charge many disjoint comparisons
that become inaccurate at different times. The following construction
allows their time intervals to overlap. A tick merely records a
condition of the posterior and takes no queries.

\begin{lemma}\label{potentials:ticks}
Fix $n^{-3}\le D\le2$ and $0<r\le1$. There are clocks on the labels
with expected total number of ticks at most $L_n n/r^2$. For any two
times $u\le v$ and any pair $i,j$ with $d_{ij}(w)\le D$ at some
$w\in[u,v]$, if neither endpoint ticks in $(u,v]$, then
\[
          |b_{ij}(v)-b_{ij}(u)|\le rD .
\]
This implication is pathwise and simultaneous. The same statement
costs an extra logarithmic factor for dyadic values of $D$.
\end{lemma}
\begin{proof}
Set $s=\ceil{\sqrt{\log_2(n+2)}}$, $L=2^{s+1}$,
$\alpha=r/(100(1+L))$ and $\tau=2^{-16s}\alpha^2$. For each
label $i$ put
\[
 t_{il}^{\pm}=D+d_{il}\pm b_{il}/2,\qquad
 \Phi_i=\ln\sum_l(t_{il}^+t_{il}^-)^{-s}.
\]
Include $l=i$. Let $W_i$ be the probability vector proportional
to these summands. The range of $\Phi_i$ has length at most
$\ln(n+2)$ since the self term is always $D^{-2s}$ and no
summand is larger. Regard $\Phi_i$ as a function of the two
rows $t^\pm$, each affine in the probabilities. Subtracting
its tangent at the start of a clock gives, with current values
primed,
\begin{equation}\label{potentials:clock}
 D_{\Phi_i}=\KL(W_i\Vert W'_i)
     +s\sum_l W_i(l)\sum_\pm B(t_{il}^{\prime\pm}/t_{il}^{\pm}),
 \qquad B(x)=x-1-\ln x .
\end{equation}
Indeed expand the logarithm in the relative entropy and cancel
the two log ratios. All terms are nonnegative. Tick at the first
later time this expression reaches $\tau$ and restart that
clock. To count ticks, evaluate the tangent plane from the most
recent start at the current rows. Using the same plane at the
next observation preserves its conditional mean, since the rows
are posterior means. Replacing it on a tick increases its value
by at least $\tau$, by \eqref{potentials:clock}. Its initial value
equals $\Phi_i$, and it never exceeds the current $\Phi_i$.
Telescoping gives at most $\ln(n+2)/\tau$ expected ticks per label.

Suppose neither endpoint ticks in $(u,v]$. Use the last start
$a_i\le u$ for $i$ and likewise $a_j$ for $j$. At $u,w,v$
the divergence from each start is below $\tau$.
Call a neighbor $l$ bad for $i$ if either ratio in
\eqref{potentials:clock} differs from one by more than $\alpha$
at any of these three times. Since
$B(x)\ge(\sqrt x-1)^2$ by $\ln y\le y-1$ at $y=\sqrt x$,
such a ratio costs at least $\alpha^2/9$. Thus the bad mass
under $W_i(a_i)$ is at most $27\tau/(s\alpha^2)$.
For two positive probability vectors $P,Q$ we have
\[
 Q(E)\le 2P(E)+2\KL(P\Vert Q),
 \qquad \KL(P\Vert Q)=\sum_l P(l) B(Q(l)/P(l)).
\]
This follows by the same square-root estimate. Hence under
$W_i(w)$ the bad mass is at most $56\cdot 2^{-16s}$.

At time $w$ corresponding $t$'s of $i,j$ differ by at most
$3D/2$ and are at least $D$. Thus their normalized weights
agree within a factor $4^{4s}=2^{8s}$. Under $W_i(w)$ the mass
bad for either row is below $1/4$. Also the mass with
$d_{il}(w)>LD$ is at most
$(n+2)(2/L)^{2s}\le1/2$ by the self term. Choose a good $l$
for both rows with $d_{il}(w)\le LD$. Then $d_{jl}(w)\le(L+1)D$.
Averaging the two signs gives $D+d_{il}(a_i)\le2(1+L)D$.
Taking their difference gives
$|b_{il}(v)-b_{il}(u)|\le8\alpha(1+L)D$.
For $j$ the bound is $8\alpha(2+L)D$. Subtract to finish.
\end{proof}

\paragraph{How we charge matchings.}
In each of disjoint epochs choose pairs at arbitrary times,
using each endpoint at most once in that epoch. Suppose every
chosen pair has birth distance $d^0_{ij}\ge n^{-3}$ and its
contrast has moved by more than $a d^0_{ij}$ since birth,
where $0<a\le1$. Then the total expected number of chosen pairs
is at most $L_n n/a^2$. Take the dyadic $D$ just above
$d^0_{ij}$, use $r=a/4$, and charge a tick at one endpoint.
The birth time witnesses the required distance. No tick pays twice.

\section{A calendar of probability changes}\label{sec:geometry}

The probabilities $p_i$ suggest an order of the labels, but even a
small observation can move a few labels past many others. The goal of
this section is to pay for such changes with small exceptional sets.
We first work exclusively with the ordinary posterior. The hidden
restriction and the adjustments required by it come later.

\subsection{Epochs and scales}
At a public check, if two currently distinct labels, including the two
fixed bits, have $d_{ij}<1/(n\rho)$, virtually require equality and
permanently identify them. Keep one of the two current representatives,
giving priority to the fixed bit when present. Fixing to one includes that whole class in
all evaluated subsets. Fixing to zero omits the class. A failed check
terminates that path of the analysis. There are at most $n$ such
requirements and their total failure probability is at most $1/\rho$.
The designated $X$ is feasible in the resulting restriction on success.
Recheck all tests after conditioning. When no unfixed label remains
return the corresponding set.

An \emph{epoch} starts with the resulting label set and ordinary birth
probabilities $p_i^0,d^0_{ij}$. Within this epoch a label
means one birth representative, even if it stands for many
ground elements. Count exposures and traces on these labels and
expand them when naming oracle sets. The information records of
\S\ref{sec:potentials} still use all ground elements.
All birth representatives are distinct
and $d^0_{ij}\ge 1/(n\rho)$ for $i\ne j$. The epoch expires on a
permanent identification or when any ordinary distance, including
to either fixed bit, changes by at least a relative
$\xi=\rho^{-1/8}$ from birth. Additional expiration rules will be
specified. Before using a snapshot check all applicable rules. An
observation may cross a boundary by an arbitrary amount.

The following choices keep two kinds of slack in the proof.
Powers of $k$ pay for work on small exceptional sets. Powers
of $\rho$ separate the costs incurred on every epoch.
\begin{center}
\begin{tabular}{ll}
\toprule
Quantity & Choice\\
\midrule
Density radius and threshold & $b=k^{-30},\quad m=\ceil{n/k^{10}}$\\
Smallest conditional distance & $1/(n\rho^2)$\\
Maximum conditional rejection & $\rej=k^{20}/n$\\
Tolerance and support cap & $\xi=\rho^{-1/8},\quad K_r=1/(\rho^{1/2}r^2)$\\
Slab width and boundary clearance & $w=\rho^{10}/n,\quad g_0=1/(n\rho^{22})$\\
Slab size and tree edge threshold & $k=n^{1/1000},\quad \tau_0=k^{10}/n$\\
Slope factor and mesh & $A\asymp\rho^2,\quad\zeta\asymp1/(n\rho^{12})$\\
\bottomrule
\end{tabular}
\end{center}
Define
\begin{equation}\label{geometry:psi}
 \psi(t)=\min\left\{\frac{t}{\rho^8},
   \frac{\sqrt{t/n}}{\rho^8},\ \frac1{n\rho^{10}}+\frac{t}{k^{25}}\right\}.
\end{equation}
This increasing concave function vanishes at zero and is subadditive.
The first two terms provide the bound $\psi(t)\sqrt{n/t}\le\rho^{-8}$
for the permutation test. The last limits the disagreement cost
within a slab.

Use a coefficient between $a_{\min}=1/(\rho^8\sqrt n)$ and
$a_{\max}=k^4/\sqrt n$. Let $\mathcal D$ consist of the real
$x$ with at least $m$ active unfixed birth means within $b/20$.
Interpolate logarithmically between the two coefficients by
\[
 z(x)=\clip_{[0,1]}(10\dist(x,\mathcal D)/b-1),\qquad
 a(x)=a_{\min}(a_{\max}/a_{\min})^{z(x)},\qquad a_i^0=a(p_i^0),
\]
using $z=1$ for an empty $\mathcal D$. Then $\Lip(\ln a)\le P/b$
and $\Lip(a)\le P k^{34}/\sqrt n$. This rule is fixed throughout
an epoch. A large coefficient makes prices easier to sample.
Near a dense cluster we can use the stronger movement estimate
\eqref{potentials:dense} and afford a smaller coefficient.

\begin{lemma}[Birth geometry]\label{geometry:birth}
The metric
\begin{equation}\label{geometry:mbirth}
 \begin{aligned}
 m_{ij}^0&=\psi(d^0_{ij})+|a_i^0-a_j^0|+
                         \min(a_i^0,a_j^0)d^0_{ij},\\
 D^{\rm b}_{ij}&=m_{ij}^0+|p_i^0-p_j^0|/16
 \end{aligned}
\end{equation}
is within constant factors of
$\psi(d^0_{ij})+\max(a_i^0,a_j^0)d^0_{ij}+|p_i^0-p_j^0|/16$.
If $a_i^0<a_{\max}$ there are at least $m$ active birth labels
within $b/4$ of $p_i^0$. Any collection of at least $m$ such labels
in a common interval of length $b/20$ has $a_i^0=a_{\min}$
throughout that interval and within distance $b/20$ of it.
\end{lemma}
\begin{proof}
For any disagreement metric $d$ and nonnegative coefficients $a_i$,
the last two terms in $m^0$ have the useful representation
\[
  |a_i-a_j|+\min(a_i,a_j)d_{ij}
      =\E\|a_i e_{X_i}-a_j e_{X_j}\|_\infty ,
\]
where $e_0,e_1$ are the standard basis of $\R^2$. This proves
the triangle inequality. The expression is between
$\max(a_i,a_j)d_{ij}$ and that quantity plus $|a_i-a_j|$.
At birth the latter error is $o(|p_i^0-p_j^0|)$ for unequal
positions and zero at ties. The remaining terms obey the triangle
inequality by subadditivity and by the scalar distance. The population
assertions follow from the radii $b/5$ and $b/10$ in the definition,
using the midpoint of the common interval in the latter assertion.
\end{proof}

\subsection{Support lists}
Use all dyadic $r$ from a value in $[a_{\min}/2,a_{\min}]$ through
a constant in $[4,8]$. At a visit put $e_i=p_i-p_i^0$. For each $r$
maintain a matching of unfixed labels, initially empty. Greedily add
unmatched pairs violating
\begin{equation}\label{geometry:unmatched}
 |e_i-e_j|\le \xi(D^{\rm b}_{ij}+r d^0_{ij}).
\end{equation}
Keep edges for the entire epoch. Let $S_r$ be the union of endpoints
at this and all larger scales. End the epoch if $|S_r|>K_r$ for any
$r$, counting the proposed additions as well. The two fixed bits are
always outside the supports. For such endpoint comparisons the bound
in \eqref{geometry:unmatched} may require an absolute constant on the
right, since $D^{\rm b}_{i\bot}\ge p_i^0/16$ and likewise at $\top$.
This is sufficient everywhere below. For $r>b$ we use the whole
$S_r$. For smaller $r$ we implement it by subsets. Write
\[
 l^0_r(i,j)=r d^0_{ij}+|p_i^0-p_j^0|/16,\qquad
 h_i(C)=\dist_{l^0_r}(i,V\setminus C),\quad
 M^{0,C}_{ij}=\min\{l^0_r(i,j),h_i(C)+h_j(C)\},
\]
where here $V$ includes the two fixed vertices. This gives the shortest
path pseudometric when the complement of $C$ is identified to one
point. More generally any nonnegative $1$-Lipschitz depths give the
same formula by adding a hub with those edge lengths.

\paragraph{Padded partitions.}
For a metric on at most $n+2$ points and any $t>0$ we can choose
$O(\log(2n))$ partitions into cells of diameter at most $t/2$ such
that each point has its ball of radius $ct/\ln(2n)$ in its own cell
in at least one partition. Indeed choose a uniform permutation and a
common radius $R$ uniform on $[t/8,t/4]$, assigning each point to the
first center at distance at most $R$. For $a\le t/16$ failure to pad
the radius-$a$ ball about $i$ requires that the first center in its
radius-$(R+a)$ ball lie outside the radius-$(R-a)$ ball. With $N_i$
the ball sizes, its probability is at most
$\ln N_i(R+a)-\ln N_i(R-a)$. Averaging in $R$ gives at most
$16a\ln(n+2)/t$. Repeat and use the union bound. Successful lists
can be chosen without evaluations.

For each $r\le b$ apply this construction to $l^0_r$ at all dyadic
scales covering its distances, with a constant number of extra levels
at each end. There are logarithmically many since the distances are
between an inverse polynomial and a constant. Activate a cell the
first time it is contained in $S_r$. In each partition keep a list
of activated cells, grouping them by a binary counter on their number.
A new cell forms one bundle. Recursively merge adjacent bundles with
the same number of cells. Use as $C$ the union of the cells in each
live bundle. Every label incurs at most $O(\log(2n))$ installations per
partition, and only $P$ bundles are active. We have
\begin{equation}\label{geometry:bundle}
 \max_C M^{0,C}_{ij}\le M^{0,S_r}_{ij}
     \le P\max_C M^{0,C}_{ij}.
\end{equation}
For a positive right-hand distance $L=M^{0,S_r}_{ij}$, some endpoint
has depth at least $L/2$. Take $t\in[L/4,L/2]$ dyadic. Its padded
cell is contained in $S_r$ and the current bundle containing that
cell gives depth at least $ct/\ln(2n)$. The direct distance is at
least $L$. This proves the second inequality, and the first follows
by monotonicity. An empty list contributes zero.

\begin{lemma}\label{geometry:ordinary}
Let $D^{\rm old}$ be the maximum of $D^{\rm b}$ and all the live
$M^{0,C}$, using the full high supports. At every live visit
\begin{equation}\label{geometry:age}
 |e_i-e_j|\le P\xi D^{\rm old}_{ij},\qquad
 |e_i|\le \xi\min(p_i^0,1-p_i^0).
\end{equation}
The expected number of expirations from permanent contractions,
ordinary relative changes and support caps is at most
$L_n n\rho^{3/4}$. The expected total size of all low-support
installations, counting replacements, is at most $L_n n^2/k^7$.
The expected total number of new high memberships in the
increasing $S_r$ is at most $L_n n\rho^{1/4}k^{60}$.
These estimates allow arbitrary additional expiration rules.
\end{lemma}

\begin{proof}
Put $D_r=D^{\rm b}+r d^0$, and let $D_r^{S_r}$ denote its contraction
as above. Then
\begin{equation}\label{geometry:direct}
 D_r^{S_r}(i,j)\le O(D^{\rm b}_{ij}+M^{0,S_r}_{ij}).
\end{equation}
The direct route suffices if $r d^0_{ij}\le D^{\rm b}_{ij}$ or
$M^{0,S_r}_{ij}=l^0_r(i,j)$. Otherwise let $x,y$ be nearest outside
labels for $i,j$ in $l^0_r$. The two distances sum to at most
$2r d^0_{ij}$, whence $d^0_{ix},d^0_{jy}\le2d^0_{ij}$.
The $\psi$ terms are absorbed by $O(D^{\rm b}_{ij})$. In the
supremum norm use, for example, the bound
$a_i^0 d^0_{ix}+|a_i^0-a_x^0|$, with the second term paid by the
outside scalar gap. This proves \eqref{geometry:direct}.

On the complement of $S_r$, \eqref{geometry:unmatched} holds up to
the endpoint constant. Extend $e$ from there by taking the minimum
of $e_j+C\xi D_r(i,j)$ over exterior $j$, for a fixed sufficient
constant $C$. This function $e^r$ is $C\xi$-Lipschitz for $D_r$
and agrees with $e$ there. The top support is empty by its cap.
The bottom extension is $O(\xi)$-Lipschitz in $D^{\rm b}$.
By nesting, $e^{2r}-e^r$ vanishes off $S_r$, so has Lipschitz
constant at most $3C\xi$ in $D_r^{S_r}$ also. Telescope, and apply
\eqref{geometry:direct} and \eqref{geometry:bundle}. The two ordinary
endpoint tests give the second bound of \eqref{geometry:age} directly.

A relative expiration costs $\Omega(\xi^2)$ in the nonnegative
variable of Lemma~\ref{potentials:movement} from the birth to the
stopped end of the epoch. Use the permanent records at birth. The expected
number is $Pn/\xi^2$. For any scale $r$ let $N_r$ be the number of
matching edges added over the run. We claim
\begin{equation}\label{geometry:matches}
 \E N_r\le L_n\min\{n/(\xi r)^2,\ n^2/k^7\}.
\end{equation}
Apply the matching charge following Lemma~\ref{potentials:ticks}
with $a=c\xi r$ for the first bound.

For the second bound put $s_0=(k^4\rho^8)^{-2}$. If
$d^0_{ij}\le s_0$ then $\psi(d^0_{ij})\ge a_{\max}d^0_{ij}$.
The same lower bound on $D^{\rm b}_{ij}$ holds if either
coefficient is $a_{\max}$. Use the clocks at tolerance
$c\xi a_{\max}$, paying $L_n n^2\rho^{1/4}/k^8$.
A birth gap at least $b/20$ requires a change of at least
$c\xi b$ at one endpoint. Sum squared martingale increments
from birth to first match or epoch end separately for each
label. This bounds the expected count by $O(n/(\xi b)^2)$.

In the remaining case $D^{\rm b}_{ij}\ge\psi(s_0)
=1/(k^4\rho^{16}\sqrt n)$. At least $m$ birth witnesses are
within $b/2$ of both means by Lemma~\ref{geometry:birth}.
For each witness some contrast against an endpoint has changed
by at least $c\xi\psi(s_0)$ at the match, costing at least
$c'\xi^2\psi(s_0)^2/b$ in the divergence in
\eqref{potentials:huber}. For each ordered pair of endpoint and
witness charge the interval from birth to the first match of
that endpoint or epoch end. The expected divergences sum to
at most one per ordered pair by cancellation of the tangent
at the stopped times. Counting only the selected witnesses is
valid by nonnegativity. Thus this case contributes at most
\[
 O\left(\frac{n^2 b}{m\xi^2\psi(s_0)^2}\right)
        \le O(n^2\rho^{34}/k^{12}).
\]
This proves \eqref{geometry:matches}.

A support expiration requires $\sum_r|S_r|/K_r>1$.
Sum the first bound of \eqref{geometry:matches} over larger
scales and divide by $K_r$, giving expected count
$L_n n\rho^{3/4}$. Sum the second bound with the binary counter
overhead for low supports, and the first over $r>b$ for high
memberships. We charge the cost of rebuilding later.
\end{proof}

\subsection{The birth order and its small slabs}

\begin{lemma}\label{geometry:slabs}
At birth one can partition $[0,1]$ into consecutive intervals, called
slabs, of lengths in $[.79w,1.2w]$. Declare some slabs treated.
Each treated slab has at most $k$ unfixed labels and is separated by
at least $4g_0$ on each side of each boundary from all birth means.
Neither end slab is treated. The number of treated slabs is
$O(n/\rho^{10})$. The total number of possible $\zeta$-mesh positions
in the untreated slabs, allowing rounding to a nearest mesh point,
is $O(n/\rho^{10})$.
\end{lemma}
\begin{proof}
Use equal intervals of width between $.99w$ and $w$.
At each interior grid point move the cut by at most $w/10$ to leave
the required clearance if possible. Otherwise keep the cut and leave
both incident slabs untreated. Also leave untreated the end slabs and
those containing more than $k$ labels. The length-$w/5$ adjustment
intervals of failed cuts are disjoint and are covered by $n$ intervals
of length $8g_0$ centered at birth means. Hence the number of
untreated slabs is $O(1+n/k+n g_0/w)$. Multiplying by $O(1+w/\zeta)$
gives the claimed bound. Take fixed tie rules at cuts, and keep empty
slabs if useful.
\end{proof}

In each treated slab join labels at birth distance at most $\tau_0$.
The connected components are its atoms. Fix a spanning tree and a
representative in each. Each atom has diameter at most $k\tau_0$,
and different atoms in that slab are at pairwise distances above
$\tau_0$. Use \emph{one} angular coordinate per treated slab, its
midpoint rounded to the mesh. Elsewhere take singleton labels with
their individual coordinates rounded monotonically to the same mesh.
Keep a fixed order of atoms within each treated slab and order the
whole list by decreasing coordinate. This is the birth order
$\sigma$. The midpoint of a treated slab is at least $.39w$ from
any point outside its slab before rounding. In particular these
slabs are consecutive. Their individual comparison coordinates remain
$p_i^0$, including inside atoms. We will need both sets of coordinates.
On expanding a treated slab we expose \emph{all} its birth labels
as individual positions. Conditional identifications and corrections
to these positions are specified in \S\ref{sec:updating}.

\section{Information under a decreasing hidden event}\label{sec:conditional}

We will occasionally reason about the posterior after excluding a small
set of inputs. Even a very small exclusion can change some conditional
disagreements by a factor arbitrarily close to zero. We give the
accounting in detail. This section uses only the ordinary posterior
and elementary properties of a decreasing event. Its particular choice
is given in \S\ref{sec:hidden}.

\subsection{A simultaneous bound at the start of an epoch}

\begin{lemma}\label{conditional:birth}
At a total cost $o(1)$ in failure probability we can require the
following on all surviving worlds at every epoch birth. For any
matching of pairs with $d^0_{ij}\le v$, the number of actual
disagreements is at most $Pnv$. The same bound holds for the number of
opposite bits among \emph{all} labels at distance at most $v$ from
either specified fixed bit. We use the statements at all scales from
$n^{-3}$ to $2$, rounding up to dyadic levels.
\end{lemma}
\begin{proof}
Use the permanent graph at scale $v$ from
\S\ref{sec:potentials}. Each insertion has conditional
disagreement probability at most $v$. Thus the expected number
of its edges crossing $X$ by the end of the run is at most
$O(nv\log(2n))$. At any visit this count dominates the
disagreements on every current matching by construction.
For each fixed bit register every other label once on its
first approach within $v$. This list has at most $n+1$ entries,
so its expected disagreement count is at most $(n+1)v$.
Virtually stop on exceeding $Cnv\ln^4(2n)$ for any
of these counts. The counts on the true input are nondecreasing,
so Markov's inequality and a union bound over scales give $o(1)$
error. This includes the stopping observation itself. Revisit eligibility
after each change of the posterior. Each added test is on an increased
graph or registration list. Thus the procedure terminates in
polynomially many changes and applies on the final birth law.
\end{proof}

\subsection{Joint probabilities and exclusions}
Let $G_t$ be an event on the unknown table and current history, decreasing
along every path within one epoch. A new epoch may start afresh.
Use the notation
\[
 z=\Prb(G_t),\quad g_{ij}=\Prb(G_t,\ X_i\ne X_j),\quad
 d^G_{ij}=g_{ij}/z,\quad p^G_i=\E[X_i\mid G_t].
\]
The two-index $g_{ij}$ is a probability, distinct from a greedy
price. On live visits $1-z\le\rej=k^{20}/n$. Probabilities and
conditional expectations always include the public history. For
fixed labels $g_{ij}$ is a nonnegative supermartingale, and at each
visit it is a pseudometric. Let $\delta_e$ be the conditional
probability at birth of epoch $e$ that the true input is excluded by
its end, including the last flag update even when that triggers
expiration. Put $\mathcal B=\E\sum_e\delta_e$.

Here and below we perform ordinary expiration checks before using
the following bounds. In particular $d_{ij}\in[.9,1.1]d^0_{ij}$.
For any adaptive sequence of pairs forming a matching across the
epoch with $v/2<d^0_{ij}\le v$, at their selection times $T_{ij}$
we have
\begin{equation}\label{conditional:exclusion}
 \E_e\sum_{ij\ {\rm chosen}}
  \Prb_{T_{ij}}(G_{T_{ij}}^c,\ X_i\ne X_j)
           \le Pnv\delta_e .
\end{equation}
Here $\E_e$ conditions at birth. Expand the conditional probabilities
at the times of selection. Rejection then implies ultimate rejection,
and Lemma~\ref{conditional:birth} applies on each world to the entire
chosen matching. The same proof works for distinct labels against one
fixed bit.

Maintain within an epoch a monotone cover $A_e$ of exceptions
$g_{ij}<d^0_{ij}/2$, adding both endpoints whenever an uncovered
exception occurs. These additions form a matching. At a chosen pair
the left summand of \eqref{conditional:exclusion} exceeds $.2v$.
Summing over dyadic $v$ yields
\begin{equation}\label{conditional:cover}
                \E_e|A_e^{\rm final}|\le P n\delta_e .
\end{equation}

\paragraph{Conditional identifications.}
If $d^G_{ij}<1/(n\rho^2)$ on distinct current classes, remove their
disagreement from $G$ and identify them on this event for the rest of
the epoch. This includes the fixed bits. Identify deterministic
equalities as well. This procedure does not assert that the equality
holds outside $G$. Current queries on the resulting restricted table
use the expanded subsets, whether or not the input lies in $G$.
Check the rejection cap and equality conditions again. On any live
branch both fixed bits cannot be equated. The total number of mergers
through a snapshot is at most twice the size of a matching within
the identified classes, by pairing vertices within each class.
Every matched pair with distinct birth labels has $g_{ij}=0$ and
therefore meets $A_e$. Update this cover immediately after the last
identification, even if a cutoff follows. By
\eqref{conditional:cover} the expected number of mergers from birth is
at most $Pn\delta_e$. Each costs at most $1/(n\rho^2)$ in conditional
probability of further exclusion. Thus the entire additional cost
of these floors is at most $P\rho^{-2}\delta_e=o(\delta_e)$.
The notation $o(\delta_e)$ here and below means a uniform vanishing
multiple, including when $\delta_e=0$.

\begin{lemma}[A support bound after conditioning]\label{conditional:matching}
At an additional exclusion cost $o(\delta_e)$ measured from birth,
we can require at every live visit and on every retained world that
for every matching of pairs with $g_{ij}\le u$ at most $Pnu$
pairs disagree. Here $u$ ranges over all required dyadic levels from
$n^{-3}$ to $2$. Thus the bound also holds, up to constants, with
$d^G_{ij}\le u$, and on arbitrary subsets of representatives.
\end{lemma}

\begin{proof}
Fix a dyadic $u$ and write $A=A_e$. Edges with both ends
outside $A$ and $g_{ij}\le 5u$ have $d^0_{ij}\le10u$, so
the birth bound applies. On the growing set $A$ use
Lemma~\ref{conditional:graph} with current edges $g_{ij}\le5u$.
We need only $P|A^{\rm final}|$ registrations.

Across the cut of $A$, keep a matching $M$. Retire a matched
edge when $g_{ij}>4u$ or when its outside endpoint enters $A$.
Then greedily add edges with $g_{ij}\le u$ between unmatched
ends, recording each addition. Each addition has conditional
probability at most $1/4$ of retirement for the first reason.
Indeed, stop $g_{ij}$ at retirement or the end of the epoch.
Its conditional mean is at most the insertion value $u$, since
a retained disagreement at the stop was present at insertion.
Retirement for the first reason requires a value above $4u$. The second
reason accounts for at most $|A^{\rm final}|$ retirements,
and the final matching has at most that size. Hence the expected
number of additions is at most $3\E_e|A^{\rm final}|$.

Take any matching to be tested. For each of its crossing edges
$ij$ with $i\in A$, choose an incident edge of $M$, which
exists by maximality. If it differs from $ij$, complete a
two-edge path from $i$ to $j$ by a same-side edge. That edge
has $g\le5u$ by the triangle inequality. A disagreement on $ij$
forces one on the path. Each edge of $M$ is used at most twice.
The same-side edges, including those of the tested matching,
have maximum degree at most three, since each vertex occurs
at most once as an endpoint and twice as an intermediate
vertex. Greedy edge coloring splits them into at most five
matchings. On the inside apply the registered graph to the
cut given by $X$, and on the outside use the birth bound at
$10u$, rounding up or using the trivial bound for large $u$.

To justify the cost, count disagreements on all registered
edges at this scale, including the matching additions, counting
each insertion only on worlds then in $G$. The expected count
given birth is at most $P u\E_e|A^{\rm final}|\le Pnu\delta_e$.
Exclude a world if the count exceeds $P'nu$ for a sufficiently
large polylogarithm $P'$. Markov's inequality and a union bound
over scales cost $o(\delta_e)$. Every world still in $G$ has
been retained at all earlier insertions, so the path argument
applies. Recheck the cover, graphs and matchings after exclusions.
At fixed public data $g$ only decreases and $A$ only grows.
New matching edges can then retire only by an entry into $A$.
All graphs have polynomial insertion bounds and the exclusion
test is fixed between changes. This proves termination.
\end{proof}

\subsection{One potential for both laws}

Let $\mathcal Z_G$ be the history of indicators of $G$, including
each new version and retaining earlier epochs. The initial
indicator in each epoch is one. These bits are functions of
the unknown input and public history. They are never revealed.
For $u\ge\rej$ set $Y_u^+=(Y_u,\mathcal Z_G)$ and for smaller
$u$ use $Y_u^+=Y_u$. Define
\[
 \mathcal V=\sum_u H(Y_u^+)/u-\frac1n\sum_{i,j}\phi_b(b_{ij}).
\]
Use the permanent graphs from \S\ref{sec:potentials}. Denote
by $J^+$ the analogue of $J$ from Lemma~\ref{potentials:movement}
with these records. Then $J^+\ge J$ by data processing, and
$\E J^+$ is the expected drop of $\mathcal V$.

\begin{lemma}\label{conditional:budget}
With records held fixed at the start of each observation, the
total expected drops of $\mathcal V$ are at most
$P(n+\mathcal B/\rej)$. The same bound applies to disjoint
stopped intervals with their starting records.
\end{lemma}
\begin{proof}
Graph insertions cost at most $Pn$ as before. Appending one
version of the flag costs at most the entropy of its change
bit, since the old bit is in the record. Along each path there
is at most one change from one to zero per epoch. The sum of
their probabilities in expectation is $\mathcal B$. For a bit
of probability $a$ the entropy is at most
$O_C((a+n^{-C})\ln(2n))$ for every fixed $C>0$. Choose $C$
large relative to the polynomial horizon and sum $1/u$ over
$u\ge\rej$. This proves the cost bound, including a negligible
error. The interval assertion follows by the same chain rule
as for \eqref{potentials:ordinary}.

To make the projection explicit, give each insertion a slot in
a fixed-length record, padding unused slots with zero. A graph
slot holds a signed difference. A flag slot holds just the indicator
of removal, with resets to one known from public epoch starts.
At a fixed history one recovers every earlier record by truncation.
Insert a whole matching before the next observation, at the law
where it was chosen. This applies also before a virtual check
that may end the run.
\end{proof}

The price of conditioning can be bounded uniformly. At a live
visit a positive $g=g_{ij}$ is at least $1/(2n\rho^2)$.
Choose the first dyadic $u\ge\max(d_{ij},\rej)$. Since
$d_{ij}\le g+\rej$,
\begin{equation}\label{conditional:factor}
                  u\le2(g+\rej)\le k^{21}g.
\end{equation}
The record $Y_u^+$ determines the two oriented disagreements
with $G$. In particular a single observation of expected gain
at most $Q\rho^2/n$ in $\mathcal V$ satisfies
\[
          I_F=k^{21}J^+,\qquad \eta=\E I_F\le Q k^{22}/n .
\]
These last quantities will be used only in the estimates.
There is just one test for profitability.

\begin{lemma}\label{conditional:relative}
At a live history with the ordinary graph insertions complete
and the conditional floor imposed, hold $G$ fixed during a
proposed observation $T$ and put
$\eta=k^{21}\E J^+$. There is a common transcript variable
$\omega\ge0$ such that
\[
 |(d^G_{ij})'-d^G_{ij}|+
 |(p_i^G-p_j^G)'-(p_i^G-p_j^G)|\le \omega d^G_{ij}.
\]
Here and below a posterior on $G$ is needed only where
$z'=\Prb(G\mid T)>0$. For either orientation separately the absolute change is bounded
by $\omega d^G_{ij}$ as well, with the \emph{total} disagreement
probability on the right.
For the law of this test conditional on $G$,
\begin{equation}\label{conditional:rare}
             \E_G\omega\le O\big(\sqrt{\eta}+\eta+\rej\big).
\end{equation}
\end{lemma}
\begin{proof}
For a positive disagreement, the relative entropy of each
oriented event with $G$ is at most $u J^+\le g_{ij} I_F$
by \eqref{conditional:factor}. As in Lemma~\ref{potentials:movement}
the absolute change of either joint probability is at most
$O(\sqrt{I_F}+I_F)g_{ij}$. Changing from joint
to conditional probabilities gives, simultaneously,
\[
       (z'/z)\omega\le O(\sqrt{I_F}+I_F+|z'-z|/z)
\]
for the largest required relative error. Zero discrepancies stay zero
on $G$. The left side is set to zero when $z'=0$. Its ordinary mean
is $\E_G\omega$. Use $\E|z'-z|\le2(1-z)$ and
$\E\sqrt{I_F}\le\sqrt\eta$.
\end{proof}

\begin{corollary}\label{conditional:refresh}
At the start $s$ of a watch store the joint oriented probabilities
$\Prb_s(G_s,X_i-X_j=\pm1)$ and their sum $g_{ij}(s)$.
End the watch on a change in any one of these probabilities or their
sum by more than $\lambda g_{ij}(s)$, $0<\lambda\le1/2$, or earlier.
Over disjoint such intervals beginning at live visits within
epochs, the expected number of triggers is at most
\begin{equation}\label{conditional:resets}
 P\lambda^{-2}\left[k^{21}\big(n+\mathcal B/\rej\big)
                                    +n\rho^2\mathcal B\right].
\end{equation}
\end{corollary}
\begin{proof}
For the triggering pair suppose first that the probability
with the \emph{old} flag changed by at least half the threshold.
Then the joint estimate in the preceding proof gives
$k^{21}J^+\gtrsim\lambda^2$. Use Lemma~\ref{conditional:budget}
on these intervals, summing the nonnegative costs also over
the intervals that do not trigger. Otherwise the posterior
probability at the end of a removal in this interval is at
least $\lambda g_{ij}(s)/2\ge\lambda/(4n\rho^2)$. Such removals
on disjoint intervals are disjoint within the epoch, giving
expected count at most $4n\rho^2\mathcal B/\lambda$. A zero
disagreement cannot trigger.
\end{proof}

\section{Prices inside atoms and a single test for split slabs}\label{sec:hidden}

A whole atom can have price zero while the prices of its members
are arbitrarily large. We choose the internal prices by minimization.
Only a slab whose minimum improves the incumbent can require a large
correction. We will exclude inputs on which such a slab also has
an atom split by the designated minimizer.

\subsection{A choice of internal prices}

Here a price coordinate represents one label of the current
restriction. Permanently identified classes at birth, and later
classes identified on $G$, each count once. Entire classes are
expanded in the queried sets. The birth minima below always
use the birth restriction.

\begin{lemma}[A monotone sign base]\label{hidden:sign}
For every normalized submodular function $h$ on $C$ and fixed
internal order there is a specified base $b(h)$ whose total negative
mass is $-\min h$ and whose total positive mass is $h(C)-\min h$.
Every minimizer $Z$ of $h$ satisfies $b(h)(Z)=h(Z)$.
If $h'-h$ is increasing then $b(h')\ge b(h)$ coordinatewise.
Computing the vector costs $O(|C|^4)$ queries for $C\ne\varnothing$.
\end{lemma}
\begin{proof}
Set
\[
 K_h(S)=\min_{T\supseteq S}h(T)+\min_{T\subseteq S}h(T)-\min h .
\]
Both minimum functions are submodular, by taking unions and
intersections of attaining sets. The first is increasing, the second
decreasing. We have $K_h(\varnothing)=0$ and $K_h(C)=h(C)$.
Intersecting and uniting $S$ with a minimizer of $h$ gives
$K_h(S)\le h(S)$. Take the greedy vector of $K_h$ in the prescribed
order. It is a base of $h$. Its total negative mass is at most
$-\min h$ by the decreasing part. Feasibility on a minimizer gives
the reverse inequality. Indeed for any minimizer $Z$ we have
$\min h\le b(h)(Z)\le h(Z)=\min h$.

For either kind of minimum take $A\subseteq B$, an attaining set $S$
for $h$ at $A$ and an attaining set $T$ for $h'$ at $B$. Then
\[
 h'(S\cap T)+h(S\cup T)\le h(S)+h'(T)
\]
by submodularity and increasing difference. The intersection is
admissible at $A$ and the union at $B$ for both kinds of minimum.
Thus $K_{h'}-K_h$ is increasing, proving the coordinatewise claim.

At each of the $|C|+1$ prefixes $S$, apply
Lemma~\ref{basics:centerpoint} to $T\mapsto h(S\cup T)$ and
$T\mapsto h(S\cap T)$. Reading the resulting minima as well gives
the stated cost. The prices are affine on each branch.
\end{proof}

In any order $\pi$ of whole atoms concatenate these bases of the
atom minors at their actual prefixes to obtain $b^\pi$. This is a
base by diminishing returns, and its sums on atoms are the quotient
prices $g^\pi$. In a normalized restriction containing $X$ write
$\Delta_\pi=f(X)-b^\pi\cdot X\ge0$. When two consecutive atoms
exchange places, the atom moving earlier loses a predecessor,
so its minor changes by an increasing function. Its internal prices
increase weakly and those
of the other atom decrease weakly. The two total changes are the
four-corner mass and its negative. Hence a sampled exchange can
be lifted to two individual labels with the same scalar coefficient
by sampling proportionally to the two vectors of absolute changes.
Use the actual induced orders for this refinement. It costs $O(k^4)$
extra queries, and a zero mass gives zero change.

\subsection{Slab minima}

Use the birth order of Lemma~\ref{geometry:slabs}. For each nonempty
treated slab $s$ write $P_{s,-},P_{s,+}$ for the sets before and
through it. Expand sets to the original labels, including the
fixed-in classes. Store both endpoint values and an estimate
$D_s\le L_s\le4D_s$ of the maximum symmetric width of the slab
minor on its atoms by Lemma~\ref{pilot:width}. This costs
$P n/\rho^{10}$ queries. Require successful calibration by the
virtual observation convention of \S\ref{sec:potentials}.

Write $U$ for the best observed value, keeping a set attaining it
and including the empty and full sets. In original oracle values put
\[
             m_s=\min_{Z\subseteq s} f(P_{s,-}\cup Z),
\]
where $Z$ may select individual birth labels within atoms.
Shifting all values by a common offset preserves every comparison.
If there are any such slabs, draw $\ceil{n/k^5}$ of them uniformly
with replacement, independently given the birth data. Compute each
sampled minimum by Lemma~\ref{basics:centerpoint} and query an
attaining set. This costs $O(n/k^2)$ calls. Virtually require
\begin{equation}\label{hidden:tail}
        \#\{s:m_s<U\}\le N_0=\ceil{k^5\ln^2(2n)} .
\end{equation}
At fixed input, failure requires missing the lowest $N_0$ slabs,
breaking ties consistently, and is impossible with fewer slabs.
Since there are at most $n$ nonempty slabs, the failure probability
is at most $\exp(-\ln^2(2n))$. The bound persists as $U$ decreases.

\subsection{Testing one slab at a time}

In this subsection $s$ ranges over the nonempty treated slabs at
birth. Start the epoch with $G$ equal to the whole space. After the
birth measurements and ordinary checks, consider for each $s$ the
experiment of computing $m_s$ and reading an attaining set. Use a
fixed allowance
\begin{equation}\label{hidden:cost}
             Q_0=(\ceil{k}+1)(\ceil{k}^2+1)+1=O(k^3)
\end{equation}
by Lemma~\ref{basics:centerpoint}. If any such experiment has
expected information gain exceeding $Q_0\rho^2/n$, execute one,
update $U$, recheck the ordinary conditions and repeat. These calls
are charged as profitable tests. If the epoch ends first, it needs
no exclusions. Otherwise apply the following rule just once, at
the first check where no slab experiment qualifies.

\begin{lemma}\label{hidden:filter}
Remove from $G$ every input for which some slab with $m_s<U$
has an atom on which $X$ is nonconstant. Thereafter maintain the
conditional matching and identification rules of
\S\ref{sec:conditional}, ending the epoch before using a history
with $\Prb(G^c)>\rej$. The conditional probability at birth of
ever excluding the true input satisfies $\delta_e\le P k^{16}/n$.
On $G$ every atom in every birth slab with $m_s<U$ remains unanimous
in $X$ for the rest of the epoch, using the current incumbent.
At every live visit, on each original treated tree edge $ij$,
\begin{equation}\label{hidden:contrast}
                 d^G_{ij}\le d_{ij}/\Prb(G)\le2\tau_0.
\end{equation}
\end{lemma}
\begin{proof}
Condition on the ordinary history at this first check. For slab $s$
let $E_s=\{m_s<U\}$, using $U$ from \emph{before} the proposed
experiment, and put $p_s=\Prb(E_s)$. The recorded signs of the
experiment determine $E_s$, since the incumbent and an attaining
set have both been queried. The input may determine which set
attains the minimum. By Lemma~\ref{potentials:movement}, for the
transcript of this experiment the posterior disagreement on any
tree edge of $s$ is at most $O(\tau_0)(1+\sqrt J+J)$, with
$\E J\le\E J^+\le\eta=Q_0\rho^2/n$. Indeed the ordinary check gives
$d_{ij}\le1.1\tau_0$ before the experiment. Since $\sqrt J\le(1+J)/2$, the posterior probability of a split
on some atom of $s$ is at most $O(k\tau_0)(1+J)$ by a union bound
on its tree edges. Multiply by the observed indicator of $E_s$
and average to get
\[
 \Prb(E_s,\ \text{some atom of }s\text{ is split})
       \le O(k\tau_0)(p_s+\eta).
\]
All these estimates start at the same history. By
\eqref{hidden:tail}, $\sum_s p_s\le N_0$. With $M\le n$ slabs,
the probability of this first removal is at most
\[
          O(k\tau_0)(N_0+M\eta)\le P k^{16}/n ,
\]
since $M\eta=O(k^3\rho^2)$ and $\tau_0=k^{10}/n$.
Average over the stopping history, counting zero if the check
was never reached. The two additional rules of
\S\ref{sec:conditional} cost $o(\delta_e)$, uniformly even
including the last change of $G$. Absorb this term.

The assertions persist because $G$ and $U$ only decrease and
the birth minima use fixed original subsets. The edge estimate
follows from the ordinary checks and the rejection cap.
All removals are predicates on the finite prior and public history.
The algorithm computes their posterior probabilities without
observing whether the true input was removed.
\end{proof}

Each expiration by the rejection cap has posterior probability
of rejection at least $\rej$ at that stop. Thus its expected count
is at most $\mathcal B/\rej$, where $\mathcal B=\E\sum_e\delta_e$.
If the expected number of epoch starts satisfies
\begin{equation}\label{hidden:assume}
              N_{\rm ep}\le L_n(n\rho^{3/4}+\mathcal B/\rej),
\end{equation}
then Lemma~\ref{hidden:filter} gives
$\mathcal B\le L_n(k^{16}\rho^{3/4}+k^{-4}\mathcal B)$
since $\rej=k^{20}/n$. Consequently
\begin{equation}\label{hidden:budget}
           \mathcal B\le k^{17},\qquad N_{\rm ep}\le L_n n\rho^{3/4} .
\end{equation}
We verify \eqref{hidden:assume} separately before using this conclusion.
At a return guaranteed correct on $G$, the error from its complement
is at most $\rej$ by conditioning on that return history.

\section{Updating the center}\label{sec:updating}

Conditioning on $G$ can identify two formerly distinct labels.
We need equal positions for them, and we want to preserve the
sets used in earlier measurements. We mark a small set of labels
whose positions may change. One simultaneous update suffices for all
marks, because the unmarked labels already satisfy a stronger
estimate on short pairs. The same estimate protects the boundaries
of the treated slabs.

\subsection{Individual and angular positions}

In an ordinary epoch let $V$ consist of the birth labels and the
two fixed bits. Keep this list for comparisons even after conditional
identifications. Use $p^0,d^0$ for the birth means and
disagreements, $p,d$ for the current ordinary ones, and $p^G,d^G$
for those given $G$. Recall
\[
 z=\Prb(G),\quad g_{ij}=\Prb(G,X_i\ne X_j)=zd^G_{ij},\quad
 v_{ij}=\Prb(G^c,X_i\ne X_j)=d_{ij}-g_{ij}.
\]
At every live visit $1-z\le\rej=k^{20}/n$,
$.9d^0\le d\le1.1d^0$, and positive conditional distances are
at least $1/(n\rho^2)$. In particular
$|p_i^G-p_i|,|d^G_{ij}-d_{ij}|\le\rej$.

For positions $x$ and raw distances $d'$ write the sparse terms
on the current nominal supports $S$ as
\begin{equation}\label{updating:terms}
 l^r_{ij}=r d'_{ij}+|x_i-x_j|/16,\quad
 h^r_i=\min_{y\notin S}l^r_{iy},\quad
 M^{r,S}_{ij}=\min\{l^r_{ij},h^r_i+h^r_j\}.
\end{equation}
For $r>b=k^{-30}$ use the entire increasing $S_r$. Both fixed
bits are outside every support. For a metric $D$ dominating
$|x_i-x_j|/16$ use $\bar D$ to denote the cap by a balancing
dummy, distinct from the fixed bits, with incident lengths
$\rho_i(x)=\min(x_i,1-x_i)/16$. Thus
$\bar D_{ij}=\min(D_{ij},\rho_i(x)+\rho_j(x))$.
The dummy carries residual zero. For $D^{\rm old}$, the maximum
of the birth base and the current nominal terms at $p^0,d^0$,
Lemma~\ref{geometry:ordinary} gives
\begin{equation}\label{updating:old}
 e=p-p^0,\qquad \Lip_{\bar D^{\rm old}}e\le P\xi,\qquad
                       \xi=\rho^{-1/8}.
\end{equation}

At a reset freeze $\widehat d=d^G$. Choose one representative
per zero class by a fixed priority, with fixed bits first.
Assign to every member $i$ its representative's birth coefficient
$a_i$, so $a_i=a_i^0$ on singleton classes. Put
\begin{equation}\label{updating:frozen}
 \mu_{ij}=\psi(\widehat d_{ij})+|a_i-a_j|
                             +\min(a_i,a_j)\widehat d_{ij}.
\end{equation}
As at birth, this is a pseudometric. Let $D(x)$ be the maximum of
$\mu_{ij}+|x_i-x_j|/16$ and the current terms
\eqref{updating:terms} at $x,\widehat d$. Write $c$ for the
corrected individual positions and $q$ for angular positions,
one per atom. For representatives $i,j$ of $C,C'$ use the base
$\Db(C,C')=\mu_{ij}+|q_C-q_{C'}|/16$ and the corresponding
maximum $\Ds$ at $q,\widehat d$. Exterior minima can use all
of $V$, assigning each member its atom's angular position and each
pinned label the fixed position. Membership of an atom in a support
uses its representative.

\begin{lemma}[Updating the center]\label{updating:center}
Fix a polylogarithm $L_0\ge1$. At every live visit we can maintain
the following properties without value queries.
\begin{enumerate}[label=(\roman*)]
\item A growing set $Z$ of at most $k^{70}$ birth labels contains
the large supports $S_r$ for $r>b$ and all labels conditionally
identified or pinned. We have $\widehat d\asymp d^G$, including
zeros, and
\begin{equation}\label{updating:age}
 c_i=p_i^0\ (i\notin Z),\qquad \|c-p^0\|_\infty\le3\rej,\qquad
                 \Lip_{\overline{D(c)}}(p^G-c)\le P\xi.
\end{equation}
Conditionally identical labels have identical positions.
The fixed bits keep their positions.
\item At most $k^{92}$ labels of treated slabs are exposed in an
epoch. Each surviving treated slab keeps its external prefixes as
sets of original labels. Elsewhere use singleton positions after
conditional identification. On the $\zeta$-mesh, $q$ takes at
most $Pn/\rho^{10}$ values. For every member $i$ of atom $C$
and either fixed bit $\beta$,
\[
 |q_C-p_i^0|\le O(\rej+w),\qquad |q_C-\beta|\asymp d^G_{i\beta}.
\]
\item For any probability weights $\lambda_C$ on each atom put
$u_C=\sum_{i\in C}\lambda_C(i)(p_i^G-c_i)$. Then
\begin{align}
 \max_{i,j\in C}|(p_i^G-c_i)-(p_j^G-c_j)|
        &\le O(k^{-19}/n),                         \label{updating:internal}\\
 \Lip_{\bar D_*}u&\le P\xi,                         \label{updating:quotient}\\
 |u_C-u_{C'}|&\le g_0/4                             \label{updating:seam}
\end{align}
where the last line applies if either atom belongs to a surviving
treated slab and $\Ds(C,C')\le L_0w$. For distinct atoms of one
such slab, all cross distances $d^G_{ij}$ are $\gtrsim\tau_0$ and
each orientation of their disagreement has conditional probability
$\gtrsim d^G_{ij}$.
\item Before any bound on $\mathcal B=\E\sum_e\delta_e$, the cap
on $Z$ adds at most
\begin{equation}\label{updating:starts}
             L_n n\big(\rho^2/k^{10}+\mathcal B/k^{40}\big)
\end{equation}
expected ordinary epoch starts. If $\mathcal B\le k^{17}$, the
expected number of resets after initializations is at most
$n k^{82}$. Each reset confines all changes of positions, exposures
and representatives to at most $k^{70}$ intervals of length
$O(\rej+w)$ on the birth line. Their total expected number is
at most $n^{1.16}$. Small-support changes alone require no reset.
\end{enumerate}
\end{lemma}

\subsection{Marking and resetting}

We prove the lemma over the stopped run. Use the posterior after
the ordinary checks and all current changes of $G$. Mark every
member of a large support and every real label belonging to a
nontrivial zero class of $d^G$. Among the remaining real labels
greedily mark both endpoints of a pair whenever
\[
 |e_i-e_j|>b d^0_{ij}\qquad\text{or}\qquad v_{ij}>b d^0_{ij}.
\]
Apply the second test also against either fixed bit, marking only
the real endpoint. Continue until no such pair remains. Marks
persist throughout the epoch. If their number would exceed
$k^{70}$, charge the proposed marks and start a new epoch.

The real pairs selected by the two tests form a matching across
the epoch. For the first use the matching charge following
Lemma~\ref{potentials:ticks} at tolerance $b$, giving an expected
count at most $L_n n k^{60}$ over the run.
For the second test use
\eqref{conditional:exclusion} in each dyadic band $s/2<d^0_{ij}\le s$, also for the
fixed-bit comparisons. At selection $v_{ij}>bs/2$, so the
expected count is at most $Pn k^{30}\mathcal B$.

Zero classes can only merge within an epoch. By
\eqref{conditional:cover}, at most one member of each nontrivial
class lies outside the increasing cover $A_e$. Hence the total
number marked for this reason is at most $2|A_e^{\rm final}|$
per epoch and at most $Pn\mathcal B$ in expectation over the run.
Lemma~\ref{geometry:ordinary} charges at most $L_n n\rho^{1/4} k^{60}$
large-support additions in expectation. Dividing these four
bounds by $k^{70}$ proves \eqref{updating:starts}.

Off $Z$ we have, including comparisons with the fixed bits,
\begin{equation}\label{updating:off}
 .8d^0_{ij}\le d^G_{ij}\le1.2d^0_{ij},\qquad
 |(p_i^G-p_i)-(p_j^G-p_j)|\le O(b)d^0_{ij}.
\end{equation}
Indeed $d^G=(d-v)/z$, and subtracting the rejected signed
difference and dividing by $z$ costs at most
$(v_{ij}+\rej d_{ij})/z$. Here $\rej=o(b)$. In particular,
for real $i,j\notin Z$,
\begin{equation}\label{updating:contrast}
 |(p_i^G-p_i^0)-(p_j^G-p_j^0)|\le O(b)d^0_{ij}.
\end{equation}
Expand each treated slab whose birth interval is within $20\rej$
of $p_i^0$ for a mark $i$, exposing all its labels individually
subject to conditional identifications. By Lemma~\ref{geometry:slabs}
the number of exposed labels is at most
$O(k^{70}k(1+\rej/w))=o(k^{92})$, leaving room for the marks
themselves in this same bound on changed labels.

Initialize the frozen data at the first live visit. Reset on
a new mark or large-support membership. Also store for every
pair both $\Prb(G,X_i-X_j=\pm1)$ and their sum $g_{ij}$,
and reset if any of the three changes by more than $b$ times
the stored sum. A new identification therefore causes a reset
even if both endpoints were already marked. Before the next reset,
dividing by $z\in[1-\rej,1]$ gives
\begin{equation}\label{updating:stored}
 d^G\asymp\widehat d,\qquad
 |(p_i^G-p_j^G)-(p_i^G-p_j^G)_{\rm reset}|
                      \le O(b)\widehat d_{ij}.
\end{equation}

The resulting watches are disjoint, even if terminated early by
other resets. With $\mathcal B\le k^{17}$, \eqref{conditional:resets}
at $\lambda=b$ bounds the expected number of probability triggers by
\begin{equation}\label{updating:global}
 P k^{60}\big[k^{21}(n+\mathcal B/\rej)+n\rho^2\mathcal B\big]
                         \le P n k^{81}.
\end{equation}
Together with the mark and support counts this is at most $nk^{82}$
for sufficiently large $n$.

\subsection{One simultaneous update}

We compare each reset directly to the birth geometry. The following
bounds follow from the three arms of
$\psi(t)=\min\{t/\rho^8,\sqrt{t/n}/\rho^8,1/(n\rho^{10})+t/k^{25}\}$.
Put $U=k^{49}/n$. For all large $n$,
\begin{equation}\label{updating:slope}
 \psi(t)\ge t/k^{25}\quad(t\le 2U),\qquad
 \psi(t)\gtrsim k^{24}/n\quad(t\ge U/4),\qquad
 \psi(1/(n\rho^2))=1/(n\rho^{10}).
\end{equation}
In particular $b k^{25}=o(\xi)$ and $\rej=o(\xi k^{24}/n)$.

Write $\mu^0=m^0$ for the birth analogue of \eqref{updating:frozen}.
For every reset we have
\begin{equation}\label{updating:base}
 \mu^0_{ij}\le C\mu_{ij}+O(\rej/\rho^8),\qquad
 \mu_{ij}\le C\mu^0_{ij}+O(\rej/\rho^8).
\end{equation}
Both additive errors can be omitted off $Z$. Indeed
$.9d^0-\rej\le\widehat d\le1.1d^0+\rej$, with multiplicative
comparison off $Z$ by \eqref{updating:off}. Use subadditivity of
$\psi$ and $\psi(\rej)\le\rej/\rho^8$. As at birth,
\[
 \max\{a_i\widehat d_{ij},a_j\widehat d_{ij},|a_i-a_j|\}
 \le \mu_{ij}-\psi(\widehat d_{ij})
 \le \max(a_i,a_j)\widehat d_{ij}+|a_i-a_j|.
\]
Within a zero class $d^0_{ij}=O(\rej)$, so
replacing a coefficient costs at most $O(\nu\rej)$, where
$\nu=O(k^{34}\ln(2n)/\sqrt n)$ bounds the Lipschitz constant of
the density function. Off $Z$ no coefficient changes. Since both
$\nu$ and the largest coefficient are $o(\rho^{-8})$, this proves
\eqref{updating:base}.

At any live visit take trial positions $x\in[0,1]^V$ equal to
$p^0$ off $Z$ with $\|x-p^0\|_\infty\le3\rej$. Then
\begin{equation}\label{updating:comparison}
                   D^{\rm old}_{ij}\le C D_{ij}(x)+O(\rej),
\end{equation}
also after capping, including the dummy edges. For the base use
\eqref{updating:base}. For each current sparse term compare
direct lengths first, then minimize over the same exterior at
both sets of coordinates. The coefficients $r$ are bounded. The
dummy lengths change by at most $3\rej/16$.

\paragraph{Choosing the positions at a reset.}
Assign intervals $[A_i^-,A_i^+]$ for the desired residual
$p_i^G-c_i$. Use the singleton $p_i^G-p_i^0$ off $Z$, the
interval $[e_i-2\rej,e_i+2\rej]$ on $Z$, and zero at the dummy.
For some common $\epsilon=P\xi$ we claim that for every trial vector
\begin{equation}\label{updating:interval}
               A_i^- - A_j^+\le \epsilon\overline{D(x)}_{ij}.
\end{equation}
If at least one index is marked, the left side is at most
$e_i-e_j-\rej$, with $e=0$ at the dummy. Apply
\eqref{updating:old} and \eqref{updating:comparison}, absorbing
$O(P\xi\rej)$ in the available slack. For an unmarked label the
endpoint comparisons in \eqref{updating:off} give
\[
 |p_i^G-p_i^0|\le(\xi+O(b))\min(p_i^0,1-p_i^0).
\]
This handles the dummy cap and comparisons to fixed bits.
For two unmarked real labels with $\widehat d_{ij}\le U$, use
\eqref{updating:contrast} and \eqref{updating:off} to bound
the difference by $O(b)\widehat d_{ij}=o(\xi)\psi(\widehat d_{ij})$,
with both sides zero at zero distance. For $\widehat d_{ij}>U$,
use \eqref{updating:old} and \eqref{updating:comparison} on the
uncapped distance. The error $O(\rej)$ is absorbed by
$\xi\psi(\widehat d_{ij})$ by \eqref{updating:slope}. This proves
\eqref{updating:interval}.

For each trial vector form
\[
 V_i(x)=\min_j(A_j^++\epsilon\overline{D(x)}_{ij}),\qquad
        \mathcal T_i(x)=\clip_{[0,1]}(p_i^G-V_i(x)).
\]
Include the dummy in the minimum. By \eqref{updating:interval}
and the term $j=i$, $V_i(x)$ belongs to its prescribed interval.
The triangle inequality makes $V(x)$ $\epsilon$-Lipschitz in
$\overline{D(x)}$. Since $|p_i^G-p_i|\le\rej$, the map
$\mathcal T$ preserves the trial domain. Each direct length
is $1/8$-Lipschitz in $x$ in sup norm, and a sum of two depth
minima is $1/4$-Lipschitz. Maxima, minima and the cap preserve
the latter bound. Hence $\mathcal T$ contracts by at most
$\epsilon/4<1$. Iterating from $p^0$ gives a unique fixed point
$c$. At a coordinate equal to 0 or 1 the dummy length vanishes,
forcing $V_i(c)=0$, so clipping creates no error. This proves
\eqref{updating:age} at the reset. The map is piecewise affine in the trial vector with public
coefficients. To find the point exactly, enumerate the pieces
and solve the fixed point equations together with the linear
inequalities defining the piece and the trial domain. At least
one system is feasible by the contraction argument.

\paragraph{Keeping the positions until the next reset.}
For $\widehat d_{ij}\le U$, every small term, past or present, is
bounded by the base on this pair since
$r\widehat d_{ij}\le b\widehat d_{ij}\le\psi(\widehat d_{ij})$.
The large supports did not change, so $D(c)_{ij}$ is unchanged.
By \eqref{updating:stored} the additional signed error is at most
$O(b)\widehat d_{ij}\le o(\xi)\psi(\widehat d_{ij})$.
For $\widehat d_{ij}>U$ use $p^G-c=e+O(\rej)$ and
\eqref{updating:old} at the current visit
together with \eqref{updating:comparison} and the same absorption
as at the reset. For either fixed bit $\beta$, at the reset
\[
       \widehat d_{i\beta}=|p_i^G-\beta|
                 \le(1+O(P\xi))|c_i-\beta|.
\]
Thus \eqref{updating:stored} also preserves the dummy bound.
This proves \eqref{updating:age} throughout. For $\widehat d_{ij}=0$
the assigned coefficients agree, so
$D(c)_{ij}=|c_i-c_j|/16$. Since $p_i^G=p_j^G$,
\eqref{updating:age} forces $c_i=c_j$.

\subsection{Passing to atoms}

Keep the rounded midpoint of each surviving treated slab. Elsewhere
round $c_i$ monotonically to the same $\zeta$-mesh, breaking ties by
the unrounded order and then a fixed rule. Use one position for
each identified class. By the $20\rej$ expansion rule no changed
individual position crosses a surviving treated slab or enters
its boundary neighborhood. Each such slab therefore has the same
preceding and following boundaries as sets of original labels,
including the fixed-in labels. This preserves all partial-slab
queries with that preceding set, before any normalization adjustment.
The clearance of at least $4g_0$ at these boundaries is for the
individual positions. The rounded midpoint has angular separation
$\Omega(w)$ from other slabs by Lemma~\ref{geometry:slabs}.

The count of distinct angular positions in that lemma increases
by at most $k^{92}+k^{70}$, accounting for exposures and changes
of singletons. For a singleton, \eqref{updating:age} gives the
endpoint comparison for $c_i$, and the mesh error is negligible
relative to every positive conditional distance. A treated slab
is not an end slab. Hence its midpoint's distance to either
endpoint is comparable to that of every member. Together with
\eqref{updating:age} these facts prove part (ii).

In a surviving treated atom all labels are unmarked and
$d^0_{ij}\le k\tau_0$ along its tree. Thus
\eqref{updating:contrast} gives internal variation
$O(bk\tau_0)=O(k^{-19}/n)$. On a zero class the variation
is zero. This proves \eqref{updating:internal}. For distinct
atoms in the same surviving slab we have $d^0_{ij}>\tau_0$
and $|p_i^0-p_j^0|=O(w)=o(\tau_0)$ on each cross pair.
By \eqref{updating:off} and \eqref{updating:contrast},
$d^G_{ij}\gtrsim\tau_0$ and $|p_i^G-p_j^G|=o(d^G_{ij})$.
The two conditional orientation probabilities are
$(d^G_{ij}\pm(p_i^G-p_j^G))/2$.

Consider distinct atoms $C,C'$ with $\Ds(C,C')\le L_0w$
and representatives $i,j$. We have $|q_C-q_{C'}|\le16L_0w$
and $\psi(\widehat d_{ij})\le L_0w$. Inverting each possible
minimizing arm gives
\begin{equation}\label{updating:short}
 \widehat d_{ij}\le
 \max\{L_0w\rho^8,n(L_0w\rho^8)^2,L_0w k^{25}\}
                                      \le k^{26}/n .
\end{equation}
If either atom belongs to a surviving treated slab, every member
of both atoms is unmarked. Indeed the angular gap is $o(\rej)$
and each individual position moved at most $3\rej$ before
rounding or grouping, so a mark would have expanded that slab.
By \eqref{updating:off} at the reset and the tree diameter bound,
all cross pairs have $d^0=O(k^{26}/n)$. Equation~\eqref{updating:contrast}
bounds each residual difference by $O(k^{-4}/n)=o(g_0)$.
Averaging proves \eqref{updating:seam}.

\paragraph{The quotient metric.}
Distinct active representatives have direct base distance at least
$1/(n\rho^{10})$ by \eqref{updating:slope}. Both the internal
error and $g_0$ are $o(\xi/(n\rho^{10}))$, so for the direct
bound it suffices to compare representatives on pairs not already
covered by \eqref{updating:seam}. Passing from $c$ to $q$ changes
a center gap by $O(w)$. For each depth in \eqref{updating:terms},
take an outside minimizer in the angular metric as an outside
competitor in the individual metric. This gives
$D(c)_{ij}\le\Ds(C,C')+O(w)$, sufficient when $\Ds(C,C')>L_0w$.

For two singletons at distance at most $L_0w$, the center gap
changes by only $O(\zeta)$, but a third position in an exterior
minimum may move by order $w$. By \eqref{updating:short} and
\eqref{updating:slope}, every small term on this pair is bounded
by the individual base. In a large term an endpoint outside its
support has zero depth. An endpoint in its support belongs to
$Z$. Any outside competitor in a surviving treated slab is then
at scalar distance $\Omega(\rej)$ from that endpoint, which
absorbs the $O(w)$ perturbation. Every other competitor costs
at most an additional $O(\zeta)$. Thus
$D(c)_{ij}\le O(\Ds(C,C'))$ since $\zeta=o(1/(n\rho^{10}))$.
Applying \eqref{updating:age} gives the direct bound. Averaging
the individual dummy cap and using the endpoint comparisons of
part (ii) proves \eqref{updating:quotient}.

Finally at any reset only marks can move, and exposed labels
and new representatives are confined to their $O(\rej+w)$
neighborhoods in birth position. These intervals contain both
old and new positions. If no mark is present, the individual
positions and representatives stay fixed even across many resets.
The frozen metric may change globally, but \eqref{updating:base}
compares it directly to birth each time. The total expected
number of intervals is at most $nk^{82}k^{70}\le n^{1.16}$.
This concludes the proof of Lemma~\ref{updating:center}.

\section{From order slacks to measured mixed masses}\label{sec:pressure}

This section works at one public history, after calibration. Its purpose
is to control a measured sum of four-corner masses by an upper bound on
expected slack. The experiment selects just one cell of a mixed grid.
It never observes a bit of the minimizer. The main point is to extract
the disagreement signal in that cell even though the grid depends on
the input and each side may need to move internally.

\subsection{Orders, weights and conditional hypotheses}

All expectations on inputs in this section are in the posterior
conditional on the current good event $G$, with that event held fixed.
Write $X_i=\ind_{\{i\in X\}}$ on original labels and use the local convention
\[
              d_{ij}=d^G_{ij}=\Prb_G(X_i\ne X_j).
\]
This is a pseudometric. For a pair of atoms we use the distance of
their designated representatives. A representative always belongs to
its own atom.

We recall the two probabilistic inputs that will be used.
\begin{enumerate}[label=(\roman*)]
\item By the relative estimate in \ref{conditional:relative}, for a fresh experiment of $L_n$
calls there is a nonnegative transcript variable $\omega$ such that
simultaneously for the original labels in use
\begin{equation}\label{pressure:rel}
 (1-\omega)d_{ij}\le
       \Prb_G(X_i\ne X_j\mid\text{transcript})
                  \le (1+\omega)d_{ij}.
\end{equation}
In the absence of a profitable experiment we have
\begin{equation}\label{pressure:rare}
             \E_G\omega=o(1)
\end{equation}
by \eqref{conditional:factor} and \eqref{conditional:rare},
since $\eta\le L_n k^{22}/n$. Zero disagreements stay zero.
The transcript includes the orders, the listed signs and the
outcomes of the ratio coins. These estimates concern the posterior at this history,
before any subsequent shrinkage of $G$.
\item For one of the two tests we use the matching bound in \ref{conditional:matching}.
On every retained world, in any matching of labels at distances at
most $v$, at most $Pnv$ edges have opposite bits. We use this for
$v$ down to the positive conditional floor, allowing rounding up to
the next dyadic level. It applies to any subset of representatives.
\end{enumerate}

Fix a scale $R>0$ and disjoint consecutive windows $I$ of an initial
order of the atoms. Inside each active window a prescribed reordering
has two consecutive lists $U_I,V_I$. Elements before and after these
lists in the window are prescribed as well. The lists form a
rectangle, with prefix $Z_I$ the union of all atoms before it,
including all earlier windows. The earlier windows enter only as
sets. The width is measured. The activation probability is a
public dyadic from the fixed lists, determined before the probe
starts by the trial selection and comparisons. Write
\[
        H_I=\Delta^{Z_I}(U_I,V_I),\qquad 0\le p_I\le1 .
\]
Here and throughout, a list in a set argument means the union of its
atoms. A window left inactive keeps its initial order. If active it
uses the prescribed reordering with the following choices inside the
rectangle.

In the \emph{one-sided test} the first list moves and the second is
fixed. In the \emph{two-sided test} either list can play the moving
role, with both internal orders chosen as below. Each list whose
internal order may vary consists of at most $P/\chi$ consecutive
ordered groups, where $n^{-1}\le\chi\le1$. Each group is partitioned
into tiles, which are sets of atoms with given interior orders. One
may order the tiles of a group arbitrarily, keeping the group order
fixed. Insert the entire opposite list at a tile boundary in the
moving list, including the two ends. Write $L=\ln(2n)$. We require
\begin{equation}\label{pressure:distance}
 \begin{aligned}
 d_{ij}&\ge s &&\text{between opposite lists},\\
 d_{ij}&\le s/L^4 &&\text{within a moving tile}.
 \end{aligned}
\end{equation}
These distances concern atom representatives. We take $n^{-2}\le s\le1$,
increasing a lower bound to the conditional floor when applicable.
On a fixed side use singleton tiles for this analysis, regardless
of the grouping used to measure prices.
In the two-sided test we use the matching hypothesis at radii
$4sL^2$ and larger. In the one-sided test let $N$ bound the number of
atoms in each moving list.

Let $\Theta>0$ be a measured scale as in
\S\ref{transfer:ratios}. Put
\[
 B'=2R\sum_I p_I H_I,\qquad m_I=[p_I H_I],\qquad
 m=\sum_I m_I,\qquad \bar m=\E_G m .
\]
In the applications $B'$ is a measured affine form, $R$ is
dyadic and the ratio $m=B'/(2R\Theta)$ is bounded by $n^{10}$.
Use the listed signs so $m$ has oscillation at most $\varpi$
at this history. The signs determine which masses are zero.
If $m=0$ the assertion is immediate.

For each deterministic setting of the allowed orders assume
\begin{equation}\label{pressure:budget}
      \E_G\left[\frac{\E_{\rm act}\Delta_\pi}{\Theta}\right]
                           \le\Lambda,\qquad \Lambda\ge n^{-20}.
\end{equation}
The inner expectation independently activates the windows
with probabilities $p_I$. We need this bound only on the average.
The slack uses a lift $b^\pi$ that is a base on the individual
labels of each current atom minor at its actual prefix. The small floor on $\Lambda$
absorbs the precision of the recorded observations.

\subsection{The change in slack at one crossing}

An atom need not be unanimous in $X$. Retain only windows with
$m_I>0$ in our local sums. Use any prescribed orders in the others
for applying \eqref{pressure:budget}. For an active rectangle
let $Y$ be its union, $Z$ its prefix and $P_C$ the full prefix of
atom $C$ in it. Put
\begin{equation}\label{pressure:local}
 D_I=\frac{p_I}{\Theta}
 \left[f(Z\cup(X\cap Y))-f(Z)
  -\sum_{C\subseteq Y}
         \big(f(P_C\cup(X\cap C))-f(P_C)\big)\right].
\end{equation}
In \eqref{basics:parts} take each active rectangle as one block
and every remaining atom as its own block. Each bracket in
\eqref{pressure:local} is nonnegative, and their sum over the
active rectangles is at most $\Delta_\pi=f(X)-b^\pi\cdot\ind_X$.
Taking the activation average and then the expectation on $G$
gives
\begin{equation}\label{pressure:localbudget}
        \sum_I \E_G D_I\le\Lambda .
\end{equation}
The local formula is independent of the internal order in every
other window. It also avoids any dependence on the choice of the lifted
bases.

Consider a cell consisting of an atom $C$ in the moving list and
an atom $D$ in the opposite list, with prefix $Z'$ given by the
two strict side prefixes and $Z$. Write
\begin{equation}\label{pressure:jump}
 \begin{split}
 c_{CD}&=\Delta^{Z'}(C,D),\qquad
 w_{CD}=[p_I c_{CD}],\\
 j_{CD}=
 \frac{\Delta^{Z'}(X\cap C,D)-\Delta^{Z'}(C,X\cap D)}
      {c_{CD}}.
 \end{split}
\end{equation}
Use zero at $c_{CD}=0$. Expanding \eqref{pressure:local} shows that
moving $C$ from just before $D$ to just after it increases $D_I$
by $w_{CD}j_{CD}$. By Lemma~\ref{basics:grid}, $|j_{CD}|\le1$ and
$\sum_{C,D} w_{CD}=m_I$. Reversing the two roles changes the
sign of $j_{CD}$ and keeps the cell and its weight. For $c_{CD}>0$
and two unanimous atoms the jump factor equals $X_i-X_j$ for their
representatives $i,j$. In the only applications of the quotient
in \eqref{pressure:jump} the sampled weight is positive. The grid
sampler needs $c_{CD}$ and no selected-set marginal.

Here is a useful sufficient condition for working with split atoms.
Say the tree bound is $\epsilon_{\rm tr}$ if each atom has a tree
on its labels for which the sum of the edge disagreements is at
most $\epsilon_{\rm tr}$. A singleton has bound zero.
There are two admissible cases.
\begin{enumerate}[label=(\alph*)]
\item $\epsilon_{\rm tr}=o(s)$ on the lists in use.
\item In the one-sided test the moving atoms are singletons and
every nontrivial opposite atom has representative distance
$\gg\epsilon_{\rm tr}$ from each moving atom, with ratio tending to infinity.
\end{enumerate}

\begin{lemma}[Mixed cells]\label{pressure:mixed}
On selecting a cell by its actual mass, condition on the transcript
including its indices and prefix. In case (a) the conditional mean
absolute error on replacing $j_{CD}$ by $X_i-X_j$ is at most
$4(1+\omega)\epsilon_{\rm tr}$. In case (b)
\[
      \E_G[j_{CD}(2X_i-1)\mid\text{transcript}]
                              \ge c s-C_1 s\omega
\]
for absolute constants $c>0,C_1$. In both cases the same lower
bound holds in the one-sided test up to an additional
$O((1+\omega)\epsilon_{\rm tr})$ in case (a).
\end{lemma}

\begin{proof}
A split implies a disagreement on an internal tree edge.
Use \eqref{pressure:rel} and a union bound within the two sampled
trees. The error is at most two on a split. For unanimous atoms
the product with $2X_i-1$ is the disagreement indicator.
Thus in case (a) we use
$\max(0,1-\omega)d_{ij}\ge (1-\omega)s$.
In case (b) the product has the form
\[
        (2X_i-1)\left(X_i-
              \frac{\Delta^{Z'}(C,X\cap D)}{c_{CD}}
                   \right) \ \ge\ 0 .
\]
On $\omega\le1/4$ the disagreement probability is at least
$3d_{ij}/4$, and the split probability is $o(d_{ij})$ or zero.
On larger departures use nonnegativity. This gives the loss
in units of $s$ even for a very distant pair.
\end{proof}

\begin{lemma}[Permutation test]\label{pressure:clock}
Assume the public window, tile and slack hypotheses above, the
conditional estimates \eqref{pressure:rel}--\eqref{pressure:rare}
for the fresh probe below, and one of the two admissible cases of
Lemma~\ref{pressure:mixed}. Use also the hard matching bound for
the two-sided test. Then
\begin{equation}\label{pressure:bound}
 \Nav{B'}\le
 \begin{cases}
   P\,R\sqrt{n/s}\,\Lambda/\chi &\text{in the two-sided test},\\
   P\,R\sqrt{N}\,\Lambda/(\chi s) &\text{in the one-sided test}.
 \end{cases}
\end{equation}
The probe costs $O(\log(2n))$ fresh value queries. Its geometry
and the distribution of orders are public before those queries.
\end{lemma}

\subsection{A permutation identity}

We prove Lemma~\ref{pressure:clock} using a uniform permutation
in each group. A tile may have a very large effect on slack.
The key is to spread this effect over many ranks without changing
its expectation.

Let $\pi$ be a uniform permutation of $l$ objects. For each
rank $j$ let $F_j$ depend only on $\pi_j$ and the \emph{set}
of its predecessors. Given fixed numbers $U_a$ on the objects, set
\[
 c_{jh}=
 \begin{cases}
 2h/j-1 & h\le j,\\
 2(l+1-h)/(l+1-j)-1 & h>j,
 \end{cases}
 \qquad R_j=\sum_{h=1}^l c_{jh}U_{\pi_h}.
\]
In row $j$ the diagonal entry is one. The entries strictly to
its left sum to zero, as do those strictly to its right.
Conditional on $\pi_j$ and its predecessor set, both sides are
uniformly permuted. Hence
\begin{equation}\label{pressure:identity}
                \E F_j U_{\pi_j}=\E F_j R_j .
\end{equation}
The advantage is that the two end rows have sup norm at most
one and consecutive rows differ in sup norm by at most
\[
 b_j=\max\{2/(j+1),\,2/(l+1-j)\},\qquad
             2+\sum_{j<l}b_j=O(\ln(2l)).
\]
Indeed for $h\le j$ the difference is $2h/(j(j+1))$ in magnitude,
and the other case follows by reflection.

\paragraph{A concentration bound.}
Assume $\sum_a U_a^2\le K^2$. For any row $c$ of sup norm at
most $b'$, center $\sum_h c_h U_{\pi_h}$ at its mean to get $T$.
Interchange two independently uniform ranks, allowing a repeated
rank, and let $T'$ be the new value. Direct averaging gives
\[
 \E[T-T'\mid\pi]=2T/l,\qquad
 \E[(T-T')^2\mid\pi]\le 8(b')^2K^2/l .
\]
For the second inequality use $|c_h-c_i|\le2b'$ and the mean
squared difference of two draws from the $U_a$'s. For integers
$p\ge1$, exchangeability gives
\[
 \begin{aligned}
 \E T^{2p}
 &=\tfrac l4\E[(T-T')(T^{2p-1}-(T')^{2p-1})]\\
 &\le 4(2p-1)(b')^2K^2\E T^{2p-2}.
 \end{aligned}
\]
Use the derivative bound for the odd power on the segment
between the two values, bounding the maximum by the sum of
the two even powers. Thus $\Prb(|T|>4pb'K)\le2^{-p}$ by
iteration and Markov's inequality, also trivially for a zero row.
The end rows have means of magnitude at most $K$ and row
differences have mean zero. With $p=92\ceil{\log_2(2n)}$
a union bound gives, simultaneously in all groups of one test,
\begin{equation}\label{pressure:regular}
 |R_1|,|R_l|\le P K,\qquad
 |R_{j+1}-R_j|\le P K b_j
\end{equation}
except with probability at most $n^{-90}$. Here and below
$K$ bounds the Euclidean norm in every group. We need no
independence of $F_j$ from these row sums.

\subsection{One sampled cell}

Choose one atom representative, the anchor, in each tile.
Use independent uniform permutations of the tiles within
each group, preserving their interiors. For two moving sides
choose both orders once. Select a window with probability
$m_I/m$ and a cell of its actual mixed grid proportionally
to $c_{CD}$, by Lemma~\ref{basics:grid}. For a fixed input and
orders the cell probability is $w_{CD}/m$. The scale $\Theta$
cancels from the ratios. This uses the stored masses,
$O(\log(2n))$ fresh calls and the ratio coins of
\S\ref{sec:transfer}.

Use numbers $|U_a|\le1$ on the anchors, with norm bound
$K\ge n^{-1}$. They can depend on the unknown table, including
$X$, and on independent randomness used only for analysis.
Fix these numbers before the permutations. For one moving side
put $Z=j_{CD}U_a$, where $a$ is the moving anchor of the sampled
cell. For two sides put $Z=j_{CD}(U_a-U_b)$ with the two anchors
in list order. Let $\E_{\rm cell}$ average over the retained
posterior, orders, cell and analytical randomness. We claim
\begin{equation}\label{pressure:upper}
              \bar m\,\E_{\rm cell}Z
             \le (P K/\chi)\Lambda+n^{-50}\bar m .
\end{equation}

First fix the input and consider a group in one moving list.
Hold all other orders fixed. Let $D_j$ be \eqref{pressure:local}
with the opposite list inserted just after the $j$th tile in
this group, using $D_0$ for insertion just before the group.
Then
\[
       F_j=D_{j-1}-D_j
        =\sum_{C\in\pi_j,\ D\text{ opposite}} w_{CD}j_{CD}.
\]
In each cell the prefix uses the union of earlier moving tiles,
the part of the current tile before $C$ and the opposite atoms
before $D$, in addition to the common prefix. Thus the jump
depends only on the current tile and its predecessor set.
The individual $D_j$ can depend on the full order.

Apply \eqref{pressure:identity} before conditioning on the
selected cell or restricting to \eqref{pressure:regular}.
For the resulting sum use
\[
 \sum_j F_jR_j=D_0 R_1-D_l R_l+
                     \sum_{j<l}D_j(R_{j+1}-R_j).
\]
On the exceptional permutations use the left side. Its
absolute value summed over the groups of window $I$ is at
most $nm_I$, since $|R_j|\le n$ and the cell masses sum to
$m_I$. On the other permutations use the right side with
\eqref{pressure:regular}, then drop the event by nonnegativity
of the $D_j$. At any \emph{fixed} permutations,
\[
           \sum_I \max_{\text{cuts in }I}\E_G D_I\le\Lambda .
\]
Indeed choose a cut maximizing the posterior mean separately
in each window, then apply \eqref{pressure:localbudget}.
The total coefficient per window is at most $PK/\chi$ by
the harmonic sum and the number of groups. For two moving
sides add the two estimates, using the opposite jump sign
on the same grid. The result is
\[
           \E_{\rm cell}[m Z]\le (PK/\chi)\Lambda+2n^{-89}\bar m .
\]
Replacing $m$ by $\bar m$ costs at most $2\varpi$, absorbed
in the first term by the floors on $K,\Lambda$. This proves
\eqref{pressure:upper}.

\subsection{A lower bound from agreement inside tiles}

Let $\E'$ denote expectation under the retained law conditional
on the recorded probe, including the selected cell. Put
$\delta=s/L^4$. In the one-sided case take $U_a=2X_a-1$,
$K=\sqrt N$. Moving from the sampled representative to the
anchor costs at most $2(1+\omega)\delta$ in conditional mean
absolute error, by \eqref{pressure:rel}. Lemma~\ref{pressure:mixed}
and $\E_G\omega=o(1)$ now give $\E_{\rm cell}Z\gtrsim s$.
Use \eqref{pressure:upper} and $\Nav{B'}=2R\bar m$.

For two sides we use the same sampled cell at all analytical
scales $t=s,2s,4s,\ldots$ through $t\le1$. Let $E_t$ be the
transcript event $t\le d_{ab}<2t$. Independently of the probe,
partition the anchors on both sides of each rectangle together.
Use a uniform permutation of those anchors and a common radius
uniform in $[tL^2,2tL^2]$. Assign each anchor to the first
center within this radius. The diameter of each part is at
most $4tL^2$. Two anchors of distance below $2t$ are in the
same part with probability at least $1/2$ for large $n$.
Indeed sort the possible centers by minimum distance to the pair.
A separating first center of rank $h$ has to precede all $h-1$
earlier centers in the permutation. The radius must also lie
between its two distances. Summing the products of these two
probability bounds gives at most $d_{ab}(1+\ln n)/(tL^2)$.

Set $U_a=X_a$ minus the mean of $X$ in its part. Write
$Z_t=j_{CD}(U_a-U_b)$ for the resulting $Z$ at scale $t$.
The sum of squares in a part is at most the minority count. Match the
minority anchors injectively to majority anchors there.
The union of these matchings in a rectangle gives
$K=P\sqrt{nt}$ by the hard matching bound, using the trivial
count for large $t$. For every pair,
\[
             (X_a-X_b)(U_a-U_b)\ge0 ,
\]
and on a common part the product is exactly the disagreement
indicator. By Lemma~\ref{pressure:mixed}(a) and the two
within-tile comparisons, replacing $j_{CD}$ by $X_a-X_b$
in the product costs $O((1+\omega)(\epsilon_{\rm tr}+\delta))$
in conditional mean. The partition is independent even after
conditioning on the recorded probe. Averaging also over it gives
\[
 \E'Z_t\ge \tfrac12(1-\omega)t\ind_{E_t}
                      -O((1+\omega)(\epsilon_{\rm tr}+\delta)).
\]
Here we used \eqref{pressure:rel} on $E_t$ and nonnegativity
when $1-\omega<0$. Divide the upper and lower estimates by $t$,
average and sum. The $E_t$ partition one output law, so their
$\omega$ terms sum to just $\E_G\omega=o(1)$. We obtain
\[
 \bar m/2\le (P/\chi)\sqrt{n/s}\,\Lambda+
         O\left(\E_G\omega+
                (n^{-50}+\epsilon_{\rm tr}+\delta)/s\right)\bar m.
\]
The last term is $o(\bar m)$. Absorb it and multiply by $2R$.
This completes the proof of Lemma~\ref{pressure:clock}.
\hfill$\square$

\paragraph{Why there are two tests.}
Ignoring logarithmic factors and the number of groups, a single
moving list of $N$ elements costs $R\sqrt N/s$ in
\eqref{pressure:bound}. For $N=n$ and small $s$ the second test
is decisive. Subtracting the local means reduces the relevant
norm from $\sqrt n$ to order $\sqrt{ns}$, giving $R\sqrt{n/s}$.
This explains the square root in \eqref{geometry:psi}. For a
sparse list, we will have $N\le K_r$ and $s\gtrsim R/(Pr)$,
so one side already gives $P r\sqrt{K_r}=P\rho^{-1/4}$.

\section{The metrics used to pay for samples}\label{sec:boost}

The order comparisons will use the full metric $\Ds$ from
\S\ref{sec:updating}. To sample a price efficiently it is
enough to augment the base metric in one place. This choice
keeps all but a small set of the measured coordinates fixed
even through a reset. We give the augmentation here and
use it in the movement estimate of \S\ref{sec:exterior}.
The following table summarizes the roles of the three metrics.
Each $J$ is the sum of centered widths of its fields.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Metric & Fields & Width sum & Use\\
\midrule
$\Db$ & Primary fields $\mathcal Z$ & $\Jb$ & Measured base widths\\
$D_+$ & $\mathcal Z$ and one auxiliary list & $J_+$ & Price sampling\\
$\Ds$ & $\mathcal Z$ and all sparse lists & $\Js$ & Control of order losses\\
\bottomrule
\end{tabular}
\end{center}
Only $\Jb$ needs to be measured exactly. We will bound
$J_+\le\Jb+n^{-.4}\Js$ and measure a quantity $B$ within a
factor $P$ of $\Js$.

\subsection{Metric and measurement conventions}

Use $\widehat d$ frozen at the last global reset, with the representatives
and coefficients in \eqref{updating:frozen}. Let $\mu^0=m^0$ be its
birth counterpart. Take the base metric
$\Db(i,j)=\mu_{ij}+|q_i-q_j|/16$ and the maximum $\Ds$ of the base
and all nominal terms of \eqref{updating:terms} at $q,\widehat d$.
We take the exterior minima on the full list of labels of the epoch
with both fixed vertices. Give every member of a treated atom its
atom's angular position for those minima. For a conditionally identified
class assign the same position to all members. Use only actual
representatives in a quotient calculation. A term with coefficient
$r$ and support $S$ will be denoted by $M^S$, with direct distance
$l(i,j)=r\widehat d_{ij}+|q_i-q_j|/16$ and depths
$h_i(S)=\dist_l(i,V\setminus S)$. Its active membership uses the
chosen representative. In particular a positive depth implies
membership and there are at most $K_r$ members. Literal fixed bits are
geometric positions only, excluded from all supports. The remaining
true labels in a class pinned to a fixed bit are treated by restriction.

All numerical comparisons used as validity tests on measured
quantities may use rational upper bounds within a fixed factor.
For example, to use a metric in a measured transport cap, round
positive entries up to a common dyadic mesh below the smallest
positive distance, leaving zero unchanged. The triangle inequality
is preserved and the distortion is at most two. For the bounded
aspect ratios here this operation preserves polynomial aspect ratio.
The transportation dual after fixing one representative's potential
is then a rational polytope. Its maximum on a vector of prices is a
finite piecewise rational linear function of the table. Use this
convention, including fixed slack in the threshold, for any virtual
test of a calibrated upper bound involving a transport norm.
Analytical comparisons may use the original costs. Inputs of
continuous geometric formulas are public posterior parameters.
The measured scores themselves use finite dyadic meshes or rational
breakpoints. For measured coefficients chosen within constant
factors use dyadic upper or lower bounds from the fixed range of
scales. These choices therefore have finite range for each $n$.

\subsection{A single additional support}

Let $r_b\in(b,2b]$ be dyadic, $S=S_{r_b}$ the whole support
at this level, and $N=V\setminus S$. Its size satisfies
$|S|\le k^{60}$ and $N$ contains the fixed bits. On the
original labels put
\[
 M_{ij}=\min\{\widehat d_{ij},\
       \dist_{\widehat d}(i,N)+\dist_{\widehat d}(j,N)\},
 \qquad D_+=\max\{\Db,\gamma M\},\qquad
             \gamma\asymp a_{\max}/b=k^{34}/\sqrt n .
\]
Take $\gamma$ dyadic and use representatives in $D_+$. We have
\begin{equation}\label{boost:sandwich}
             \Db\le D_+\le\Ds,\qquad b M\le\Ds .
\end{equation}
Indeed the direct cost for $S$ is at least $b\widehat d$
and the same holds for distances to the exterior.
Every $D_+$ distance between labels outside $S$ is unchanged
from $\Db$. For later use, if $i$ has birth distance at least
$c b$ from every label in $N$ for a fixed $c>0$, then
\begin{equation}\label{boost:deep}
                D_+(i,j)\gtrsim a_{\max} d^G_{ij}
                  \qquad\text{for every }j.
\end{equation}
In fact $\dist_{\widehat d}(i,N)\gtrsim b$ by ordinary
distance control and $\rej=o(b)$, so
$M_{ij}\gtrsim\min(d^G_{ij},b)\ge b d^G_{ij}$.

Apply Lemma~\ref{pilot:separate} to $\gamma M$, subtracting
the common value on $N$. Round to a fixed dyadic mesh of size in
$[n^{-3}/2,n^{-3}]$ and call these fields $\mathcal Z_{\rm aux}$.
Together with any list $\mathcal Z$ separating $\Db$ within
$P$ they separate $D_+$ within $P$. The rounding costs
$o(d_{\min}/P)$ where $d_{\min}\asymp 1/(n\rho^{10})$ is
a lower bound on positive base distances between live labels.
This floor follows from \eqref{updating:slope}. Each auxiliary
field is $O(1)$-Lipschitz in $D_+$ and has Lipschitz constant
at most
\[
             O(\gamma/b+n^{-3}/d_{\min})\le n^{-.43}
\]
in $\Ds$. Thus if fields of total centered width $\Js$ separate
$\Ds$ within $P$, we have
\begin{equation}\label{boost:aux}
                J_{\rm aux}=\sum_{z\in\mathcal Z_{\rm aux}}J_q(z)
                         \le n^{-.4}\Js .
\end{equation}
Apply Lemma~\ref{support:comparison} to $n^{.41}z$ and then
convexity. We will construct the separating fields for $\Ds$
from the primary fields and the individual supports in
\S\ref{sec:sparse}. The auxiliary fields never need their
own width measurements.

The order of construction is as follows. First form the primary
maps of \S\ref{sec:angular} and the auxiliary maps above from
distances alone. These suffice for the sampler in \S\ref{sec:prices}.
The initial part of \S\ref{sec:sparse} constructs the remaining
separating maps using the primary separation bound. At that point
\eqref{boost:aux} applies, before any estimate of a sampled slack.
In particular, the construction of the maps uses no comparison
between their widths.

\subsection{Checking the base geometry}

The primary construction in \S\ref{sec:angular} uses
\eqref{angular:metric}--\eqref{angular:smooth}. These follow
from \eqref{updating:frozen}, the bounds on $\Lip(a)$ and
$\Lip(\ln a)$ in \S\ref{sec:geometry}, and the fact that
representatives have moved by $O(\rej+w)$ from birth. In
particular $\mu_{ij}$ is between $\psi(\widehat d_{ij})+
\max(a_i,a_j)\widehat d_{ij}$ and the same quantity plus
$|a_i-a_j|$. A $q$-interval of length $P A a_{\max}$
containing $m$ atoms has $m$ distinct birth representatives
in an interval of length $o(b)$, so their coefficients equal
$a_{\min}$ by Lemma~\ref{geometry:birth}. Endpoint comparisons
and the tree bounds follow from Lemmas~\ref{updating:center}
and \ref{hidden:filter}.

For the rest of this section write $Z$ for the growing set of
marks at the reset defining $\mu$, and $U$ for the other labels,
including the two fixed bits. By \eqref{updating:base}
\begin{equation}\label{boost:compare}
             C^{-1}\mu^0_{ij}\le\mu_{ij}\le C\mu^0_{ij}
                       \qquad(i,j\in U).
\end{equation}
The comparison is directly to birth, so its constants never compound.

\subsection{Keeping the base fields fixed away from the marks}

We describe how to use the ramp construction of
\S\ref{sec:angular} at every reset while fixing all entries
on $U$. At birth choose its raw distance maps $x^0$, scaled
down by $C$, and thresholds witnessing pairs with margin
$\gtrsim a/\ln(2n)$ at span $a$. At a reset keep the thresholds
and extend the raw maps from $U$ by
\[
              x_i=\min_{j\in U}\{x^0_j+\mu_{ij}\},
\]
clipping to the original range. By \eqref{boost:compare} this
agrees on $U$ and is $1$-Lipschitz. To cover pairs far from $U$
also apply the ramp construction to the contraction of $U$ to a
hub. Subtract the hub value in each raw distance map and use
the positive and negative parts separately. One part retains
at least half of a witnessed gap. Both give zero ramps on $U$.

Indeed set $h_i=\dist_\mu(i,U)$. If
$h_i+h_j\ge\mu_{ij}/P_1$ for a sufficiently large polylogarithm
$P_1$, the contracted distance $\min(\mu_{ij},h_i+h_j)$ gives
the required separation. Otherwise take nearest vertices of $U$.
Their birth distance is comparable to $\mu_{ij}$. A birth witness
for this pair has raw margin $\gtrsim\mu_{ij}/\ln(2n)$.
The extension loses at most $h_i+h_j$ in this margin. Thus the
same ramp still witnesses the actual pair. This is the reason
for extending the maps before applying the ramps.

Reserve slots at birth for all maps, thresholds and dyadic spans
down to $1/(n\rho^{10}P_2)$ for a sufficiently large polylogarithm
$P_2$, with zero placeholders. These spans exceed $\zeta$.
Only marked labels can add transition entries to any map,
at most $k^{70}=o(n/A)$ of them. Apply the flat portions and
rounding of \S\ref{sec:angular}, and adjoin $q/16$. Keep the
result fixed until the next reset. Charge all marks, identified
classes and exposed slabs as changed positions at each reset,
even if some entries stay fixed. By Lemma~\ref{updating:center}
there are at most $P k^{92}$ such positions. At all other positions
the primary entries are unchanged and auxiliary fields vanish.
Their mutual $D_+$ distances stay comparable to the stored ones
by \eqref{boost:compare}.

\section{Price records for changing centers}\label{sec:prices}

We work on the current quotient, writing $f,F$ for its normalized
function and extension. All labels are atoms. Each interval minor
uses its entire preceding set as prefix.

\subsection{Sorting and transport on groups}

For a finite multiset $\mathcal M$ of masks (subsets), put
\[
 N=\sum_{U\in\mathcal M}\ind_U,\qquad
 E_{\mathcal M}(y)=\sum_{U\in\mathcal M}(f(U)-y(U))
\]
for a base $y$. Equal membership signatures define tiles. Use the
same notation with restricted masks in a minor.

\begin{lemma}[Sorting by counts]\label{prices:counts}
In disjoint consecutive intervals of a greedy order with vector $y$,
stably sort by decreasing $N$ and then collect whole tiles inside
each equal-count group $G$ in any prescribed order, retaining tile
interiors. Let $y'$ be the resulting vector and $d_G$ the maximum
symmetric width in the group minor on unions of tiles. Then
\[
 (y'-y)\cdot N\ge0,\qquad
 \|y'-y\|_1+\sum_G d_G\le P E_{\mathcal M}(y).
\]
The width bound alone applies to any disjoint consecutive sets on
each of which $N$ is constant.
\end{lemma}
\begin{proof}
Each strict inversion gains at least its exchanged mass in score at
$N$. The gain is at most $E_{\mathcal M}(y)$ by the base inequalities,
and the remaining residual has decreased accordingly. At equal counts
the local residual $e$ is identical for all local bases because their
total is fixed. The local residuals sum to at most the remaining one
by \eqref{basics:local}.

In one such group couple two orders with common tile interiors.
Stably promote the same independent uniform mask in both orders
at each of $\ceil{4m\log(2n)}$ steps, $m=|\mathcal M|>0$.
Each order moves expected $\ell_1$ distance $2e/m$ per step by
Lemma~\ref{basics:grid}. Every pair in different tiles is distinguished
at a step with probability at least $1/m$. With probability at least
$1/2$ all such pairs have been distinguished, so the orders agree.
The initial vectors are therefore at distance at most $P e$.
This pays for collection and bounds $d_G$ by taking the two extreme
tile orders for any cut. With no masks there is just one tile.
\end{proof}

\begin{lemma}[Transport on tile quotients]\label{prices:joint}
Let $z^l$ separate a metric $D$ as in Lemma~\ref{support:comparison}
with both parameters at most $P$, and write $J=\sum_l J_x(z^l)$.
In disjoint consecutive intervals $I$ of an order of loss at most
$L$ at $x$, partition each $I$ into tiles of diameter at most $r_I$.
Let $f_I^\circ$ be the quotient of the interval minor on its tiles,
$d_I=D_{f_I^\circ}^{\max}$ and $a_C\in C$ a representative of
each tile. For distinct tiles take
$D'_I(C,C')=D(a_C,a_{C'})+2r_I$. Then
\begin{equation}\label{prices:diameter}
 \sum_I\mathcal W_{D'_I}(f_I^\circ)
 \le P\left(J+L+\sum_I (r_I+\operatorname{osc}_I x)d_I\right),
\end{equation}
where $\operatorname{osc}_I x$ is the span on $I$. The span term
may be omitted if the two concatenations realizing the local
diameters with the old tile interiors both have loss at most $L$.
One may enlarge the additive $2r_I$ by any constant factor.

For a rectangle with sides $U,V'$ in that order and mass $H$,
take consecutive groups $G,G'$ in the two respective lists.
In the joint minor on $G\cup G'$ after both earlier list prefixes,
the maximum symmetric width on unions of their tiles is at most
$d_G+d_{G'}+2H$, using the individual group widths in $U,V'$ order.
\end{lemma}
\begin{proof}
Stably promoting the bits of the target tile ranks from least to
most significant realizes any whole-tile order. Each pass has mass
at most $d_I$ by Lemma~\ref{basics:grid}, even from an interleaving.
Thus the individual price change has norm at most $P d_I$ in
$\ell_1$. The two concatenations have loss at most
$L+P\sum_I(\operatorname{osc}_I x)d_I$, or $L$ under the extra
hypothesis. Apply \eqref{support:layers2} to these two orders.
To pass to the quotient, any $1$-Lipschitz potential $p$ for $D'_I$
gives the $1$-Lipschitz function
$\min_C(p_C+D(i,a_C))$ on labels. At $i\in C$ it differs from $p_C$
by at most $3r_I$. The $\ell_1$ estimate pays this error.

For the joint width, realize either extreme tile order after the
two earlier prefixes and before both suffixes. Stably restoring
$U,V'$ order changes the tested price by at most $H$ since the
exchanges use cells of the full rectangle. In the separated orders
the difference is at most $d_G+d_{G'}$.
\end{proof}

For polynomial aspect ratios, Lemma~\ref{pilot:transport} now gives
measured caps with sum bounded by the right side of
\eqref{prices:diameter} on valid calibration. It costs $P$ calls
per interval. It permits arbitrary interleavings for projected
prices and gives actual changes when tile interiors agree. Output
points may be changed if their distances remain bounded by $D'_I$.

\subsection{An absolute price from one fixed order}

Use the augmented metric $D=D_+$ of bounded diameter, with
$D_{ij}\ge |q_i-q_j|/16$ and minimum distance
$\gtrsim1/(n\rho^{10})$ on distinct atoms. Append a dummy $0$ at
lengths $\rho_i=\min(q_i,1-q_i)/16$ to get $\bar D_+$.
Let $g$ be greedy in the prescribed decreasing $q$ order and
$T_+=W_{\bar D_+}(\widetilde g)$. The live $q_i$ lie strictly between
zero and one on the lattice of step $\zeta\asymp1/(n\rho^{12})$.
Use the $P$ bounded fields $z^l$ of $\mathcal Z_+=\mathcal Z\cup
\mathcal Z_{\rm aux}$ separating $D$ within factor
$P$, with $\Lip_D z^l\le PA$, $A\asymp\rho^2$, and put
$J_+=\sum_l J_q(z^l)=\Jb+J_{\rm aux}$. At installation there are at
most $Q$ occupied positions and $P(Q+n/A)$ distinct pairs $(q_i,z_i^l)$
for each field separately. Indeed the center coordinate gives only
$Q$ pairs, the base ramps have $P n/A$ exceptions to their two plateaus,
and each auxiliary field vanishes outside at most $k^{60}$ positions.
Fix the length, field names and scales of the entire augmented list
at birth. Use zero fields in all unused slots, including auxiliary
slots, keeping both signed masks even for a zero field.

\begin{lemma}[The absolute price sample]\label{prices:base}
Fix $C>0$. With $P(Q+n/A)$ evaluations one can prepare a signed
pair sample of $\widetilde g$ with an observed cap $M$ on absolute
coefficient times $\bar D_+$ distance. For each fixed input, with
probability at least $1-n^{-C}$ over the preparation randomness,
\begin{equation}\label{prices:scale}
                    T_+\le M\le PA(T_++J_+),
\end{equation}
and the conditional mean of a fresh draw differs from $\widetilde g$
by at most $n^{-C} M$ in $\ell_1$. Each draw uses $P$ calls.
The records support the changes described below.
\end{lemma}
\begin{proof}
At each dyadic mesh $t$ take the slots $\floor{(s_i-\theta)/t}$
of the scores $s=q,q\pm z^l$. The origin $\theta$ is common
and uniform over the largest period. Use its residue modulo $t$ for
all slot indices at level $t$, which only translates indices.
Halve the mesh from a fixed constant to $t\in[\zeta/128,\zeta/64]$.
Equal slot tuples define nested signatures $C$ of $D$-diameter at
most $Pt$ by subtracting opposite scores and using separation.
The terminal signatures are singletons since $P\zeta\ll
1/(n\rho^{10})$. Prepend one root.

Map $C$ to $r(C)=0$ if some $i\in C$ has $\rho_i<t$, and to its
least member otherwise. Call the latter signatures active. Map the
root to $0$. Inactivity passes to parents and all terminal signatures
are active. Writing $C^-$ for the parent and
$v_C=e_{r(C)}-e_{r(C^-)}$, we have
\begin{equation}\label{prices:telescope}
               \widetilde g=\sum_t\sum_C g(C)v_C .
\end{equation}
Indeed each price travels from the dummy to its own coordinate.
The distance of each displacement is bounded by a common rational
$R_t\asymp P_0 t$ for a sufficiently large fixed polylogarithm
$P_0$, since $\rho_i$ is $1$-Lipschitz for $D$.

For the true prices,
\begin{equation}\label{prices:mass}
       \E_\theta\sum_t t\sum_{C\ {\rm active}}|g(C)|\le PA T_+ .
\end{equation}
Realize an optimal transport by direct edges and edges to the
dummy. A direct edge $ij$ contributes at most twice its mass and
only if a slot separates the endpoints, with probability at most
$PA D_{ij}/t$ by Lipschitz continuity. A dummy edge at $i$ contributes
only for $t\le\rho_i$, whose sum is at most $2\rho_i$.

\paragraph{Obtaining the prices at a mesh.}
Within each plain $q$ slot (bin), sort stably by decreasing count
for the upper masks at all grid boundaries of the signed scores
$q\pm z^l$ within a fixed bounding range. Up to an additive
constant the count is the sum of signed-score slots. There are
only $P$ counts per bin since the two signed scores sum to $2q$.
Collect the signatures in each equal-count group $G$, inactive
ones first and then by least member, retaining interiors. Let $y$
be the resulting vector.
For $E_t=E_{\mathcal M_t}(g)$ on these masks,
\begin{equation}\label{prices:onelevel}
 \E_\theta[t E_t]=J_+,\qquad
 \|g-y\|_1+\sum_G d_G\le P E_t .
\end{equation}
These follow from threshold integration \eqref{basics:extension}
and Lemma~\ref{prices:counts} in the bins. The absolute
pilot of Lemma~\ref{pilot:absolute} on the active suffix of each
group quotient samples $y(C)$ there. Its width is at most $d_G$
by extending orders with the same prefix. Hence the total valid
scalar cap is at most $P(\sum_{C\ {\rm active}}|g(C)|+E_t)$.

To recover $g-y$, reverse the following sorting paths.
\begin{enumerate}
\item At an exact $q$ tie $I$, stably sort both the original order
and the count-sorted order by the binary digits of their signatures.
Offset each slot to a fixed nonnegative polynomial range.
The two orders coalesce since they agree inside each signature.
Reverse the second path. Use the full-cut grids of
Lemma~\ref{basics:grid}, retaining inverted
cells. Summed over ties the scalar cap is twice $H_t$, the sum
of the bit widths in their respective tie minors.

A bit cut is an alternating union of slot intervals. Its symmetric
width is at most the sum of widths at their boundaries, as in
Lemma~\ref{pilot:transport}. For one signed score, the expected
sum of threshold widths in $I$ multiplied by $t$ is
$J_{q|_I}^I(z^l|_I)$ by integration since $q$ is constant
there. Each boundary is used in at most $P$ bits. Thus
$\E_\theta[t H_t]\le P J_+$ by \eqref{support:locals}.
\item Merge the count-sorted ties in each bin by a binary tree on
lattice positions. Each merge exchanges only strictly inverted
runs, using $P$ rectangles since there are $P$ counts. Each mass
is available by four calls. Their total is at most $E_t$, since
each exchange gains at least its mass in count score and the tie
sorts also gave nonnegative net gains.
\item To collect signatures in each $G$, stably promote bits of
their target ranks. Full-cut sampling as in the first step costs
at most $P d_G$ in scalar cap.
\end{enumerate}
Use cap mixtures from \S\ref{sec:pilot}. A correction
$\lambda(e_i-e_j)$ gives $2\lambda v_{C(i)}$ or
$-2\lambda v_{C(j)}$ with equal probability. Thus $2R_t$ times
each scalar cap suffices, including the absolute pilot, which
simply uses $v_C$. The mean is \eqref{prices:telescope} up to its
absolute-pilot errors. Since $R_t^{-1}$ is polynomially bounded,
increasing the pilot accuracy exponent gives the stated bias.
Doubling the total cap guarantees $T_+\le M$ by transport duality.

On valid pilots the cap is bounded by a deterministic function of
the input and phase with expectation at most $P(A T_++J_+)$ by
\eqref{prices:mass}, \eqref{prices:onelevel} and the bound on $H_t$.
Take the least measured cap from $O_C(\log n)$ independent phase
trials. Markov's inequality and a union bound over calibrations
give \eqref{prices:scale} except with probability at most $n^{-C}$,
including zero expectation.

\paragraph{Installation.}
Keep records for all phases by sweeping one period separately at
each level. For the merges use a fixed binary tree on the lattice,
storing nonempty nodes whose occupied positions lie in one bin.
The maximal such nodes cover each bin in $P$ pieces by dyadic
interval decomposition. Finish their merge in that bin. A node
uses only its own labels and the set preceding it in the original
order. At a slot event for one pair $(q_i,z_i^l)$ only one leaf
changes. At a plain event a whole leaf moves between neighboring
bins. Recompute the leaf, its ancestors as applicable, and the
final records of the old and new bins, including collection and
the absolute pilots. This costs $P$ calls per event, even for a
large tie. Simultaneous events use the union of their paths.
Each scalar slot changes once per period. Including initialization
this costs $P(Q+n/A)$ calls. Parent representatives enter only the
output map. Look up a common phase by reducing it modulo each
period. Use the joint refinement of all phase intervals, including
stored breakpoints at later trials, drawing interior points with
probabilities proportional to length (or rational approximations
within factor two). This finite calculation needs no queries.
\end{proof}

\subsection{Repair from the original records}\label{prices:repair}

At a changed geometry use fresh global phase trials. At each trial
look up the original records. Trace all still-displaced labels from
their original to current positions, including changes of field
values or tie priority at fixed positions.
Follow each birth label on a split or merge, and trace a pin
to its endpoint. Rebuild
the traversed leaves and ancestors and the final records in traversed
bins. Outside these traces the nodes have the same contents, keys
and whole preceding sets after expansion. Pins at one are in the
new fixed prefix, and pins at zero are excluded, agreeing with the
old sets beyond the trace. The same minor differences are therefore
available despite any change of normalization.

Let $Z$ be the set of traced birth labels and $\delta_i$ their
absolute displacements in $q$. A key change at $\delta_i=0$
touches only its leaf, ancestors and bin at the looked-up phase.
The cost is at most
\begin{equation}\label{prices:local-cost}
 P\sum_{i\in Z} (1+\delta_i/\zeta)
       \le P k^{112}\rho^{12}
\end{equation}
when $O(k^{92})$ labels change by $O(\rej+w)$, as here.
Conditional on earlier observations at a fixed input the deterministic
phase bound applies to the new geometry. Take a union bound over
pilot failures when records are created and phase trial failures
when used. This suffices for any polynomially bounded adaptive run
by increasing $C$, without independence of the reused estimates.

\section{Measuring the base directions}\label{sec:angular}

A width decomposes into masses of rectangles between two threshold
sets. We measure the full mass profile, choose a few thresholds in
each short interval, and prepare the changes of order only there.
One shifted mesh suffices for both the price estimates and the
groups used by the pressure test. We give that construction also
for use in \S\ref{sec:sparse}.

\subsection{Geometric input and conclusion}

Work on the current quotient, with normalized function $f$, extension
$F$, center $q$ and greedy vector $g$ in a prescribed decreasing
$q$ order. Unless specified otherwise labels here are atoms and
$d_{ij}=d^G_{ij}$ is the conditional disagreement between their
representatives. We use the following public data and comparisons,
whose persistence will be checked separately.

The positions in $[0,1]$ lie on a dyadic mesh
$\zeta\asymp1/(n\rho^{12})$, with at most $Q$ occupied positions.
There is a metric $\mu$ with
\begin{equation}\label{angular:metric}
 \Db(i,j)=\mu_{ij}+|q_i-q_j|/16,\qquad
 \mu_{ij}\ge d_{\min}\asymp1/(n\rho^{10})\quad(i\ne j).
\end{equation}
For sampling use a fixed dyadic lower estimate $d_{\min}$.
Copies of one atom count once. Distinct atoms tied at the same
$q$ share one occupied position but remain separate labels.
We allow prospective positions and both fixed vertices for
constructing fields. Only distinct live atoms need satisfy the floor.

For $a_i\in[a_{\min},a_{\max}]$, $a_{\min}=1/(\rho^8\sqrt n)$,
$a_{\max}=k^4/\sqrt n$, put $a_{ij}=\max(a_i,a_j)$ and
\[
 \psi(t)=\min\{t/\rho^8,\sqrt{t/n}/\rho^8,1/(n\rho^{10})+t/k^{25}\},
 \qquad G_a(t)=at+\psi(t).
\]
With $b=k^{-30}$ and $\nu=O(k^{34}\ln(2n)/\sqrt n)$ assume
\begin{align}
 C^{-1}G_{a_{ij}}(d_{ij})\le\mu_{ij}
     &\le C G_{a_{ij}}(d_{ij})+
                  \nu(|q_i-q_j|+\rej+w), \label{angular:mu}\\
 |\log a_i-\log a_j|
     &\le C\ln(2n)(|q_i-q_j|+\rej+w)/b . \label{angular:smooth}
\end{align}
A $q$-interval of length at most $P A a_{\max}$ with some coefficient
above $2a_{\min}$ contains at most $m=\ceil{n/k^{10}}$ atoms.
Here $A\asymp\rho^2$ is dyadic. All atoms of an unexpanded treated
slab have one position separated by $\Omega(w)$ from every other
position, with $w\asymp\rho^{10}/n$. Their tree bound in
Lemma~\ref{pressure:mixed} is $O(k\tau_0)=O(k^{11}/n)$.
Elsewhere use singletons after conditional identifications.
For each such slab $S$ use a bound $L_S$ on the maximum symmetric
width of its minor on atoms, and put $B_{\rm sl}=w\sum_S L_S$.

We allow a larger payment metric $D_+\ge\Db$ of polynomial aspect
ratio. Given the primary fields $\mathcal Z$ below, we use
$P$ bounded dyadic auxiliary fields such that
\[
 \mathcal Z_+=\mathcal Z\cup\mathcal Z_{\rm aux},\qquad
 D_+(i,j)\le P\max_{z\in\mathcal Z_+}|z_i-z_j|,\qquad
 J_+=\Jb+J_{\rm aux}=\sum_{z\in\mathcal Z_+}J_q(z).
\]
Only the primary fields are folded. The auxiliary sum $J_{\rm aux}$
is an analytical bound. The unaugmented case takes $D_+=\Db$.

\begin{lemma}[Base angular measurements]\label{angular:base}
There are $P$ primary fields separating $\Db$ within a factor $P$,
with Lipschitz constants at most $P A$. One can measure
$\Jb=\sum_{z\in\mathcal Z}J_q(z)$ exactly and prepare $P$ families
of disjoint windows with measured masses $B'$ satisfying
\begin{equation}\label{angular:exposures}
   \max B'\le\Jb\le P\max B'+P\rho^{-10}B_{\rm sl}.
\end{equation}
An empty maximum is zero. In a nonzero family the scale $h$ is
common and $B'=2h\sum_I p_I H_I$, with public probabilities $p_I$
and measured rectangle masses $H_I$. For each permitted setting of
the orders in Lemma~\ref{pressure:clock}, independently activate the
windows with probabilities $p_I$, retaining the reference order in
inactive windows. The resulting order $\pi$ satisfies
\begin{equation}\label{angular:paid}
 \E_{\rm act}\ell(q,\pi)\le P J_+,\qquad
 \E_{\rm act}g^\pi-g\ \text{has a signed sampler of cap }P A J_+
                         \text{ in }D_+ .
\end{equation}
Both bounds have measured upper estimates. Each signed draw costs
$P$ fresh evaluations and uses an actual adjacent exchange with
its preceding set. Its scalar is bounded by $P n\rho^{12} J_+$.
Under the conditional and slack hypotheses of
Lemma~\ref{pressure:clock}, with $\Lambda$ as in
\eqref{pressure:budget}, each family satisfies
\begin{equation}\label{angular:pressure}
                         \Nav{B'}\le P\rho^{-4}\Lambda .
\end{equation}
The pressure experiment also costs $P$ fresh evaluations.

Installation takes $P(Q A^2+n/A)$ evaluations. Under the locality
conditions below, a change confined to $l$ intervals of length
$O(\rej+w)$ costs at most $P l n^{.51}$ evaluations. The estimates
hold on simultaneous valid calibrations. At fixed input their failure
probability can be made smaller than any prescribed inverse polynomial
over a polynomial capped run.
\end{lemma}

\subsection{The fields and their folds}

For dyadic $a$ from a fixed upper bound for the diameter down to
$d_{\min}/P$ take the clipped maps $x$ of Lemma~\ref{pilot:separate}
with range $[0,2a]$ in $\mu$, on the public list of $O(n)$ positions.
For each pair at distance in $[a,2a)$ a map gives gap
$\gtrsim a/\ln(2n)$, also after any fixed constant downscaling.
Use ramps
\[
            r_i=\clip_{[0,a]} A(x_i-t),\qquad 0\le t\le 2a.
\]
For uniform $t$ each position is in the open transition with probability
at most $1/(2A)$. For a witnessed pair a central portion of its gap
gives opposite plateaus with margins $\gtrsim a/\ln(2n)$ in the raw
coordinate, since $1/A=o(1/\ln(2n))$. Discard choices with more
than $C n\ln^2(2n)/A$ transition positions. By Markov's inequality
we discard probability $O(1/\ln^2(2n))$, so $O(\ln^2(2n))$ choices
per map suffice by a union bound. They can be found by finite public
search with no evaluations.

We state what is needed of later versions. Each raw ramp is
$P A$-Lipschitz for the current $\mu$, and every live pair has
opposite plateau witnesses at some span at least $\mu_{ij}/P$.
The outer hundredths of a ramp suffice in place of the exact
plateaus. The transition count is needed only at installation.
One may reserve constant slots, and for supplementary maps on a
pseudometric with a hub subtract its value and take the positive
and negative parts separately. One part keeps half a witnessed gap
and the ramps vanish at points identified with the hub.

To preserve gaps at all later folds, transform each ramp by a
nondecreasing map of $[0,a]$ to itself. With $b_a=\log_2(a/\zeta)$
an integer, recurse for $b_a$ steps. Make the middle fraction
$\eps=1/(100(b_a+1))$ of each current domain interval constant
at its image midpoint and assign its two remaining intervals to
the corresponding halves. Interpolate linearly on the final intervals.
The map fixes the endpoints and has slopes at most
$(1-\eps)^{-b_a}<2$. Round the result to the nearest multiple of
$\zeta$ with a fixed tie rule. The rounded fields are still
$P A$-Lipschitz for $\mu$ on live labels since $\zeta=o(d_{\min})$.
Adjoin $q/16$, of zero centered width. This gives
\begin{equation}\label{angular:separate}
                  \Db(i,j)\le P\max_{z\in\mathcal Z}|z_i-z_j|.
\end{equation}

Starting with a rounded ramp at span $a$, at each span $a'$ subtract
$a'/2$ to get $\phi$, then use $|\phi|$ at the next half span.
Include the step at $\zeta$, whose output is constant. Put $h=2a'$
so $|\phi|\le h/4$, and write
\[
 T^\pm=\{q\pm\phi\ge\theta\},\quad K=T^+\cap T^-,\quad
 V_\pm=T^\pm\setminus K,\qquad H(\theta)=\Delta^K(V_+,V_-).
\]
The union and intersection are the upper sets for $q\pm|\phi|$.
By \eqref{basics:extension} and invariance under common translation,
\begin{equation}\label{angular:fold}
 J_q(\phi)-J_q(|\phi|)=\int_{\R}H(\theta)\dd\theta,\qquad
 \Jb=\sum_{\text{ramps and spans}}\int_{\R}H(\theta)\dd\theta .
\end{equation}
This identity holds also on every restricted list in a minor.

On opposite sides the signs of $\phi$ are strictly opposite and
$|q_i-q_j|\le h/2$. Moreover
\begin{equation}\label{angular:opposite}
                         \mu_{ij}\ge h/(P A).
\end{equation}
Indeed reflection takes each half isometrically to the next range,
so opposite signs require crossing a midpoint of a dyadic interval
of length $a'$ on the original image. For $a'>\zeta$ this is a grid
point. The values straddled it strictly before rounding. Its inverse
image contains a flat interval of length
$\eps a'(1-\eps)^{\log_2(a/a')}\gtrsim a'/\ln(2n)$.
Use the raw ramp Lipschitz bound. At $a'=\zeta$ use
\eqref{angular:metric} directly.

Use windows $I=[jh,(j+1)h)$ enlarged by $h/4$ on either side to
$I^+$. Enlargements are disjoint at each parity of $j$.
Use also $I^+$ for the labels with positions in this interval.
Their minor takes the preceding $q$ prefix, with reference vector
$g_I$. For interior $\theta\in I$ both masks outside $I^+$ are
precisely this prefix. Thus $H$ is unchanged in the minor. Write
\[
 B_I=\int_I H(\theta)\dd\theta,\qquad
 J_I=\sum_{z\in\mathcal Z_+}J^{I^+}_{q|_{I^+}}(z|_{I^+}).
\]
We have $B_I\le J_I$ by \eqref{angular:fold} in the minor and
$\sum_I J_I\le J_+$ for each parity at a fixed fold by
\eqref{basics:local}. Only $B_I$ is read. At installation there are
at most $2Q+P n/A$ distinct pairs $(q_i,\phi_i)$ by the transition
count. Sort the breakpoints $q_i\pm\phi_i$ and use four evaluations
per constant interval of the full profile. Splitting intervals at
window boundaries costs no queries. Their integrals give all $B_I$
and hence $\Jb$ by \eqref{angular:fold}.

\subsection{One mesh and one prescribed rectangle}

Here $I^+$ can be any consecutive interval of the reference order
of $q$-span at most $2h$. In its normalized minor take a list
$\mathcal W_I$ of at most $P$ fields separating the payment metric
$D_+$ within a factor $P$. Write $J_I$ for the sum of their local
widths. We allow any prescribed pair $T^\pm$ in the minor, using
$K,V_\pm,H$ as above. Set $Y=2\ind_{T^+}+\ind_{T^-}$, interchanging
the signs to put the desired side first.

Take a mesh $u\le h$, $a=h/u$, and use the upper masks of
$q\pm z$ at the boundaries of shifted $u$ grids, for a nonempty
sublist of $\mathcal W_I$. A zero field may be added to give plain
$q$ masks. Use finite ranges of slots containing the scores, and let
$\mathcal M$ be this multiset of masks. The signature records every
slot. Require that equal signatures imply $D_+$-diameter at most
$P u$. For the full list this follows by subtracting the two signed
scores. If $C$ counts membership in $\mathcal M$ and $m_z$ fields
are gridded, cancellation gives, for some constant $c$,
\begin{equation}\label{angular:counts}
                   |uC_i-2m_z q_i-c|\le 2m_z u .
\end{equation}
Thus there are at most $P a$ keys $(Y,C)$ and each count has
$q$-span $O(u)$. With $e_y(S)=f_I(S)-y(S)$ for a local base $y$
define the analytical quantity
\begin{equation}\label{angular:energy}
 E_\theta=h\big(e_{g_I}(T^+)+e_{g_I}(T^-)\big)
                    +u\sum_{M\in\mathcal M}e_{g_I}(M).
\end{equation}

\begin{lemma}[One window]\label{angular:window}
Stably sort by decreasing $(Y,C)$. On each of $V_+,V_-$ keep
the count groups in this order. Inside a group, collect equal
signatures as tiles in any order, retaining each tile's interior.
Allow any interleaving of the two resulting lists, leaving the
prefix and suffix in their sorted orders. For every such change
from the reference order, common measured upper bounds $M_\theta$
for the loss at $q$ and $L_\theta$ for a signed sampler of the
price change in $D_+$ satisfy, on valid calibration,
\begin{align}
 M_\theta&\le P(J_I+E_\theta+hH),\label{angular:loss}\\
 L_\theta&\le P a(J_I+E_\theta+hH).\label{angular:cap}
\end{align}
Preparation costs $P a^2$ evaluations per occupied $q$ position.
A draw costs $P$ evaluations and uses the actual endpoints and
prefix of an adjacent exchange. Its scalar is bounded by
$L_\theta/d_{\min}$.
\end{lemma}

\begin{proof}
Write $V=J_I+E_\theta+hH$. Use the score $uW=u(C+\beta Y)$ with
$\beta=1+\floor{\max_i C_i-\min_i C_i+h/u}$ on a nonempty
window. By \eqref{angular:counts}, $\beta\le P a$ regardless
of any common offset. The sum of residuals on the masks defining this score,
weighted by their positive coefficients, starts at most $P E_\theta$
and falls by exactly the gain in score.

\paragraph{Stable merging.}
Use a binary tree on the ordered mesh positions with logarithmic
depth, suppressing empty parts. Sort within each $q$ tie first.
This has zero $q$ loss and nonnegative gain at $uW$. Install one
pilot from Lemma~\ref{pilot:transport} on individual labels of
each tie. Their total cap is at most $P J_I$ by
Lemma~\ref{prices:joint} with zero spans and singleton tiles.

Merge the sorted child runs $G_1,\dots,G_r$ and $H_1,\dots,H_s$
of constant key. Exchange each strictly inverted pair $G_i,H_j$
at round $r-i+j$. These are adjacent whole-run exchanges. Indeed
$H_j$ has already passed every $G_{i'}$ with $i'>i$, and all
$H_{j'}$ with $j'<j$ have passed $G_i$, by the same strict
inversion and the child orders. Each round consists of disjoint
pairs. There are at most $P a$ rounds and $P a^2$ pairs per node.
Use the nodes at one depth in parallel, padding with empty rounds.

For an exchanged pair $D$ write $c_D$ for its four-corner mass,
and take $t_D=h$ if the $Y$ values differ, $t_D=u$ otherwise.
The gain at $uW$ is at least $t_D c_D$. The joint $q$-span is
$O(t_D)$, since in the equal-$Y$ case every compared pair is in
the original child order at $q$ and has inverted counts, so
\eqref{angular:counts} applies. By Lemma~\ref{basics:grid} we can
use the measured loss bound
\[
         M^0_\theta=C_0\sum_{\rm merge} t_D c_D\le P E_\theta
\]
at every merge boundary, for a sufficiently large absolute $C_0$.

\paragraph{Collection and crossing.}
In the sorted order $V_+,V_-$ are consecutive after $K$.
For each group $G$ of the two sides let $d_G$ be the maximum
symmetric width on unions of its tiles in its minor at this order.
Since the weighted residual bounds the $u$-weighted grid residual,
Lemma~\ref{prices:counts} gives $u\sum_G d_G\le P E_\theta$.
Use one transport pilot per group. In every tile pilot here and
below, take the representative distance plus twice a common
diameter bound $P u$ on distinct tiles, dominating the actual
endpoint distances. Since each group has span $O(u)$, the
measured caps $L_G$ in $D_+$ satisfy
\[
                   \sum_G L_G\le P(J_I+E_\theta)
\]
by \eqref{prices:diameter} at loss $M^0_\theta$.
Collecting the tiles in $G$ changes the score at $q$ by at most
$16L_G$, by taking the mean of the signed sample and using
$|q_i-q_j|\le16D_+(i,j)$. The score $uW$ is unchanged.
Any subsequent interleaving uses part of a full mixed grid of
mass $H$ and $q$-span at most $2h$. Thus \eqref{angular:loss}
holds with
\[
           M_\theta=M^0_\theta+16\sum_G L_G+2hH .
\]

For the cap calculation perform the full crossing of the two
lists by the same diagonal schedule, this time on their groups.
Every pair $D$ has $t_D=h$ and $\sum_D c_D=H$.
Each changes both scores $q,uW$ by at most $P h c_D$ in
absolute value. At every layer boundary, including in the earlier
merges, both the $q$ loss and the weighted residual are at most
$P V$. The prefixes as sets for this crossing and the partitions
of the groups do not depend on the permutations within groups.

\paragraph{Paying for a layer.}
At any one layer of merges or of the full crossing, use the disjoint
run pairs at their actual prefixes. Partition each run into
signature tiles, keeping tiles from different runs distinct.
Now $d_G$ denotes the maximum width on unions of these tiles of
a run at this layer. Again $u\sum_G d_G\le P V$ by
Lemma~\ref{prices:counts}. For the joint quotient of a pair
$D=(G,G')$ its width $d_D$ is at most $d_G+d_{G'}+2c_D$ by
Lemma~\ref{prices:joint} applied to these two runs. Hence
$u\sum_D d_D\le P V$.

We can omit the span term in \eqref{prices:diameter}. Indeed, realize
simultaneously any joint tile orders on the pairs, with fixed
interiors. First collect tiles in the desired restriction within
each run separately, at total score cost at most $P u\sum_G d_G$.
Then interleave each pair, at cost at most $P\sum_D t_D c_D$.
These bounds give loss at most $P V$ for both maximizing
concatenations as well. Apply Lemmas~\ref{prices:joint} and
\ref{pilot:transport} with tile metric as above. The sum of
measured caps on the layer is at most $P V$. Summing over
the $P a$ layers of all depths and the terminal crossing and
adding the tie and collection pilots gives \eqref{angular:cap}.

\paragraph{Using the stored terms.}
For a partial crossing of $G_1\cdots G_r$ with $H_1\cdots H_s$,
use one comparison for each pair $G_i,H_j$, from $G_iH_j$ to
the requested interleaving restricted to these groups, after
\[
                      K\cup\bigcup_{l<i}G_l\cup\bigcup_{l<j}H_l .
\]
This is exactly its full-crossing prefix. The comparisons add to
the desired price change by Lemma~\ref{basics:grid}. Each inverted
atom pair occurs once, with that prefix and the two strict
within-group prefixes in both calculations. This identity holds
also for internal bases determined by the preceding set and the
fixed internal convention.

In every comparison the two orders agree within each tile, even
when starting with interleaved tiles. The paths of
Lemma~\ref{pilot:transport} therefore return the actual atom
difference and its true prefixes. Mix all the comparisons by
their measured caps as in \S\ref{sec:pilot}, using zero at zero
total. This proves the claimed law and scalar bound.

A leaf, a merge node and the terminal step at the root each cost
at most $P a^2$ evaluations. Up to logarithmic factors there are
at most as many nodes as occupied positions. A merge record uses
only the node's original preceding set, its labels, the relative
keys, the signature equality classes, and its metric data. Use fixed
local tie rules and tile representatives. In particular adding
constants to all slots of a given score on this node, or replacing
a constant $Y$ there by another constant, preserves its required
records. The score $uW$ is used only to prove the estimates.
Collection and the joint pilots for the crossing are needed only
at the root.
\end{proof}

\subsection{Choosing and using a measured trial}

For the next lemma let $\theta$ vary on an interval $I$ of length
$h$. The masks $T^\pm$ may be prescribed step functions of
$\theta$. Assume the measured profile $H(\theta)$ is constant on
pieces of length at least $h/n^{O(1)}$. Write $b_I=\int_I H$.
For comparison take $\theta$ uniform and the grid phases each
marginally uniform on one mesh period. Assume
\begin{equation}\label{angular:energyavg}
 \E_{\rm unif}\,h\big(e_{g_I}(T^+)+e_{g_I}(T^-)\big)\le P J_I .
\end{equation}
Then $b_I\le P J_I$ by nonnegativity of the residuals on the
intersection and union. Also $\E_{\rm unif}E_\theta\le P J_I$.
Indeed, integrating the grid sum with its multiplier $u$ gives
the integral of each threshold residual over the line. The two
signs of a field give $J_q(z)$ in the minor by
\eqref{basics:extension}. Independence of the phases
is unnecessary. For the primary folds, \eqref{angular:energyavg}
holds with constant one by extending the two integrals to the
whole line, giving the local width of $\phi$, at most $J_I$ by
\eqref{angular:fold}. Here $b_I=B_I$ and the pieces have lengths
at least $\zeta/2$.

\begin{lemma}[Trial selection]\label{angular:selection}
Skip $b_I=0$. Otherwise draw $\theta$ with density $H/b_I$,
keeping the comparison law of the phases given $\theta$. Reject
if $hH<b_I/2$. On acceptance let $p$ be the largest dyadic power
at most $b_I/(2hH)$. Thus $0<p\le1$ and
\begin{equation}\label{angular:rounded}
                       b_I/2\le 2hpH\le b_I .
\end{equation}
Apply Lemma~\ref{angular:window} on acceptance. Run
$C\ceil{\log_2(2n)}$ trials and select the least measured score
$p(M_\theta+L_\theta/a)$ among the accepted trials. Declare
calibration failure if all are rejected. At fixed input with fresh
independent trials, except with any prescribed inverse polynomial
probability, some trial is accepted and on valid calibrations the
selected records satisfy
\begin{equation}\label{angular:trial}
                        p_I(M_I+L_I/a)\le P J_I .
\end{equation}
\end{lemma}

\begin{proof}
Rejection has probability at most $1/2$. For
$V=J_I+E_\theta+hH$, at fixed input before any new pilot randomness,
\[
 \E_{\rm draw}\big[\ind_{\rm accept}p V\big]
                 \le \tfrac12 \E_{\rm unif} V\le P J_I .
\]
Thus with probability at least $1/4$ a trial is accepted and
$pV\le P J_I$ after increasing the constant. This event only
involves the threshold and phases. Amplify it first. Whenever
there is such a trial and all calibrations are valid,
\eqref{angular:loss}--\eqref{angular:cap} imply
\eqref{angular:trial} by minimality. No conditioning on future
pilot successes is needed. This last implication also applies
to stored phases once the existence of a good trial is justified
for them separately.

All choices use the finite observation convention of
\S\ref{transfer:ratios}. In the applications the thresholds and
shifts can be sampled by subdividing into constant pieces with
rational breakpoints. Choose the profile piece by its measured
integral using ratio coins. The length bound gives
$p\ge n^{-O(1)}$ on acceptance. Thus only $O(\log(2n))$ powers
need be considered. The comparisons, including at zero and in
choosing the least score, use signs of rational affine forms.
Neither $E_\theta$ nor $J_I$ has to be read.
\end{proof}

\begin{lemma}[Activated orders]\label{angular:average}
For disjoint minor intervals with the preceding records and
any fixed setting of their allowed orders, let $y_I$ be the
active local greedy vectors. The activation average obeys
\[
 \E_{\rm act}g^\pi-g=\sum_I p_I(y_I-g_I),\qquad
 \E_{\rm act}\ell(q,\pi)\le\sum_I p_I M_I .
\]
The difference has a signed sample of cap $L'=\sum_I p_I L_I$
in $D_+$ and scalar bound $L'/d_{\min}$, using $P$ fresh queries.
At common scale $h$ the family for pressure has measured mass
$B'=2h\sum_Ip_I H_I$, where $H_I$ is the selected mass.
A cell in any chosen side orders is drawn with probability
proportional to $p_I$ times its true mass using $P$ fresh queries.
\end{lemma}

\begin{proof}
Changes within the intervals preserve the exterior prefixes as sets,
giving both activation statements. Choose a local sample with weights
$p_I L_I$ and rescale to the total as in \S\ref{sec:pilot}.
Use zero at zero cap. For the cell draw choose the interval with
weights $p_I H_I$ and use Lemma~\ref{basics:grid}. Each selection
uses ratio coins. The activations themselves need never be drawn.

An exact coordinate of the average requires only the prefix
differences of the two relevant orders. For a canonical internal
lift the signed paths telescope also on the individual labels if the
lift in each atom is determined by its actual prefix. If at a swap
of mass $c$ the changes on the two atoms have opposite signs and
total magnitude $c$ on each, sample one endpoint in each according
to these changes divided by $c$. This preserves the scalar. A zero
cell gives zero. Only the sampled swap needs this additional lift,
whose cost is accounted for separately.
\end{proof}

\subsection{Choosing the test at a primary fold}

For $h<h_0=1/n$ omit windows whose enlargement meets an unexpanded
treated slab. Since $h=o(w)$, such an enlargement contains just
that slab. Each rectangle mass there is at most $L_S$ by extending
one side to a full cut with the prescribed prefix first on the
complement. Thus $B_I\le h L_S$. There are constantly many such
windows per slab per fold, so the omitted sum is at most
\begin{equation}\label{angular:omit}
                       P(h_0/w) B_{\rm sl}\le P\rho^{-10}B_{\rm sl}.
\end{equation}

In a retained window with $B_I>0$ every opposite pair satisfies
$h\le P A G_{a_{ij}}(d_{ij})$ by \eqref{angular:mu} and
\eqref{angular:opposite}. Indeed $|q_i-q_j|\le h/2$,
$P A\nu=o(1)$ and $P A\nu(\rej+w)=o(\zeta)$.
In particular $h\le P A k^4/\sqrt n$. All coefficients in
$I^+$ are within a factor two by \eqref{angular:smooth}.
Take $a_*=\max_{i\in I^+}a_i$. For a sufficiently large fixed
polylogarithm $P_1$ let $s$ be the largest dyadic at most the
solution $s_*\le1$ of $G_{a_*}(s_*)=h/(P_1 A)$, which exists
by a contact. Since $G_{a_*}$ is increasing, concave and zero
at zero, $h\le 2P_1 A G_{a_*}(s)$ and
\begin{align}
 d_{ij}&\ge s\qquad(i,j\text{ on opposite sides}),\label{angular:cross}\\
 \Db(i,j)&\ge \frac{h}{P A}\min\{1,d_{ij}/s\}
                        \qquad(i,j\in I^+).\label{angular:inside}
\end{align}
The second line uses the lower bound in \eqref{angular:mu}
and coefficient comparability. We may increase $s$ to the
dyadic lower estimate of the positive conditional floor, preserving
all three inequalities. For $h\ge h_0$ use
$G_{a_*}(s)\le1/(n\rho^{10})+2s/k^{25}$ to get
$s\gtrsim k^{25}/(P n\rho^2)$. This dominates $k\tau_0=k^{11}/n$.
At smaller $h$ only singleton or unanimous atoms remain. This
verifies the first case of Lemma~\ref{pressure:mixed}.

For $s\le(k^4\rho^8)^{-2}$ or $a_*\le2a_{\min}$ use two moving
sides. Then $a_*\sqrt{ns}\le2/\rho^8$, so the square root arm gives
\begin{equation}\label{angular:dense}
                         h\sqrt{n/s}\le P A/\rho^8 .
\end{equation}
Otherwise there are at most $m$ atoms in $I^+$ by the density
hypothesis, and $\psi(s)/s\le1/(\rho^8\sqrt{ns})\le k^4/\sqrt n$.
Use one moving side, with
\begin{equation}\label{angular:sparse}
                       (h/s)\sqrt m\le P A/k .
\end{equation}

Take the full gridded list $\mathcal Z_+$ in
Lemma~\ref{angular:window}, with one uniform shift and dyadic
$u\asymp h/(A\ln^C(2n))$. The factor in the signature diameter
$P u$ is fixed before taking $C$ sufficiently large. By
\eqref{angular:inside} each tile then has representative
$d$-diameter at most $s/\ln^4(2n)$. Each list has at most $P A$
groups. Split the windows by ramp, span, parity, test type and
dyadic $s$, giving only $P$ families. The classification can be
repeated by public arithmetic as the conditional distances change.

Apply Lemmas~\ref{angular:selection} and \ref{angular:average}.
Equation \eqref{angular:rounded} together with
\eqref{angular:fold} and \eqref{angular:omit} gives
\eqref{angular:exposures}. Since $a=h/u\le P A$, summing
\eqref{angular:trial} gives \eqref{angular:paid}, with scalar cap
$P A J_+/d_{\min}\le P n\rho^{12}J_+$. Finally use
Lemma~\ref{pressure:clock} with $R=h$ and $\chi=1/A$.
Equations \eqref{angular:dense}--\eqref{angular:sparse} give
factors $P A^2/\rho^8$ and $P A^2/k$, both at most $P\rho^{-4}$.
This proves \eqref{angular:pressure}.

\subsection{Installation and changes of position}

At the first live installation, after the birth filter and
conditional checks, measure the profiles at cost $P(Q+n/A)$.
Only the slots and initial maps need to be reserved at birth.
Only the sampled thresholds need the pilots of
Lemma~\ref{angular:window}. At each fold and parity the numbers
of occupied positions in the enlargements sum to at most $Q$.
Thus including all candidate trials costs $P Q A^2$. For
$Q\le P n/\rho^{10}$ the total is at most $P n/\rho^2$.

Compare a later version directly to the stored installation.
Reserve the direction names, spans, rounding conventions and tie
rules from the start, with zero placeholders as necessary.
Cover all changed positions by $l$ intervals of length
$O(\rej+w)$ on the $q$ line. Include all traces between old and
new positions, every changed field entry even at a fixed position,
every label of an exposed slab and the traces of pins to their
fixed endpoints. Follow birth labels when atoms change.
Outside these intervals assume the same labels and fields with
payment distances comparable in both directions to their stored
values by fixed constants.

For each fold rebuild the windows whose enlargements meet any
covering interval. In every other nonempty enlargement the
membership and preceding set are unchanged on original labels.
Indeed a changed exterior label stays strictly on one side of the
enlargement and belongs to both threshold sets or to neither,
since $|\phi|\le h/4$. A label pinned in was already in the
preceding set there, and a label pinned out was absent. Thus the
minor, including every original set used by the pilots, and its
entire mass profile are unchanged. Normalization constants cancel.
This also preserves the analytical local width $J_I$. A stored
metric cap can be enlarged by a fixed factor to cover the current
distances, preserving \eqref{angular:trial} up to that factor.
The previous selections remain valid, independently of the new
public classification into families.

Use fresh profiles and trials in each affected window. Only
$2\zeta\le h\le P A k^4/\sqrt n$ need be considered, since all
larger profiles vanish by the contact bound. For each covering
interval there are $O(1+(\rej+w)/h)$ affected windows per fold.
Even if every original label lies in one such window, the number
of occupied positions and the number of different breakpoints
there are each $O(1+h/\zeta)$, by the $\zeta/2$ grid. Rebuild the
profile in its entire minor, then run all its trials. The cost per
covering interval over all folds is at most
\begin{equation}\label{angular:update}
 P A^2 \max_{2\zeta\le h\le P A k^4/\sqrt n}
       (1+(\rej+w)/h)(1+h/\zeta)
 \le P A^2\big(1+k^{20}\rho^{12}+A k^4\sqrt n\,\rho^{12}\big)
 \le P n^{.51}.
\end{equation}
This uses no restriction on the displacement of an auxiliary
score at a changed position.

For each fixed input the estimates at every new installation or
rebuild apply given the history before its fresh draws. Choose
the logarithmic repetition constants and take a union bound over
the polynomially many actual new records and selections in the
capped run. Reuse needs no new success event. This completes the
proof of Lemma~\ref{angular:base}.

\section{Measurements for a sparse direction}\label{sec:sparse}

A field supported on $K$ atoms can change the order of many other
prices. We keep the center $q$ and use the same window algorithm as
in \S\ref{sec:angular}. Two facts will keep the additional cost of
an installation at $P K$. On the exterior of the support the two
threshold sets are prefixes of the $q$ order. Also, most of the
merges used to prepare a sample can be measured before the support
is known.

Work on the quotient, with the reference order at $q$ and greedy
vector $g$. Use the nominal supports of \S\ref{sec:geometry}, with
the full original list of labels of the epoch, including both fixed
bits, for exterior minima. On this list each member of an atom has
the angular position of its representative. For a support $S$ at
coefficient $r$ write
\[
 l_{ij}=r\widehat d_{ij}+|q_i-q_j|/16,\qquad
 h_i=\min_{y\notin S} l_{iy},\qquad
 M^S_{ij}=\min(l_{ij},h_i+h_j).
\]
Here $\widehat d$ is the stored disagreement metric of
\S\ref{sec:updating}. Restrict the result to the representatives
in quotient calculations. Write $D_S=\max(\Db,M^S)$, so $\Ds$
is the maximum of the base metric and all these sparse terms.
There are at most $K=|S|\le \rho^{-1/2}/r^2$ supported atoms.
The two fixed bits are always exterior.

\begin{lemma}[Sparse measurements]\label{sparse:tests}
For each support we can add $P$ fields, zero on its exterior, such
that these fields and the base list separate $D_S$ within $P$.
The full list consequently separates $\Ds$ within $P$. Let
$\Js=\Jb+\sum_v J_q(v)$, summing over all the added fields.
There are $P$ families of disjoint windows with measured mixed masses
$H_I$, dyadic activation probabilities $p_I$ and a common period $R$
per family, giving
\begin{equation}\label{sparse:exposure}
 B'=2R\sum_I p_I H_I,\qquad
 B=\Jb+\sum_{\rm families} B',\qquad
                 \Js/P\le B\le P\Js .
\end{equation}
For each family and every fixed setting of the one-sided experiment
of Lemma~\ref{pressure:clock}, keep the original order in inactive
windows. Write $\pi$ for the resulting order after independent
activations. We have
\begin{equation}\label{sparse:actual}
 \E_{\rm act}\big(\ell(q,\pi)+W_{\Ds}(g^\pi-g)\big)\le P\Js .
\end{equation}
A signed pair of mean $\E_{\rm act} g^\pi-g$ follows actual
adjacent exchanges, with their true prefixes. Writing $L_I$ for
the measured caps in $D_+$, the metric and scalar caps satisfy
\begin{equation}\label{sparse:paid}
 \sum_I p_I L_I\le P\Js,\qquad
 \sum_I p_I L_I/d_{\min}\le P n\rho^{10}\Js ,
 \qquad d_{\min}\gtrsim 1/(n\rho^{10}).
\end{equation}
A fresh sample costs $P$ quotient evaluations. The separate
mixed-cell experiment also costs $P$ calls. Under the hypotheses
of Lemma~\ref{pressure:clock} with slack bound $\Lambda$,
\begin{equation}\label{sparse:pressure}
                    \Nav{B'}\le P\rho^{-1/4}\Lambda .
\end{equation}
The estimates apply on simultaneous valid calibrations, with the
fixed-input failure guarantee and costs given in
\S\ref{sparse:cost}.
\end{lemma}

\subsection{Separating fields and the stopping scale}

Let $\beta_0$ be a common inverse polylogarithm in
Lemma~\ref{support:comparison} for the base list in $\Db$,
using a bound valid throughout the epoch.
Choose a dyadic inverse polylogarithm $\alpha\le\beta_0/16$.
For each $r$ use a dyadic stopping span
\[
 T_r\asymp
 \begin{cases}
 k^{27}/n& r\le b,\\
 1/(n\rho^{11})& r>b .
 \end{cases}
\]
At all dyadic heights $h\le r$ with $\alpha h>T_r$ we will
construct raw fields $x$ in $[0,h]$, $1$-Lipschitz in $M^S$ and
zero on the exterior. We need witnesses only for distinct live
representatives with
\begin{equation}\label{sparse:need}
             \lambda=M^S_{ij}\ge 2\Db(i,j).
\end{equation}
For such a pair $r\widehat d_{ij}\ge\lambda/2\ge\Db(i,j)$.
Consequently $\lambda\le2r$. If $r\le b=k^{-30}$, the first
and third branches of $\psi(t)$ exceed $rt$ for $t>0$. The
square-root branch must then be at most $r\widehat d_{ij}$ at
$t=\widehat d_{ij}$, giving
\begin{equation}\label{sparse:low}
 \widehat d_{ij}\ge \frac{k^{60}}{n\rho^{16}},\qquad
 \Db(i,j)\ge \frac{k^{30}}{n\rho^{16}} .
\end{equation}
For $r>b$ use the base floor $1/(n\rho^{10})$ up to constants.
In both cases a dyadic $h\in[\lambda/8,\lambda/4]$ is included.

For a pseudometric of the form $M^S$, apply
Lemma~\ref{pilot:separate} with clipping height $h$. Subtract
each map's common value on the exterior and take its positive
and negative parts separately, scaling both by $1/8$. This gives
$P$ fields in $[0,h/8]$, each $1/8$-Lipschitz. Each pair at
distance at least $h$ has a gap at least $h/P$ in one of them.
For $r\ge n^{-1/3}$ use these fields directly at the current
geometry.

For $r<n^{-1/3}$ we need their values to persist at unchanged
positions. Use the same construction at the birth data, even
for a support installed later. In the direct cost $l^\circ$ use
$d^0$ and the original rounded angular positions, including
one midpoint for each treated slab. Write $M^{\circ,S}$ for this
contraction, distinguishing it from the one at the unrounded
birth means in \S\ref{sec:geometry}. Let $Z^\circ$ be the set
of all marks and exposed labels and put
$\delta_i=\rej\ind_{\{i\in Z^\circ\}}$.
By \S\ref{sec:updating}, off $Z^\circ$ the raw distances are within
a factor two of birth and the positions are unchanged. Everywhere
the raw comparison permits an additional $O(\rej)$ and positions
move by $O(\rej+w)=O(\rej)$. Thus
\[
 l^\circ_{ij}\le 2l_{ij}+C(\delta_i+\delta_j),\qquad
 l_{ij}\le 2l^\circ_{ij}+C(\delta_i+\delta_j).
\]
In particular $M^S\le 2M^{\circ,S}+4C\rej$ by the common exterior
sets. Given a birth map $x^0$, put
\begin{equation}\label{sparse:persist}
 x_i=\left(\min_j\{x_j^0+C\delta_j+l_{ij}\}-C\rej\right)_+ .
\end{equation}
The minimum is between $x_i^0-C\delta_i$ and $x_i^0+C\delta_i$
by the direct comparison and the choice $j=i$. Thus $x$ is
unchanged from the fixed value $(x_i^0-C\rej)_+$ off $Z^\circ$ and
vanishes on the entire exterior. It is $1$-Lipschitz in $l$,
hence also in $M^S$. For a pair in \eqref{sparse:need} at the
chosen height, $M^{\circ,S}_{ij}\ge h$ and $\rej=o(h/P)$ by
\eqref{sparse:low}. The required gaps survive the correction.
This construction takes no value queries.

Fix a polylogarithm $P_1$ so that the raw gap in these witnesses
is at least $h/P_1$. To obtain the measured fields $v$, take the
flat-portion map of \S\ref{sec:angular} on $[0,h]$, scale its
output by $\alpha$ and round once to the mesh $\zeta$. Use
$m=\log_2(\alpha h/T_r)$ subdivisions, with middle fraction
$1/(100(m+1)P_1)$ at each step. The nonzero slopes before scaling
lie in $[1,2]$ and the total length of the constant intervals
is at most $h/(100P_1)$. Thus the certified gaps retain at least
half their size before scaling. Since $T_r/\zeta$ exceeds any
fixed polylogarithm, rounding preserves the separation within
$P$. This proves the metric assertion of Lemma~\ref{sparse:tests}.
Moreover
\begin{equation}\label{sparse:lip}
             |v_i-v_j|\le 2\alpha M^S_{ij}+\zeta .
\end{equation}

Fold from initial span $\alpha h$ until the remaining span is
$T_r$. At span $a$ the period is $R=2a$. Subtract $a/2$ and
choose the sign of the resulting field $\phi$ so that it equals
$R/4$ on the exterior. Take $|\phi|$ as the next field.
Every midpoint is on the common lattice, and $R\le r$.
The remaining field has centered width at most $\Jb$.
Indeed its differences obey \eqref{sparse:lip} by contraction
and are also at most $T_r$. For $r>b$ use
$T_r=o(\beta_0 d_{\min})$. For $r\le b$ and
$\widehat d_{ij}\le k^{60}/(n\rho^{16})$, use
$r\widehat d_{ij}\le\psi(\widehat d_{ij})$, so $M^S_{ij}\le\Db(i,j)$.
For larger distances the second lower bound in
\eqref{sparse:low} holds by monotonicity of $\psi$ and dominates
$T_r/\beta_0$. Hence the remaining field is $\beta_0$-Lipschitz
in $\Db$ in every case. Apply Lemma~\ref{support:comparison}.

\subsection{Using two different thresholds}

Fix a support, a field and one of its folds. Use the windows
$I=[jR,(j+1)R)$ and their enlargements $I^+$ by $R/4$ at each end,
as in \S\ref{sec:angular}. The two parities of $j$ give separate
families. In the minor on the $q$ positions in $I^+$, with the entire
preceding set as prefix, put
\[
 A_y=\{q+\phi\ge y\},\qquad B_z=\{q-\phi\ge z\},\qquad
 H^0(\theta)=\mathcal D(A_\theta,B_\theta),
\]
where $\mathcal D(A,B)=f_I(A)+f_I(B)-f_I(A\cap B)-f_I(A\cup B)$.
Write $g_I$ for the original greedy vector restricted to this minor
and $e=f_I-g_I$ for its nonnegative residual. Let
$e_+(y)=e(A_y)$ and $e_-(z)=e(B_z)$. The fold identity
\eqref{angular:fold} in the minor gives
\begin{equation}\label{sparse:fold-local}
   \int_I(e_+(\theta)+e_-(\theta))\,\dd\theta
                  \le J_q^I(\phi)\le J_q^I(v).
\end{equation}
The superscript means restriction to the enlargement minor.
Indeed the first inequality extends the two nonnegative integrals
to the full threshold line. On $I$ the two full masks agree
outside the enlargement with its prefix. Thus summing
$\int_I H^0$ over both parities and all retained folds of $v$
gives $J_q(v)$ minus its remaining width.

Let $c=R/4$. Divide $I$ into halves, further splitting at all
$q_i\pm\phi_i,q_i\pm c$ for supported atoms in $I^+$. Call each
resulting interval a run. Throughout a run, $A_y$ deletes a
fixed subset from the tight prefix $\{q\ge y-c\}$, and $B_z$
adds a fixed subset to the tight prefix $\{q\ge z+c\}$. For a
fixed deletion $D$ from a prefix $P'$ the residual equals
\[
                 g_I(D)-f_I(P')+f_I(P'\setminus D).
\]
It decreases as the prefix shrinks, by diminishing returns.
For a fixed addition the residual increases instead. Thus $e_+$
is nonincreasing and $e_-$ nondecreasing.

On any subinterval $[l,t]$ of a run use interior one-sided limits
and take as the actual two masks
\[
                  T^+=A_t,\qquad T^-=B_l .
\]
For all interior $\theta$, up to threshold ties, we have
\begin{equation}\label{sparse:strip}
 0\le H^0(\theta)-\mathcal D(T^+,T^-)
  \le e_+(\theta)-e_+(t)+e_-(\theta)-e_-(l).
\end{equation}
Indeed $B_z\setminus A_y$ is a fixed subset $U$ of the support
for any $y,z$ in the run. On the exterior the two prefixes are
nested since $|y-z|\le 2c$. The mixed gap is the marginal of $U$
at $B_z\setminus U$ minus its marginal at $A_y$, smallest at
$z=l,y=t$. For the upper bound expand both gaps with $e$.
The union is the first prefix minus a fixed subset, and the
intersection is the second prefix plus a fixed subset. Their
residuals can only decrease on passing to $t,l$.

Choose a dyadic inverse polylogarithm $\epsilon$. Split each run
$[a,d]$ into $P$ strips $[l,t]$ on the $\zeta$ grid, each either
one cell long or satisfying
\[
                 t-l\le\epsilon\min(l-a,d-t).
\]
Such a subdivision follows by taking dyadic shells from the nearer
end and subdividing each shell into $O(1/\epsilon)$ pieces of
nearly equal length, down to single cells. All the original
scores and run boundaries are on this grid. On each strip put
$H(\theta)=\mathcal D(T^+,T^-)$ and measure it by four queries.
There is no error on a single cell. Elsewhere a downward jump
of $e_+$ at $y$ contributes at most its size times
$\epsilon(y-a)$ to the integrated error in \eqref{sparse:strip}.
A jump at a strip boundary contributes zero. Since $e_+$ decreases
and is nonnegative, these charges sum to at most $\epsilon$
times its integral on the run. Use $\epsilon(d-y)$ for upward
jumps of $e_-$. By \eqref{sparse:fold-local},
\[
 b_I=\int_I H(\theta)\,\dd\theta,\qquad
 0\le\int_I H^0(\theta)\,\dd\theta-b_I\le\epsilon J_q^I(v).
\]
Within one family $\sum_I J_q^I(v)\le J_q(v)$ by
\eqref{basics:local}. Each field has only logarithmically many
folds, so the error is at most $O(\epsilon\ln(2n))\Js$ in total.
The remaining widths sum to at most $P\Jb$. Taking $\epsilon$
sufficiently small proves
\begin{equation}\label{sparse:profile}
         \Js/P\le\Jb+\sum_{\rm families}\sum_I b_I\le\Js .
\end{equation}
Thus we can use the measured strips directly. In particular
\eqref{sparse:fold-local} still holds with the two residuals of
the actual masks, which are pointwise no larger.

\subsection{Distances and the shared window construction}

Write $U=T^-\setminus T^+$ and $V=T^+\setminus T^-$.
The first side $U$ is unchanged from the simultaneous test at
any interior $\theta$ of the strip, and $V$ is a subset of its
opposite side. Hence across $U,V$ we have strict opposite signs
of $\phi$ and
\[
              |q_i-q_j|\le|\phi_i-\phi_j| .
\]
In particular $\phi_i<0$ on $U$. For such an opposite pair
the raw values differ by at least $R/P$. Indeed the intervening
sign boundary is a midpoint in the initial image of a dyadic
piece of length $R/2$. Its preimage contains the constant
middle interval of that subdivision, of length at least $R/P$
by the slope bound and middle fraction. Rounding preserves the
necessary strict comparisons since all these midpoints are on
the lattice. Thus $M^S_{ij}\ge R/P$. By \eqref{sparse:lip} and
contraction in the folds,
\[
     |q_i-q_j|\le 2\alpha M^S_{ij}+\zeta .
\]
Since $R/\zeta$ dominates every polylogarithm, the direct cost
gives $r\widehat d_{ij}\ge R/P$ as well.

On $U$ the signed field differs from its exterior value by at
least $R/4$. Thus $v_i\ge R/4$ by contraction. Applying
\eqref{sparse:lip} to a nearest exterior label gives $h_i\gtrsim R$.
Using the comparison of $d^G$ with $\widehat d$, choose a common
dyadic scale $\sigma$ so that, for a fixed polylogarithm $P_2$,
\begin{equation}\label{sparse:contact}
 \begin{gathered}
 \sigma\asymp R/(P_2 r),\qquad
 d^G_{ij}\ge\sigma \quad(i\in U,\ j\in V),\\
 D_S(i,j)\gtrsim\min(r d^G_{ij},R)\quad(i,j\in U).
 \end{gathered}
\end{equation}
Here $n^{-2}\le\sigma\le1$ for large $n$.

Use the transport metric $D_+$ and the list $\mathcal Z_+$ of
\S\ref{sec:boost}. Add the fields of this support alone, as
well as a zero field for the plain $q$ masks. Write $J_I$ for the
sum of the restricted widths of this list in the window.
The auxiliary width bound and \eqref{basics:local} give
$\sum_I J_I\le\Js+J_{\rm aux}\le2\Js$ within a family.
Apply Lemma~\ref{angular:window} with span parameter $R$, key
$Y=2\ind_{T^-}+\ind_{T^+}$ and mesh $u=R/a$ for a sufficiently
large power of two $a\le P$ common to all supports and fixed
from birth. Use the count masks of
\eqref{angular:counts} on this list, with one modification.
For $R>n^{-1/3}$ omit $\mathcal Z_+$ from the masks, keeping
it in the width bound.

In either case equal signatures imply diameter $P u$ in both
$D_+$ and $D_S$, with $P$ independent of the choice of $a$.
Indeed subtracting the two scores $q\pm z$ shows that equal
slots bound each tested field difference by $u$. When all
fields are used, apply separation.
In the other case the plain slots give $|q_i-q_j|\le u$ and
\[
       D_+(i,j)\le O(k^{34}/\sqrt n+|q_i-q_j|)=O(u),
\]
since $k^{34}/\sqrt n=o(R/P)$. For $M^S\ge 2\Db$ the separating
sparse field is still present. This proves the claim. By
\eqref{sparse:contact} the tiles on $U$ have $d^G$-diameter at
most $\sigma/\ln^4(2n)$ on choosing $a$ large enough.
The number of groups is at most $P$. On the opposite side $V$
fix a tile order in each group. Use arbitrary permitted tile
orders in $U$ and insert $V$ at any tile boundary there.

For $r\le b$ we have $\sigma\gtrsim k^{57}/(nP)$, which
dominates the tree bound $O(k\tau_0)=O(k^{11}/n)$.
For $r>b$ all moving atoms are singletons after conditional
identification. A surviving nontrivial opposite atom is in an
unexpanded treated slab. Its birth mean is at least $20\rej$
away from the birth mean of any moving representative by the
exposure rule. The ordinary comparison and the deletion of at
most $\rej$ probability give conditional distance
$\Omega(\rej)\gg k\tau_0$. These are the two cases of
Lemma~\ref{pressure:mixed}. For the actual cell experiment use
the full grid of $U,V$ at the current chosen orders, with window
weights $p_I H_I$ and the correct common prefix. It costs
$P$ calls by Lemma~\ref{basics:grid}. The one-sided coefficient
in Lemma~\ref{pressure:clock} is at most
\[
          P R\sqrt K/\sigma\le P r\sqrt K\le P\rho^{-1/4},
\]
proving \eqref{sparse:pressure} once the trials have been chosen.

\subsection{Sharing measurements across supports}\label{sparse:cost}

\paragraph{Common phases.}
Reserve the names of all common fields, including the auxiliary
ones, from birth, using zero placeholders and a fixed range of
slot indices. Fix all tie priorities before drawing the common
phases. Even a zero field contributes plain $q$ masks.
For each possible dyadic period $R\le n^{-1/3}$ and each occupied
enlargement, draw $C_1\ceil{\log_2(2n)}$ independent uniform
shifts in $[0,u)$ for the grid masks of $\mathcal Z_+$.
Use the same shift for all these fields in one draw. For each
shift prepare the tree of Lemma~\ref{angular:window}, through
the stable merges only, on these masks with constant $Y$.
Use the same fixed tie rule, choice of representatives within
tiles and diameter allowance $P u$ as in the full trial.
Include tie pilots. Each occupied $q$ position costs $P$ calls
including all its ancestors, regardless of the number of atoms
in its tie. There are only logarithmically many possible periods,
and a position lies in at most two enlargements for each period.
The total at the first installation is $P Q$ for $Q$ distinct
$q$ positions. For $R>n^{-1/3}$ this step is empty.

At a fixed input let $J_{+,I}$ denote the sum of the local widths
of $\mathcal Z_+$. In a uniform draw the expectation of
$u\sum_M e(M)$ over these masks is at most $J_{+,I}$ by
\eqref{basics:extension}, integrating each shifted grid separately.
Except with probability below any prescribed inverse polynomial,
one of the shifts has this energy at most $2J_{+,I}$. This
property is independent of which sparse support may later be
installed. We will use all the shifts and need no oracle test
for which one has the property.

\paragraph{A new support.}
At each fold, measure the strips only in enlargements meeting
the support. Elsewhere $U$ is empty. Write $K_I$ for the number
of supported atoms of the enlargement. For $K_I>0$ the number
of runs is
\[
                   O\big(\min(K_I,1+R/\zeta)\big).
\]
Each supported atom creates at most four breakpoints, and all
breakpoints are on the common mesh. Thus the measurements cost
$P\min(K_I,1+R/\zeta)$ calls. A run may contain arbitrarily many
exterior scores. Its strips involve only the two indicated
thresholds per mixed gap.

For $b_I>0$ make the trials of Lemma~\ref{angular:selection}
at each stored common shift, using one empty choice in the
absence of common masks. Draw a strip with probability its
length times $H$ divided by $b_I$. Each piece has length at
least $\zeta$. Independently draw a fresh uniform shift for
the remaining grid masks, including the plain ones. Select
the least measured score $p(M_\theta+L_\theta/a)$ over all
accepted trials and common shifts, with $a=R/u\le P$.

For justification, fix the input and the history before the
fresh trials. If the common masks are used, consider just one
stored shift with the stated energy bound. For this shift the
mean of the energy in \eqref{angular:energy} under a uniform
parameter and the fresh shift is at most $P J_I$. This follows
from \eqref{sparse:fold-local} for the actual strip masks and
grid integration for the remaining fields. This is the only
mean estimate needed in Lemma~\ref{angular:selection}. Its
proof gives an accepted trial at this shift with
$p(J_I+E_\theta+RH)\le P J_I$ except with the stated failure
probability. Hence on valid pilots the least score over all
shifts satisfies \eqref{angular:trial}, giving
$p_I(M_I+L_I)\le P J_I$. This reasoning permits an adaptively
chosen support, since the common energy bound depends only
on the unchanged local data.

To see the query cost at a requested trial, trace the paths in
the tree to each $q$ position containing a supported atom.
On all exterior atoms $Y$ is constant on three consecutive ranges
of $q$, since $t-l\le R/2$. Each additional signed score there,
including the plain one, equals $q$. Thus all extra slots are
constant between $O(1+R/u)$ boundaries of the plain grid.
Trace the boundary paths for these
ranges and slots as well. At every untouched node the extra keys
are constant, so its stable merges and tile partitions are exactly
the stored ones for this common shift. Its preceding set is still
all labels above the original position interval, regardless of
the other nodes' orders. When there are no common masks, such a
node needs no exchanges. Recompute just the traced nodes, then
prepare the terminal records. This costs $P$ per node, and at
most $P\min(K_I,1+R/\zeta)$ in all, since even the whole tree
has only $O(1+R/\zeta)$ occupied sites up to logarithmic factors.
Summing $K_I$ over a fold costs at most $2K$. This proves the
$P K$ installation bound including all trials. Installing another
support with $r\le b$ alone leaves these data unchanged.

\paragraph{Repair.}
Use the same procedures on every geometric reset, including
a change of the support defining $D_+$. For $r\ge n^{-1/3}$
reinstall each live support at cost $P K\le P n^{2/3}$.
The number of live supports is at most $P$. Rebuild the
common phases for every $R\le n^{-1/3}$ in affected windows
before using them in any installation. For $r<n^{-1/3}$ every
period satisfies $R\le r<n^{-1/3}$, so the data of these
supports need repair only in affected windows as well. Trace
each birth label in $Z^\circ$ from its old atom position to
the new one, including pins to the corresponding
endpoints. Include every enlargement meeting a trace, even
one of length zero, and charge both sides of any boundary tie.
Splits, mergers and priority changes are included. A single
trace has length $O(\rej+w)$, so for each period the cost is
at most
\[
    P\big(1+(\rej+w)/R\big)(1+R/\zeta)
        \le P(1+n^{-1/3}/\zeta).
\]
Here $R\ge\zeta$, and the second factor uses the bound by
occupied positions and possible breakpoints even if a tie carries
many supported atoms.

Outside these enlargements the entire preceding set after
expansion on original labels is unchanged. A pin to one was
already in the prefix beyond its trace, and a pin to zero
already absent. The local normalized function is therefore
unchanged. The common fields on untouched slots are fixed by
\S\ref{sec:boost}, the auxiliary fields vanish there and
\eqref{sparse:persist} keeps the same sparse entries.
Consequently the common energy test, $J_I$, and the chosen
trial remain valid. Payment distances on these slots are
comparable in both directions to their stored values. Keep
each stored pilot and its metric, increasing its cap once by
the fixed comparison factor. In particular no factor accumulates
over successive resets.

By Lemma~\ref{updating:center} there are at most $P k^{92}$
charged labels at a reset and, under its budget assumption, at
most $L_n n k^{82}$ expected resets. Since
$n^{-1/3}/\zeta\asymp n^{2/3}\rho^{12}$, the total expected
repair cost is at most
\[
              L_n n^{5/3} k^{174}\rho^{12}\le L_n n^{1.85}.
\]
The first common shifts cost $P Q$ per epoch and newly installed
low supports cost $P$ per installed member, including replacements,
as counted in \S\ref{sec:geometry}. The shared measurements are
independent of later low-support additions.

\paragraph{Combining the trials.}
Use zero for a window of zero measured integral. All sampling
by measured weights uses the ratio coins of \S\ref{sec:transfer}.
Shifts may use their finite distributions of slot patterns,
with boundary ties of probability zero. Strip widths are dyadic
and all score comparisons use rational multipliers.
For each new collection of common shifts, each new set of trials
and each pilot, apply its failure estimate at the fixed input
conditional on the preceding history. A union bound over the
polynomial horizon gives the asserted simultaneous validity.

Summing \eqref{angular:rounded} and using \eqref{sparse:profile}
proves \eqref{sparse:exposure}. Within a family
$\sum_I p_I(M_I+L_I)\le P\sum_I J_I\le P\Js$.
Lemma~\ref{angular:average} gives \eqref{sparse:paid},
the actual paths for the internal lift and the expected loss
bound. Apply \eqref{support:test} to the full separating list
and average to obtain \eqref{sparse:actual}. This completes
the proof of Lemma~\ref{sparse:tests}.

\section{What a sampled price reveals}\label{sec:exterior}

Fix a live history. Index atoms by representatives $i$ and
include the constant bits in probability comparisons. Let $Z$
record a proposed fresh experiment, holding the retained event
$G$ fixed. With $z=\Prb(G)\ge1-\rej$ and $z'=\Prb(G\mid Z)$ put
\[
         \delta=(z'/z)\big((p^G)'-p^G\big).
\]
Primes indicate posteriors after $Z$. Put $\delta=0$ at $z'=0$.
Give the balancing dummy zero motion. The factor $z'/z$ lets us
pay for the sample under the ordinary law.

\begin{lemma}[Motion in the sampling metric]\label{exterior:motion}
Suppose a test with allowance $Q\le L_n$ has expected drop in
$\mathcal V$ at most $Q\rho^2/n$. Then
\[
                   \E\Lip_{\bar D_+}\delta\le L_n\rho/k^4 .
\]
\end{lemma}
\begin{proof}
Put $U=\sqrt J+J$, $U_F=\sqrt{I_F}+I_F$ and $e=\rej+1-z'$.
By Lemmas~\ref{potentials:movement} and \ref{conditional:relative},
simultaneously for all pairs with $s=d^G_{ij}$ we have
\begin{align*}
 |\delta_i-\delta_j|&\lesssim (U_F+e)s,\\
 \|\delta-(p'-p)\|_\infty&\lesssim e,\qquad
 |(p'_i-p'_j)-(p_i-p_j)|\lesssim U d_{ij}.
\end{align*}
The middle bound uses the differences between conditional and
ordinary means before and after the observation, and
$|1-z'/z|\le2e$. Also
\[
 \E U\le L_n\rho/\sqrt n,\qquad
 \E U_F\le L_n k^{11}/\sqrt n,\qquad \E e\le2\rej
\]
by \eqref{conditional:factor}. It suffices to check the edges
of the metric before taking shortest paths. Dummy edges follow
from the first bound against both fixed bits and
Lemma~\ref{updating:center}(ii). For direct edges
\[
 D_+(i,j)\gtrsim \psi(s)+\max(a_i^0,a_j^0)s+|q_i-q_j|
\]
by \eqref{updating:frozen}, \eqref{boost:sandwich} and concavity.

For $s\le k^{49}/n$ \eqref{updating:slope} gives
$\psi(s)\ge s/k^{25}$. The conditional bound costs at most
$O(k^{25})(U_F+e)$ in the Lipschitz constant. Above that cutoff
$\psi(s)\ge k^{24}/n$, so replacing $\delta$ by $p'-p$ on all
remaining pairs costs at most $O(ne/k^{24})$, of mean $O(k^{-4})$.
Here $d_{ij}\le s+\rej\le2s$.

Whenever $D_+(i,j)\gtrsim a_{\max}s$ the ordinary relative
bound now suffices, at cost $O(U/a_{\max})$. This covers
$s\le s_0=(k^4\rho^8)^{-2}$ by \eqref{geometry:psi}, either
coefficient equal to $a_{\max}$, either endpoint of birth
distance at least $b/1000$ from the exterior of $S_{r_b}$ by
\eqref{boost:deep}, or $|q_i-q_j|\ge b/1000$ since
$b\gg a_{\max}$.

In the remaining case take the $m$ birth witnesses within $b/4$
of $p_i^0$ in Lemma~\ref{geometry:birth}. Discard the at most
$k^{60}$ members of $S_{r_b}$. Each remaining witness $l$ is
within $.26b$ of both endpoints in birth mean. For either
endpoint $x$ choose an exterior $x'$ with $d^0_{xx'}<b/1000$.
Then $|p_x-p_{x'}|\le 1.1b/1000$ and
\[
 |(p_{x'}-p_l)-(p^0_{x'}-p_l^0)|\lesssim \xi b
\]
by \eqref{geometry:unmatched} at $r_b$, also if $x'$ is fixed.
Indeed $D^{\rm b}_{x'l}=O(b)$ and $r_b\le2b$. Thus at least
$m/2$ labels are within $b/2$ of both current means. Apply
\eqref{potentials:dense} and divide by
$\psi(s_0)=1/(k^4\rho^{16}\sqrt n)$. The remaining cost has mean
\[
  \frac{O(\sqrt{bn\,\E J/m}+n\,\E J/m)}{\psi(s_0)}
                  \le L_n\rho^{17}/k^6 .
\]
All the displayed costs are common bounds for entire classes
of pairs on a transcript. Summing their means proves the lemma.
\end{proof}

\begin{corollary}[Representative prices]\label{exterior:sample}
Let $y=g$ or $y=\E_{\rm act}g^\pi$ for any one permitted setting
of a primary or sparse family. Suppose the measured scale $\Theta$
is positive and dominates $B+\kappa M$, with $\kappa^{-1}\le
P\rho^{32}$ and $M$ from \eqref{prices:scale}. If the fresh price
test below has expected drop at most its allowance times $\rho^2/n$,
then
\begin{equation}\label{exterior:final}
                \big|\Nav{y\cdot(X-p^G)}\big|\le k^{-3}.
\end{equation}
Here $X,p^G$ use just the representatives, and measurements are
assumed valid.
\end{corollary}
\begin{proof}
Balance prices at the dummy. Mix the absolute sample of
Lemma~\ref{prices:base} with the signed correction in
\eqref{angular:paid} or \eqref{sparse:paid}, in proportion to their
measured caps. By \eqref{boost:aux} and \eqref{sparse:exposure}
their sum $M_y$ satisfies
\[
          M_y\le M+PA J_+ +P\Js,\qquad [M_y]\le P\rho^{32}.
\]
The fresh draw $Y$ uses $P$ evaluations and has mean
$\widetilde y$ up to $\ell_1$ error $n^{-20}M_y$ or less on each
input. Each draw is a signed pair with absolute coefficient
times $\bar D_+$ distance at most $M_y$. The distance floor,
including dummy edges, is $\gtrsim1/(n\rho^{10})$. Hence $[Y]$
is polynomially bounded and we record it to the precision of
\eqref{transfer:proxy}. Apply that inequality on $G$ with
$W=X-p^G$, extended by zero at the dummy. With $D=(p^G)'-p^G$, first bound
$|[Y]\cdot D|$ by $P\rho^{32}\Lip_{\bar D_+}D$ on each input.
Only the latter Lipschitz constant now needs to be averaged.
It is a function of the transcript, so
$\E_G\Lip_{\bar D_+}D=\E\Lip_{\bar D_+}\delta$.
Thus the absolute pairing in \eqref{exterior:final} is at most
\[
          P\rho^{32}\big(\E\Lip_{\bar D_+}\delta+n^{-20}\big)
                   +\varpi\le k^{-3}
\]
by Lemma~\ref{exterior:motion}.
\end{proof}

\section{Individual positions and the common slab centers}\label{sec:slabs}

A minimizer can use only part of an atom. The measured orders,
on the other hand, see just one position for the entire atom, and
even that position is shared by all the atoms of its treated slab.
We first compare the true objective to the sum of costs of partial
selections in separate minors. We then use a threshold on individual
positions to retain a term for the measured endpoint costs and a term
for transport. A final experiment controls the cost of ordering atoms
that have the same angular position.

\subsection{The cost of partial selections}

Use the current restriction to unfixed labels, counting identified
labels as one, and subtract the value of the fixed prefix throughout.
On the retained event the designated minimizer $X$ is feasible in this
restriction. Write $f$ for the normalized function on individual
labels and $\fquot$ for the quotient on whole atoms. In set arguments
a collection of atoms stands for its union. In an order $\pi$ of the
atoms put
\[
 h_C^\pi(Z)=f(P_C^\pi\cup Z)-f(P_C^\pi),\qquad
 y_C=g_C^\pi=h_C^\pi(C),\qquad m_C^\pi=\min_{Z\subseteq C}h_C^\pi(Z),
\]
where $P_C^\pi$ consists of all atoms preceding $C$. Write
$b_C^\pi=b(h_C^\pi)$ for the sign base of Lemma~\ref{hidden:sign},
and $b^\pi$ for their concatenation. Its negative and positive
masses on $C$ are $-m_C^\pi$ and $y_C-m_C^\pi$, respectively.
Diminishing returns gives
\[
 b^\pi(Z)\le\sum_C h_C^\pi(Z\cap C)\le f(Z)
\]
for all individual sets $Z$, with equality throughout on the full
set. Put $\Delta_\pi=f(X)-b^\pi\cdot\ind_X\ge0$.

\begin{lemma}[Assembling partial selections]\label{slabs:assembly}
In any such minor let $D$ be the maximum symmetric width of its
quotient. With $l_n=\ceil{\log_2(2n)}$ and arbitrary $Z_C\subseteq C$,
\[
 0\le f\Big(\bigcup_C Z_C\Big)-\sum_C h_C^\pi(Z_C)\le l_n D .
\]
\end{lemma}
\begin{proof}
Use a balanced binary tree of consecutive intervals. At a node with
children $U,V$ and preceding set $P$, write $U',V'$ for the selected
parts. The extra cost of adding $V'$ after only $U'$ instead of $U$
is
\[
 \Delta^{P\cup U'}(U\setminus U',V')\le\Delta^P(U,V)
\]
by splitting and monotonicity in Lemma~\ref{basics:grid}. These
extra costs telescope to the displayed difference. At any depth
the sum of the upper bounds is at most $D$. In fact exchanging all
child pairs at that depth changes the total price on the union of
the left children by exactly this sum in absolute value. This is
a range of quotient prices on one cut.
\end{proof}

We use the geometry of Lemmas~\ref{geometry:slabs}
and~\ref{updating:center}. Below, $s$ ranges over the nonempty
surviving treated slabs. In a comparison between slabs, each
other label is its own singleton interval in the order of its
corrected coordinate $c_i$. In a surviving slab $c_i=p_i^0$.
All its atoms use the same rounded geometric midpoint $q_C$.
The remaining positions use their own $c_i$ rounded monotonically
to mesh $\zeta$, with ties resolved in the unrounded order.
Let $\sigma_q$ be this $q$-order retaining the birth order within
each surviving slab, and $g=g^{\sigma_q}$. Write
\[
 \ell(q,\pi)=\Fquot(q)-g^\pi\cdot q,\qquad
 \Gamma=\Fquot(q)-\min f,\qquad
 T_\pi=W_{\bar D_*}(\widetilde{g^\pi}).
\]
The dummy distances are $\rho_C=\min(q_C,1-q_C)/16$.
For each $s$ let $P_{s,-}$ be its full preceding set and
$P_{s,+}=P_{s,-}\cup s$. The individual minor is
\[
 f_s(Z)=f(P_{s,-}\cup Z)-f(P_{s,-}),\qquad Z\subseteq s .
\]
Let $D_s$ be the maximum symmetric width of the quotient of $f_s$
on its atoms. Use the endpoint costs and the width estimates
$L_s$ from \S\ref{sec:hidden}. On valid records
$D_s\le L_s\le4D_s$ by Lemma~\ref{pilot:width}. The measurements
cost $P$ calls per slab at birth and remain valid while it survives,
since its expanded
preceding set is unchanged. Apply the common normalization offset
to endpoint costs. The accuracy can be imposed with failure
probability at most $n^{-C}$ for any prescribed $C$ at fixed input
by increasing the repetition count.

Let $U$ be the best observed value, including these endpoints and
all distinct $q$-threshold costs, with the empty and full sets.
The threshold list has at most $Q+1$ entries for $Q$ distinct
positions. We use its current values, with the same offset as $f$.
On the retained event $\min f\le U\le\Fquot(q)$ by
\eqref{basics:extension}, even if an earlier incumbent need not
respect a subsequent restriction. Put
\[
 \begin{aligned}
 A_s&=f(P_{s,-})+f(P_{s,+})-2U,&
 A_{\rm tot}&=\sum_s A_s,& B_{\rm sl}&=w\sum_s L_s .
 \end{aligned}
\]
A shared endpoint is counted twice. Empty sums are zero.

For each atom put $a_C=\min_{i\in C}c_i$ and $d_C^+=\max_{i\in C}c_i$.
For a scalar shift $v_C$ with both shifted endpoints in $[0,1]$,
draw a common uniform $t$ on $[0,1]$. Take $Z_C=C$ when
$t\le a_C+v_C$, take $Z_C=\varnothing$ when $t>d_C^++v_C$, and
take a minimizer of $h_C^\pi$ in between. This competitor is only
used in the proof. The sign masses give
\begin{equation}\label{slabs:partial}
 \E_t h_C^\pi(Z_C)
    =(y_C-m_C^\pi)a_C+m_C^\pi d_C^++y_C v_C
    \le b_C^\pi\cdot c|_C+y_C v_C .
\end{equation}

\subsection{Shifting the individual thresholds}

Use the separating fields of the full payment metric $\Ds$ and
write $\Js$ for the sum of their centered widths. We use only
\eqref{support:test} and Lemma~\ref{support:layers} for this list.
The full list is now fixed. Let $\alpha_*>0$ be its inverse
polylogarithmic order tolerance, distinct from the parameter
used to construct the sparse fields. Thus
\begin{align}
 W_{\Ds}(g^\omega-g)&\le P\big(\Js+\ell(q,\omega)\big),
                                                    \label{slabs:transport}\\
 \ell(q,\omega)&\le P\Js
 \quad\text{if $\omega$ places $C$ before $D'$ whenever }
       q_C-q_{D'}>\alpha_*\Ds(C,D').                  \label{slabs:ordered}
\end{align}
For the second assertion sort $\sigma_q$ into the individual
target ranks. Every resulting comparison satisfies
\eqref{support:sort}.

Choose a sufficiently small inverse polylogarithm $\eps<\alpha_*/4$
and take $L_0$ in Lemma~\ref{updating:center} large enough that
$3/L_0<\alpha_*/2$. The center construction is independent of
$L_0$, which only specifies how far its near-pair estimate
must apply. Consider an atom field $v$, zero on the dummy,
satisfying
\begin{equation}\label{slabs:shift}
 \begin{aligned}
 \Lip_{\bar D_*}v&\le\eps,\\
 |v_C-v_{D'}|&\le g_0
  &&\text{if either atom is in a surviving treated slab and }
                    \Ds(C,D')\le L_0 w .
 \end{aligned}
\end{equation}
Every shifted endpoint in \eqref{slabs:partial} belongs to $[0,1]$.
In fact $|v_C|\le\eps\rho_C$. In a treated slab the distances to
either end of $[0,1]$ at any individual position are comparable
to those at its midpoint because neither end slab is treated.
For a singleton the rounding step is negligible compared with
its positive endpoint floor.

\begin{lemma}\label{slabs:competitor}
For every order $\pi$ and every $v$ satisfying \eqref{slabs:shift},
\[
 \min f\le b^\pi\cdot c+g^\pi\cdot v+
               P\big(\Js+\ell(q,\pi)+B_{\rm sl}\big).
\]
For $v=0$ one can subtract $g_0 A_{\rm tot}$ on the right.
\end{lemma}
\begin{proof}
Fix $t$ in \eqref{slabs:partial}. Let $I$ be the forced full
atoms, $K$ the intermediate atoms and $W=I\cup K$. Subtract the
base, writing $H=f-b^\pi$ on individual labels and $h=\fquot-y$
on whole atoms, with $y=g^\pi$. Both functions are nonnegative.
For each $C$ and its preceding set $P=P_C^\pi$,
\[
 H(P)=H(P\cup Z_C)=0
\]
by prefix equality and Lemma~\ref{hidden:sign}.

Assemble the optional parts in their original order with $I$
already present. Their local costs for $H$ sum to at most $H(W)$.
Indeed, write $B=I\cup(P\cap W)$ and put $T=Z_C$ for $C\in K$,
$T=\varnothing$ otherwise. Then
\[
 \begin{aligned}
 H(B\cup T)-H(B)
 &\le H((P\cap W)\cup T)-H(P\cap W)\\
 &\le H((P\cup C)\cap W)-H(P\cap W).
 \end{aligned}
\]
The first line uses diminishing returns. For the second, intersect
$(P\cup C)\cap W$ with the tight set $P\cup T$ and use
nonnegativity on their union. Summing over all atoms telescopes.

Let $Y$ with $I\subseteq Y\subseteq W$ attain the maximum
quotient width in this minor, and put $\bar Y=I\cup(W\setminus Y)$.
For $Z=\bigcup_C Z_C$, Lemma~\ref{slabs:assembly} gives
\[
 H(Z)\le h(I)+h(W)+l_n\big(h(Y)+h(\bar Y)-h(I)-h(W)\big).
\]
Choose each $r_C$ independently and uniformly from its two
endpoints $a_C,d_C^+$. The threshold set $\{C:r_C+v_C\ge t\}$
is uniform between $I$ and $W$. Thus \eqref{pilot:four} and
$b^\pi(Z)=\sum_C h_C^\pi(Z_C)$ give
\[
 f(Z)\le \sum_C h_C^\pi(Z_C)
       +4l_n\E_r h(\{C:r_C+v_C\ge t\}).
\]
Integrating and using \eqref{basics:extension} reduces the proof
to bounding $(\Fquot-y)(r+v)$ for every endpoint choice.

Replace the rounded singleton coordinates outside the treated
slabs by their individual positions, leaving all treated
coordinates intact. Call the new vector $q'$. Since the minimum
positive payment distance is $\gtrsim 1/(n\rho^{10})$ and the
singletons were rounded at mesh $\zeta\asymp 1/(n\rho^{12})$,
\[
                 \Lip_{\Ds}(q'-q)\le O(\zeta n\rho^{10})=o(\alpha_*).
\]
Choose an order sorting $q'$ decreasingly. It maximizes at $q'$
by \eqref{basics:extension} and satisfies \eqref{slabs:ordered}
because the perturbation preserves each required strict comparison.
Writing its difference of scores from $y$ first at $q$ and
then on $q'-q$, and using \eqref{slabs:transport} on both orders,
gives
\[
                 (\Fquot-y)(q')\le P\big(\Js+\ell(q,\pi)\big).
\]

Stably sort $\pi$ into slab order without changing orders inside
treated slabs. Across distinct slabs the nonnegative $r$-gap is
bounded by a constant times the $q'$-gap. For two individual
singletons these gaps coincide. When a treated slab is involved,
the midpoint separation is $\Omega(w)$ and the change at either
end is $O(w)$. Thus the gain in $r$-score is at most a constant
times the gain in $q'$-score. The remaining improvement by sorting
on $r$ inside each treated slab is at most $1.2wD_s$, by integrating
the range of each cut price over the span of $r$. Hence
\[
           (\Fquot-y)(r)\le P\big(\Js+\ell(q,\pi)+B_{\rm sl}\big).
\]

Finally, any order $\omega$ sorting $r+v$ satisfies
\eqref{slabs:ordered}. This follows for singletons outside the
treated slabs from the rounding estimate and \eqref{slabs:shift}.
Within one treated slab the $q$-gap is zero. Across slabs with
a treated endpoint and $\Ds(C,D')\le L_0 w$, the true positions
are separated by at least $4g_0$, so the second line of
\eqref{slabs:shift} prevents reversal. This use of the guard is
at the individual positions, since $\zeta$ can exceed $g_0$.
At larger distances a reversal requires a $q$-gap at most
$\eps\Ds(C,D')+3w<\alpha_*\Ds(C,D')$.
Now use
\[
  (\Fquot-y)(r+v)\le(\Fquot-y)(r)+(g^\omega-y)\cdot v
\]
and \eqref{slabs:transport}--\eqref{slabs:ordered}. This proves
the claimed upper bound by \eqref{slabs:partial}.

For $v=0$, on the interval of length $2g_0$ centered at each
treated boundary, the assembled competitor is exactly the
corresponding prefix. The clearance at the true positions
persists by Lemma~\ref{updating:center}. Replace its cost on
this interval by $U$, still at least the true minimum.
The intervals at distinct boundaries are disjoint. A boundary
shared by two slabs can occur twice in $A_{\rm tot}$, so the
total saving is at least $g_0 A_{\rm tot}$.
\end{proof}

\begin{lemma}[Transport and endpoint costs]\label{slabs:comparison}
For the representative $i_C$ of each atom take
$u_C=p^G_{i_C}-c_{i_C}$. The same assertion holds for the
averages in Lemma~\ref{updating:center}(iii). Write $\widehat u_i=u_C$
and $\widehat q_i=q_C$ on $C$. Choose a positive dyadic
$\kappa\in[g_0/(20L_0w),g_0/(10L_0w)]$.
For every atom order $\pi$,
\begin{equation}\label{slabs:reserve}
 \begin{aligned}
 \Delta_\pi+\tfrac12 g_0 A_{\rm tot}+\tfrac12\kappa T_\pi
    &\le P\big(\Js+\ell(q,\pi)+B_{\rm sl}\big)\\
    &\quad + b^\pi\cdot(c+\widehat u-\ind_X).
 \end{aligned}
\end{equation}
We also have the identity
\begin{equation}\label{slabs:identity}
 \Gamma+\Delta_\pi
  =\ell(q,\pi)+ b^\pi\cdot(c+\widehat u-\ind_X)
                + b^\pi\cdot(\widehat q-c-\widehat u).
\end{equation}
\end{lemma}
\begin{proof}
Let $z$ be a dual maximizer for $T_\pi$, zero on the dummy, by
Lemma~\ref{basics:transport}. Take $v=2u-\kappa z$. It satisfies
\eqref{slabs:shift}, since $2P\xi+\kappa=o(\eps)$ and for the
short pairs in that display the difference is at most
$g_0/2+\kappa L_0w\le g_0$. Here we used
\eqref{updating:quotient} and \eqref{updating:seam}.
Average Lemma~\ref{slabs:competitor} at this field and at zero.
Use $g^\pi\cdot z=T_\pi$ and $b_C^\pi(C)=g_C^\pi$, then subtract
$b^\pi\cdot\ind_X$. This gives \eqref{slabs:reserve}.
For \eqref{slabs:identity} expand $\Fquot(q)$ at $g^\pi$ and
use $f(X)=\min f$.
\end{proof}

In particular the factor $\kappa^{-1}\le P\rho^{32}$ is needed
only when recovering the transport norm from the reserve. The shift
$u$ has already entered the competitor. We will use $T_+\le T_{\sigma_q}$, since
the dummy distances agree and $D_+\le\Ds$.
In the last term of \eqref{slabs:identity}, the contribution of
$-\widehat u$ is at most $P\xi T_\pi$ in absolute value. Outside
the surviving slabs the rounding error $\widehat q-c$, extended by
zero on the slabs, has atom Lipschitz constant at most
$O(\zeta n\rho^{10})$ even with the dummy. This uses the positive
endpoint floor as well as the minimum interatom distance. Its cost
is therefore at most $O(\zeta n\rho^{10}) T_\pi$. Inside the slabs
the rounding and midpoint error costs at most
$O(w)\sum_s\|b^\pi|_s\|_1$.

\paragraph{One sign norm bound.}
Write $m_s=\min_{Z\subseteq s} f(P_{s,-}\cup Z)$ with the current
offset. We only need the reference order. In that order
\begin{equation}\label{slabs:norm1}
   \|b^{\sigma_q}|_s\|_1\le A_s+2l_n L_s+2(U-m_s)_+.
\end{equation}
Indeed select a minimizing subset of each atom minor and apply
Lemma~\ref{slabs:assembly}. This gives
$m_s\le f(P_{s,-})+\sum_{C\subseteq s}m_C^{\sigma_q}+l_nD_s$.
The sign norm is $f(P_{s,+})-f(P_{s,-})-
2\sum_{C\subseteq s}m_C^{\sigma_q}$, proving the bound.

\subsection{A pressure test within one slab}

The posterior here is conditional on the current hidden event
$G$, held fixed during the proposed experiment.

\begin{lemma}\label{slabs:pressure}
Assume valid slab records, the cross-pair conclusions of
Lemma~\ref{updating:center}(iii), and a positive measured scale
$\Theta$ for which $\lambda=\sum_s[L_s]$ has oscillation at most
$\varpi$ at this history. If the single probe below, of allowance
$Q'\le L_n k^5$, has ordinary expected drop in $\mathcal V$ at most
$Q'\rho^2/n$, then
\begin{equation}\label{slabs:local}
 \frac{\tau_0}{k^2}\E_G\lambda
      \le O(1)\Nav{\Delta_{\sigma_q}}+O(\varpi).
\end{equation}
In particular $\Nav{B_{\rm sl}}$ is at most
$O(\rho^{10}/k^8)$ times the expected normalized slack plus $O(\varpi)$.
\end{lemma}
\begin{proof}
On individual labels of $s$ set
\[
 H(Z)=f_s(Z)-b^{\sigma_q}(Z),\qquad
 c_{ij}=\min_{Z\subseteq s:\ i\in Z,\ j\notin Z} H(Z)
\]
for $i,j$ in different atoms. The local residual $H$ is nonnegative
and submodular and vanishes at both ends. For every union $Y$ of
atoms in $s$,
\[
                         H(Y)\le\sum_{i\in Y,\ j\in s\setminus Y} c_{ij}.
\]
For nontrivial $Y$, intersect the minimizing sets for each fixed
$i\in Y$ over $j\notin Y$, then take their union over $i$.
The result is $Y$. For a nonnegative submodular function the
value at either a union or an intersection is at most the sum of
the input values. Apply the inequality to a cut realizing $D_s$
and its complement. Their residuals sum to $D_s$, so whenever
$L_s>0$ a maximizing ordered pair satisfies
\begin{equation}\label{slabs:pair}
                           c_{ij}\ge D_s/(2k^2)\ge L_s/(8k^2).
\end{equation}
For this estimate the minima defining $c_{ij}$ allow arbitrary
splits even though the maximizing cut uses whole atoms.

Write $\lambda_s=[L_s]$. The exact signs handle the case
$\lambda=0$. Otherwise sample a slab with probabilities
$\lambda_s/\lambda=L_s/\sum_r L_r$ using ratio coins.
Compute its
canonical bases in the reference order by Lemma~\ref{hidden:sign},
then solve each of the at most $k^2$ two-endpoint constrained
minimizations by Lemma~\ref{basics:centerpoint}. The first step costs
$L_n k^4$ calls since the fourth powers of the atom sizes sum
to at most $k^4$. In the second, the modular subtraction has
already been measured, so one
evaluation of a restricted residual uses at most one new query.
The full cost is at most $L_n k^5$. The ordered pair of largest
$c_{ij}$ can be chosen by exact rational comparisons of answers,
with fixed priorities. No step tests membership in $X$.

Given the recorded transcript, including the sampled slab, let $i,j$
be this pair. Before the experiment both orientations of every
eligible pair have probabilities at least $c_*d^G_{ij}$ and
$d^G_{ij}\gtrsim\tau_0$, for an absolute $c_*>0$.
Apply Lemma~\ref{conditional:relative} to this single experiment.
Its expected drop in $\mathcal V$ is at most
$L_n k^5 \rho^2/n$ under the no-profit assumption. Consequently
$\eta\le L_n k^{27}/n$ and
$\E_G\omega\le L_n(k^{14}/\sqrt n+\rej)=o(1)$.
Except on an event of conditional probability $o(1)$,
$\omega\le c_*/2$, and the conditional probability that
$X_i=1,X_j=0$ is then at least $c_*d^G_{ij}/2$.
The bound is simultaneous, so it applies to the
transcript-selected pair. Averaging gives probability
$\Omega(\tau_0)$ of this event over the experiment and the
retained posterior.

Write $H_s(X\cap s)$ for the residual $H$ in slab $s$.
Pathwise,
\[
                   0\le\sum_s H_s(X\cap s)\le\Delta_{\sigma_q}.
\]
This is \eqref{basics:parts} with each slab a block in the
reference order and every remaining atom a separate block.
Let $E$ denote the event that the
chosen pair has the required orientation in $X$. On $E$,
\eqref{slabs:pair} gives $H_s(X\cap s)\ge L_s/(8k^2)$.
Conditioning first on the input and using the actual sampling
probabilities gives
\[
 \Nav{\Delta_{\sigma_q}}
 \ \ge\ \E_G\sum_s\frac{H_s(X\cap s)}{\Theta}
 \ \ge\ \frac{\E_G[\lambda\ind_E]}{8k^2}
 \ \ge\ \frac{\E_G\lambda\,\Prb_G(E)-\varpi}{8k^2}.
\]
The last step uses \eqref{transfer:proxy}. This proves
\eqref{slabs:local}. Finally
$wk^2/\tau_0=O(\rho^{10}/k^8)$.
\end{proof}

\section{A common scale and the internal prices}\label{sec:tilted}

We now work at a single live history. Assume all the calibrations
are valid. As throughout, the actual input is unknown, and the
statements on $G$ below refer to the conditional posterior given
this history and $G$. All experiments discussed at this history
keep the current hidden variables fixed. We first prove bounds
on individual inputs, then bounds on averages over the posterior.
This order matters because no bound on the numerical oracle values
is assumed.

\subsection{Bounding the ratios before taking expectations}

Use the notation of \S\ref{sec:slabs}. At every installation keep
the current $q$-threshold values in the incumbent list, as well as
the other observations of \S\ref{sec:hidden}. Use the same additive
offset in the entire list. Put
\begin{align}
  A_s^\circ&=A_s+2l_n L_s,\qquad A^\circ=\sum_s A_s^\circ,\notag\\
  T_+&=W_{\bar D_+}(\widetilde g),\qquad
          T_+\le M\le PA(T_++J_+), \label{tilted:cap}\\
  \Theta&=B+B_{\rm sl}+g_0A_{\rm tot}+\kappa M .
                                                    \label{tilted:theta}
\end{align}
Here $B$ is given by \eqref{sparse:exposure}, $M$ by
Lemma~\ref{prices:base} and $\kappa$ by Lemma~\ref{slabs:comparison}.
Use dyadic $w,g_0,\kappa$ within the specified margins. Thus $\Theta$
is a measured nonnegative form, with rational coefficients selected
by the history. It is the \emph{same} form for every experiment
at this history.

Consider the reference order $\sigma_q$ and each deterministic
setting of one of the families in \S\S\ref{sec:angular}
and~\ref{sec:sparse}. Write $\langle\cdot\rangle$ for the average
over independent activations at that setting, or the identity
for the reference order. These are finite averages with public
weights. By \eqref{angular:paid}, \eqref{boost:aux},
\eqref{sparse:actual} and \eqref{sparse:exposure},
\begin{equation}\label{tilted:loss}
      \langle\ell(q,\pi)\rangle\le P B,\qquad
      J_+\le 2\Js\le P B .
\end{equation}

\begin{lemma}[A pointwise bound on the retained event]\label{tilted:finite}
If $\Theta=0$, the measured incumbent is an exact minimizer
on $G$ almost surely. For positive $\Theta$, the following have
bounded ratios to $\Theta$ on $G$ almost surely, with a common polynomial bound for the stated settings
\[
 \Gamma,\quad \langle\Delta_\pi\rangle,\quad
 \|\langle b^\pi\rangle\|_1,\quad
 \langle T_\pi\rangle,\quad \Js,\quad
 \langle\ell(q,\pi)\rangle .
\]
\end{lemma}
\begin{proof}
Every positive distance in $\bar D_+$ between distinct live
atoms or the dummy is at least $c/(n\rho^{10})$. Charging both
ends of a transport gives
$\|g\|_1\le Y_0=C n\rho^{10}M$.

Call $s$ exceptional if $\|b^{\sigma_q}|_s\|_1>A_s^\circ$.
The algorithm need not know this list.
By \eqref{slabs:norm1} each exceptional
slab has $m_s<U$ and the excess is at most
$2(U-m_s)\le2\Gamma$. There are at most $N_0$ by
\eqref{hidden:tail}. Crucially, $X$ is constant on every atom
of these slabs on $G$ by Lemma~\ref{hidden:filter}.

Write $x_C=X_{i_C}$ and $(\mathcal R a)_i=a_i-a_{i_C}$ for
$i\in C$. This operator vanishes on singletons. On $G$,
\begin{equation}\label{tilted:uniform}
 0\le\Gamma\le\Gamma+\Delta_{\sigma_q}
      =g\cdot(q-x)-b^{\sigma_q}\cdot\mathcal R X
      \le Y_0+A^\circ .
\end{equation}
Indeed the exceptional terms in the internal pairing are zero.
It follows as well that
$\|b^{\sigma_q}\|_1\le Y_0+A^\circ+2N_0\Gamma$.

At $\Theta=0$ both terms on the right vanish by their exact signs.
Then $\min f\le U\le\Fquot(q)$ gives the assertion, including
the original offset. At positive $\Theta$ the right side has a
polynomial ratio to $\Theta$. Now write
$\bar b=\langle b^\pi\rangle$.
By \eqref{angular:paid}, \eqref{sparse:paid} and the lifting
rule in Lemma~\ref{angular:average}, the change
$\bar b-b^{\sigma_q}$ is the mean of a signed pair with
absolute coefficient bounded by $P n\rho^{12}B$.
Consequently $\|\bar b\|_1$ has a polynomial ratio, and on
the surviving slabs we have the sharper bound
\begin{equation}\label{tilted:norm}
 \sum_s\|\bar b|_s\|_1\le A^\circ+2N_0\Gamma+P n\rho^{12}B
            \le P n\rho^{22}\Theta+2N_0\Gamma .
\end{equation}
For $\langle T_\pi\rangle$ use the bounded diameter on $g$
and \eqref{slabs:transport} on the change, with
\eqref{tilted:loss}. Finally,
$\Gamma+\langle\Delta_\pi\rangle=\Fquot(q)-\bar b\cdot X$,
where $\Fquot(q)=g\cdot q$.
\end{proof}

Assume $\Theta>0$ for the rest of this section. Recall that
$[D]=D/\Theta$ pointwise and $\Nav{D}=\E_G(D/\Theta)$. In
particular the scale is allowed to vary with the input.
The bound just proved lets us use the observation lists of
\S\ref{transfer:ratios}. The total mass in any one family divided
by $\Theta$ is bounded by a constant, and its $m$ in
\S\ref{sec:pressure} is at most $n^{10}$ by the mesh floors.
The corresponding slab mass is
$\lambda=[B_{\rm sl}]/w\le1/w$. All have oscillation at most
$\varpi$ on the current history. For clarity, the remaining
uses of the grid in \S\ref{transfer:ratios} are on completed
draws. The representative draw has normalized size at most
$P n\rho^{42}$ by its cap and the distance floor in the proof
of Corollary~\ref{exterior:sample}. The next two draws have
bounds $P n\rho^{22}$ and $P n\rho^{12}$, respectively, as
shown below. All lie in the specified range. The hidden slacks
themselves are never read.

\subsection{The information in one internal reading}

The only missing price term is the dependence on $X$ within
atoms. Suppose the following two tests each have expected drop
in $\mathcal V$ at most their allowance times $\rho^2/n$.

\paragraph{One reference slab.}
In the baseline order discard $b_s=b^{\sigma_q}|_s$ if
$\|b_s\|_1>2A_s^\circ$. The retained vector on the slabs has
an exact one-coordinate sample. Draw $s$ proportionally to
$A_s^\circ$. Read its sign bases at their actual prefixes.
If it is discarded, return zero. Otherwise give label $i$
probability $|(b_s)_i|/(2A_s^\circ)$ and return
$2A^\circ\sgn((b_s)_i)e_i$ when selected. Use the remaining
probability for zero. A zero total gives zero, and a slab with
zero weight has zero retained vector. The cost is $P k^4$ by
Lemma~\ref{hidden:sign}. After division by $\Theta$ the sample
has norm at most $2[A^\circ]\le P n\rho^{22}$.

Each discarded slab is exceptional. Its norm is at most
$4\Gamma$ by \eqref{slabs:norm1}. On $G$ we have
$\mathcal R X=0$ there, and
$\|\mathcal R p^G\|_\infty\le2k\tau_0$ by
\eqref{hidden:contrast} along tree paths.
Thus discarding costs at most $8N_0k\tau_0\Gamma$ in the
unnormalized pairing with $\mathcal R(p^G-X)$.

\paragraph{One exchange.}
For $\langle b^\pi\rangle-b^{\sigma_q}$ use the signed change
sample in \eqref{angular:paid} or \eqref{sparse:paid}.
At the selected adjacent exchange read the sign bases of
its two atoms before and after the swap. By
Lemma~\ref{hidden:sign} and Lemma~\ref{angular:average},
sampling the two changes with their actual prefixes gives an
unbiased lift with the same scalar. Restrict to the surviving
slabs since the other coordinates do not enter the pairing.
This test also costs $P k^4$, with normalized norm at most
$P n\rho^{12}[J_++\Js]\le P n\rho^{12}$. Zero exchange masses
require no reading.

\paragraph{Conditioning on the sample.}
For either normalized draw $Z$, use \eqref{transfer:proxy} on
$G$ with $W=\mathcal R(p^G-X)$, of norm at most two in
$\ell_\infty$. Given the recorded experiment, each contrast
changes by at most $2k\tau_0\omega$ by
Lemma~\ref{conditional:relative} and \eqref{hidden:contrast}.
Here $\eta\le P k^{26}/n$, so
$\E_G\omega\le P k^{13}/\sqrt n$. Hence
\[
 \left|\E_G[Z\cdot\mathcal R(p^G-X)]\right|
       \le 2\varpi+P n\rho^{22} k\tau_0\,k^{13}/\sqrt n
       =o(k^{-3}).
\]
All draws used measured affine masses and ratio coins. The only
decision about discarding is made for the sampled slab.
Adding both bounds and the cost of discarded slabs gives
\begin{equation}\label{tilted:internal}
 \left|\Nav{\langle b^\pi\rangle\cdot\mathcal R(p^G-X)}\right|
       \le k^{-3}+P(k^{16}/n)\Nav{\Gamma}.
\end{equation}

\subsection{Putting the two price estimates in one inequality}

\begin{lemma}[Uniform slack estimate]\label{tilted:slack}
At a live history with $\Theta>0$ suppose no experiment used here
has expected drop in $\mathcal V$ exceeding its allowance times
$\rho^2/n$. Uniformly over the reference order and all fixed settings in a measured family,
\begin{equation}\label{tilted:main}
 \begin{aligned}
 \Nav{\langle\Delta_\pi\rangle}+\tfrac14\Nav{g_0 A_{\rm tot}}
   +\tfrac14\kappa\Nav{\langle T_\pi\rangle}
   +\tfrac1{2k^4}\Nav{\Gamma}
   &\le P\Nav{B+B_{\rm sl}}+k^{-2}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Write $\sigma=k^{-4}$ and use $u_C=p^G_{i_C}-c_{i_C}$.
Add $\sigma$ times \eqref{slabs:identity} to
\eqref{slabs:reserve}. The unnormalized price term appearing with
coefficient $1+\sigma$ splits as
\begin{equation}\label{tilted:split}
 b^\pi\cdot(c+\widehat u-X)
       =g^\pi\cdot(p^G_{\rm rep}-x)
          +b^\pi\cdot\mathcal R(p^G-X)
          +b^\pi\cdot\mathcal R(c-p^G).
\end{equation}
Here $p^G_{\rm rep}$ is the vector of representative probabilities.
Average over activations \emph{before} bounding the last
term. That term and the midpoint error from
\eqref{slabs:identity} cost at most
\[
 O(k^{-19}/n+\sigma w)\sum_s\|\bar b|_s\|_1
       \le k^{-3}\Theta+o(\sigma)\Gamma
\]
by \eqref{updating:internal} and \eqref{tilted:norm}, since
$\sigma\rho^{32}=o(k^{-3})$. The other errors from the identity
cost at most
$\sigma(P\xi+O(\zeta n\rho^{10}))\langle T_\pi\rangle$,
whose coefficient is $o(\kappa)$.

Normalize and take expectations under $G$. Use
\eqref{tilted:loss} for the order losses. The representative
term costs at most $k^{-3}$ by Corollary~\ref{exterior:sample}.
For the second term use \eqref{tilted:internal}, whose coefficient
of $\Nav{\Gamma}$ is $o(\sigma)$. Absorb these terms and drop
the extra $\sigma\Nav{\langle\Delta_\pi\rangle}$ on the left.
This proves \eqref{tilted:main}.
\end{proof}

\section{Progress, stopping and the number of queries}\label{sec:closing}

We combine the tests at one history before giving the procedure
over successive histories. A \emph{profitable test} of allowance
$Q'$ has ordinary expected decrease in $\mathcal V$ strictly
greater than $Q'\rho^2/n$, holding the current records fixed.
The allowance bounds the number of calls on every outcome.
We allow $1\le Q'\le n^2$ integral, more than needed for
the individual tests.

\begin{lemma}[Progress at a live history]\label{closing:progress}
Consider a live history at entry to the decision step, after
all checks and repairs are complete. If the records are valid and
$\Theta>0$, there is a profitable test from the finite lists of
\S\ref{sec:transfer}.
\end{lemma}
\begin{proof}
Assume otherwise. The non-strict gain bounds then apply also to
our mixtures of experiments, by averaging over the independent
random choices. Use
\[
 \Lambda=\max\big\{n^{-20},\ \max \Nav{\langle\Delta_\pi\rangle}\big\}
\]
in the notation of \S\ref{sec:tilted}. Take the inner maximum over
all measured families with every deterministic setting of the
allowed orders and insertions, and include $\sigma_q$ itself.
In each term first average over activations on each input, then
take the posterior mean. The maximum comes last. There are only
finitely many orders, and Lemma~\ref{tilted:finite} bounds each
term without a gain hypothesis. Thus \eqref{pressure:budget}
holds by definition, with the same underlying lift on every window.

We derive two inequalities at this one history. The price probes
use the measured caps and loss bounds \eqref{tilted:loss}. Their
proof does not use \eqref{pressure:bound}. Lemma~\ref{tilted:slack}
gives
\begin{equation}\label{closing:upper}
       \Lambda\le P\Nav{B+B_{\rm sl}}+k^{-2}.
\end{equation}

Independently, apply the cell probes with $\Lambda$ still unknown.
The matching hypothesis of Lemma~\ref{pressure:clock} holds by
Lemma~\ref{conditional:matching}, and its relative estimate
follows from Lemma~\ref{conditional:relative} at the fresh cell
experiment. The numerical and mixed-atom hypotheses have been
checked in \S\S\ref{sec:angular} and \ref{sec:sparse}. Use
\eqref{angular:exposures}, \eqref{angular:pressure},
\eqref{sparse:exposure}, \eqref{sparse:pressure} and
\eqref{slabs:local}. The counts of families are polylogarithmic.
We obtain
\begin{align*}
 \Nav{B_{\rm sl}}&\le O(\rho^{10}/k^8)\Lambda,\\
 \Nav{\Jb}&\le P\rho^{-4}\Lambda+P\rho^{-10}\Nav{B_{\rm sl}},\\
 \Nav{B}&\le \Nav{\Jb}+P\rho^{-1/4}\Lambda .
\end{align*}
The first estimate uses $L_n k^5$ calls, absorbing its
$O(\varpi)$ error in the floor on $\Lambda$. The other estimates
use fresh cell experiments at their own smaller allowances.
The expectation of the maximum in \eqref{angular:exposures} is
bounded by the sum of the expectations. Hence
$\Nav{B+B_{\rm sl}}\le P\rho^{-1/4}\Lambda$.
The product of the two coefficients is $P\rho^{-1/4}=o(1)$.
Substituting in \eqref{closing:upper} now gives $\Lambda\le 2k^{-2}$.

Apply \eqref{tilted:main} at $\sigma_q$, retaining the other
nonnegative terms. Since $T_+\le T_{\sigma_q}$, we get
\[
       \Nav{g_0 A_{\rm tot}}+\kappa\Nav{T_+}\le O(k^{-2}).
\]
By \eqref{tilted:cap}, \eqref{tilted:loss} and $A\asymp\rho^2$,
$\kappa\Nav{M}\le PAk^{-2}=o(1)$. But \eqref{tilted:theta} gives
\[
  1=\Nav{\Theta}=\Nav{B+B_{\rm sl}}
                    +\Nav{g_0 A_{\rm tot}}+\kappa\Nav{M},
\]
a contradiction for large $n$. The strategy can take the first
profitable test in a fixed ordering. It need never evaluate
$\Lambda$.
\end{proof}

\subsection{The algorithm for a finite prior}

Fix a finite prior. Use a charged horizon of
\[
                  d_n=\ceil{n^2/\rho}.
\]
For a profitable test charge its whole selected allowance.
For other operations charge one unit per fresh query.
Add one unit at each epoch start, first installation, reset
and low-support installation, including replacements. Group
simultaneous changes into a single batch. Other checks on public
data alone are free.
The procedure retains the best set actually queried, starting with
the empty and full sets. Use original values for these comparisons,
restoring any offsets used in minor computations.

\begin{enumerate}
\item \textbf{Ordinary checks.}
Update the permanent graphs of \S\ref{sec:potentials} on the
original labels. At birth enforce Lemma~\ref{conditional:birth}
including the fixed-bit registrations. Apply the permanent
identifications of \S\ref{sec:geometry}. After any virtual
observation revisit the checks. If no label is free, return the
solution of the permanent restriction. During an epoch update
the matchings and support lists of \S\ref{sec:geometry}. A new
permanent identification, a relative expiration or a support
cap ends that epoch. Discard its conditional restrictions.
Keep all permanent data and the incumbent.

\item \textbf{Birth.}
With the ordinary checks stable, freeze $p^0,d^0$ and form the
slabs and atoms. Start $G$ at the whole space. Measure the slab
endpoints and widths and sample the exact slab minima as in
\S\ref{sec:hidden}. Impose the calibration and tail guarantees
virtually. Return to the ordinary checks. As long as the epoch
continues, run any profitable single-slab experiment of
\eqref{hidden:cost}, checking again after each. At the first
visit with none, make the exclusion of Lemma~\ref{hidden:filter}
once. The first check of a new epoch always goes through this
birth procedure.

\item \textbf{Conditional checks.}
On every entry, including the return from a batch of observations,
end the epoch if $\Prb(G^c)>\rej$. The posterior can cross this
cap even when the predicate $G$ has not changed. Check it before
dividing by $\Prb(G)$. Maintain the cover, identifications and matching
tests in \S\ref{sec:conditional}. After every change to $G$ keep
its new flag in the records of $\mathcal V$, update the cover
and recheck the cap, including on the final change. Repeat to
stability before using a conditional estimate. These operations
use only the prior and public record. They never learn the
actual flag. If all labels are
fixed on $G$, return the corresponding expanded set.

\item \textbf{Measurements.}
Apply the marking and exposure rules of \S\ref{sec:updating}.
End the epoch if the mark cap is exceeded. At the first visit initialize
the center, the frozen distances, the fields and all price records
of \S\S\ref{sec:boost}--\ref{sec:sparse}. Include every current
$q$-threshold value in the incumbent list. Thereafter reset at a
new mark, a high-support addition or a probability trigger from
\eqref{updating:stored}. Use the prescribed repairs. A new
low-support bundle needs only its own installation and leaves the
other keys unchanged. Compare reused records directly to their
installation data. A change of incumbent alone requires no repair.

Finish each prescribed batch at its starting geometry. Record
independent discrete choices, ratio-coin outcomes and all listed
signs on measured entries. Impose calibration successes virtually
and return to the ordinary and conditional checks before relying
on the batch. Charge it in full even if immediately invalidated.
If the posterior changes without triggering a repair, keep the
records.

\item \textbf{Decision.}
With current records, test the sign of $\Theta$. If zero, return
the incumbent. Otherwise take a profitable test by
Lemma~\ref{closing:progress}, record the observations and restart
the checks within the same epoch. At expiration return to the
ordinary checks for a new birth.
\end{enumerate}

Virtual observations are implemented by following the success
branch with the corresponding posterior. In the analysis reveal
the virtual bit and stop on its failure. These paths agree until
the first failure. In either process a history with undefined
conditioning or an impossible choice can return a default answer.
Queries on any restriction always use the true expanded subsets,
even if a hidden equality fails on the underlying table.

\paragraph{The last batch.}
Post the charge for a batch at its end, before checking for
failures or starting another batch. Stop when the posted charges
reach $d_n$. In addition, the implementation stops before a query
would exceed $d_n$ actual calls. At either cutoff return the
fixed set $\varnothing$. We count both cutoffs as failures.
For accounting only, finish any batch in progress at the cutoff.
Couple the two runs on the same table and random choices.
Reveal each independent choice when
used, and for a ratio coin reveal only its outcome. The histories
agree up to a virtual failure or a cutoff. If a query would exceed
the cap, the completed batch takes the charge to at least $d_n$.
Every clean return below that charge therefore survives the cutoff.

In particular, for each profitable test, including a single-slab
test at birth, begin an interval just after the current checks.
End it with the full test transcript, before posting the charge,
changing any record or performing another check. Even the last such interval therefore
has exactly the law used in the profitability calculation at its
start. These intervals are disjoint. No conditioning on staying
below the horizon enters that calculation.

The last batch has polynomial length in queries and observation
rounds. We can also cap the number of administrative rounds
that change records or posteriors at a polynomial. Recording the complete vector of
listed signs after a query is one observation, even if many
arithmetic operations are required. Each epoch start, measurement
batch and test costs at least one unit. Permanent lists only grow. Conditional checks at fixed
public information terminate by Lemma~\ref{conditional:matching}
and there are only polynomially many marks, supports and
identifications per epoch. A check with no trigger and current
records proceeds to the decision. Thus the number of observations has a deterministic polynomial
bound, independent of any expected charge estimate. There is
no restriction on the computation of posteriors or the search
for a test.

\paragraph{Why a policy exists.}
For fixed $n$ the preceding bounds give a finite tree of possible
records. Use the lists of \S\ref{sec:transfer} for all settings,
then fix the prior. Construct a policy from the root outwards.
At each reached record the likelihood formula of
\S\ref{sec:transfer} determines the weights on the prior rows.
Evaluate a virtual predicate separately on each row and continue
with the rows satisfying it. If their total weight is zero, use
the default answer. A change of $G$ only tags rows. It does not
reveal a bit or remove rows from the ordinary law.

At a decision with positive weight, every row still possible
under the virtual successes satisfies the calibration requirements.
The geometric choices use the weights and the record.
If an experiment is needed, its gain can be defined by
summing over these rows and its possible transcripts, without
assigning any subsequent action. Lemma~\ref{closing:progress}
guarantees a choice from the finite list at positive scale.
Earlier, the birth rule also specifies what to do if no slab
experiment qualifies. This defines the next action without
assuming a successful continuation. Give any unused branches
the default answer. Independent finite choices may be sampled
in advance, one per node, and disclosed only as used.
Exact comparisons of gains are only used to prove existence
for the prior. The tree search in Lemma~\ref{transfer:tree}
does not perform them.

\subsection{Query count}

Let $N_{\rm ep}$ be the expected number of starts in this stopped
process. Recall $\mathcal B=\E\sum_e\delta_e$. Count ordinary
expirations by Lemma~\ref{geometry:ordinary}, rejections by
$\mathcal B/\rej$ and mark caps by \eqref{updating:starts}.
Before any bound on $\mathcal B$ this gives
\[
 N_{\rm ep}\le
 L_n\left(n\rho^{3/4}+\mathcal B/\rej+
                n\rho^2/k^{10}+n\mathcal B/k^{40}\right)
       \le L_n(n\rho^{3/4}+\mathcal B/\rej).
\]
This proves \eqref{hidden:assume} on the capped process. In
particular the mark count used here precedes the reset count
in \eqref{updating:global}. On the same process the per-epoch
estimate of Lemma~\ref{hidden:filter} gives
\[
 \mathcal B\le (Pk^{16}/n)N_{\rm ep}
       \le L_n\big(k^{16}\rho^{3/4}+k^{-4}\mathcal B\big).
\]
Both unknowns are finite by the horizon. Since $L_n k^{-4}=o(1)$,
we obtain \eqref{hidden:budget}, namely $\mathcal B\le k^{17}$
and $N_{\rm ep}\le L_n n\rho^{3/4}$. Only now use
\eqref{updating:global} to bound resets and repairs.

In particular $\mathcal B/\rej\le n/k^3$. The total expected
charge for all profitable tests, including the single-slab tests,
is bounded by the budget in Lemma~\ref{conditional:budget} divided
by $\rho^2/n$.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Charge & Accounting unit & Expected total up to $L_n$\\
\midrule
Profitable tests & gain at rate $\rho^2/n$ & $n^2/\rho^2$\\
Initial measurements & $n/\rho^2$ per epoch & $n^2/\rho^{5/4}$\\
Low-support additions & per installed member & $n^2/k^7$\\
Resets and repairs & $n k^{82}$ expected resets & $n^{1.85}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Initial measurements.}
The endpoints, widths and sample of exact minima cost
$P n/\rho^{10}+O(n/k^2)$ per start. The first center has
$Q\le P n/\rho^{10}$ occupied positions. This already allows
the changes before the first installation. Use
$P(QA^2+n/A)$ for the base fields by Lemma~\ref{angular:base},
$P(Q+n/A)$ for Lemma~\ref{prices:base}, and $P Q$ for the
common sparse records and all thresholds. High supports have
at most $P k^{60}$ members. These charges sum to at most
$P n/\rho^2$ since $A\asymp\rho^2$.

\paragraph{Later measurements.}
Low-support installations including replacements cost $P$ per
member by \S\ref{sparse:cost}. Use Lemma~\ref{geometry:ordinary}
for their count. At a reset, changing the primary records costs
$P k^{70}n^{.51}$ by \eqref{angular:update}. The price records
cost $P k^{112}\rho^{12}$ by \eqref{prices:local-cost}.
The $q$ thresholds obey this latter bound too. Trace each
changed position in steps of $\zeta$, including both endpoints
and pins to fixed bits. Outside the trace the original prefix
sets agree. Reread the offset once if needed. High supports
can be installed afresh. The largest charge per reset is the
bound $P k^{92}n^{2/3}\rho^{12}$ for the sparse repairs in
\S\ref{sparse:cost}. Multiplying by $n k^{82}$ gives at most
$L_n n^{5/3} k^{174}\rho^{12}\le L_n n^{1.85}$.

These counts include the last batch and absorb the administrative
units. For any fixed confidence exponent $C$ the number of
realized calibration trials is at most $c(C)n^a\log^{b(C)}(2n)$,
where $a$ is independent of $C$. In particular the large bucket
ranges in \S\ref{sec:pilot} specify random choices. Only the
logarithm of their size enters the repetition counts. Choose
$C>a+3$ before fixing the observation lists, using higher
precision inside a trial where needed. Conditional on the input
and previous history,
apply the specified failure bound at each fresh trial, charging
a reused calibration when created. Thus the combined probability
of a calibration or sample failure is $o(1)$.

\begin{theorem}[Proposed query bound]\label{closing:result}
With unrestricted auxiliary computation, for all sufficiently
large $n$ there is a randomized procedure making at most
$\ceil{n^{2-1/1000000}}$ value queries that returns a minimizing
set of an arbitrary real submodular function on $n$ elements
with probability at least $2/3$ on each input.
\end{theorem}
\begin{proof}
The expected charged total through the stopped accounting above is
at most $L_n n^2/\rho^{5/4}$. The probability of a budget stop is
therefore at most $L_n\rho^{-1/4}=o(1)$. Ordinary identification
failures cost at most $1/\rho$, and the matching and fixed-bit
failures in Lemma~\ref{conditional:birth} cost $o(1)$.
Include the virtual calibration failures just bounded. At a live return with every bit fixed on $G$, or with
$\Theta=0$ by Lemma~\ref{tilted:finite}, the conditional
probability of error is at most $\rej$. Conditioning at
the single return time suffices. Any other successful restriction
with no free labels gives an exact minimizer. By
Lemma~\ref{closing:progress} there is no other nonterminal
obstruction. The procedure on the recorded history thus has average
success $1-o(1)$ under the given prior, with the hard query cap.

For sufficiently large $n$ this probability exceeds $4/5$.
All measured actions belong to the finite lists of
\S\ref{sec:transfer}. There are finitely many query addresses,
grid settings, order choices, signs and ratio coins at fixed $n$.
The test bound per visit and the charged horizon give a common
bound on the total number of coins, including on default paths.
Lemma~\ref{transfer:tree} now yields a single dyadic mixture with
the stated guarantee. For the finite initial range, reading the
entire table preserves the asymptotic bound.
\end{proof}

\clearpage
\appendix
\section{Construction time and cost per run}\label{sec:compile}

Theorem~\ref{closing:result} bounds oracle calls. For a separate
bound on computation, we can build a library of trees once for
each $n$. The following estimate is an upper bound for this
implementation. It leaves a large gap to a polynomial-time
algorithm.

\begin{proposition}\label{compile:result}
There is an implementation with $2^{2^{O(n)}}$ bit operations
of preprocessing, independent of the input table. The library
uses at most $2^{n^{O(1)}}$ bits. With random access to it, a run
uses polynomially many random bits and exact arithmetic operations
and comparisons, in addition to the stated value queries. The
comparisons are signs of integer affine forms with polynomial-bit
coefficients on answers received so far.
\end{proposition}

\begin{proof}
We give the size and search arguments separately. Online operation
counts refer to exact real arithmetic. For arbitrary reals there
is no bit bound on a value returned by the oracle.

\paragraph{Comparisons on one path.}
After rounding the ratio coins as in Lemma~\ref{transfer:tree},
all the required comparisons can use integer affine forms with
at most $b=n^{O(1)}$ bits per coefficient. Here are the details
behind this uniform bound.
\begin{itemize}
\item Subsets and orders enter through indices. The comparisons
in Lemma~\ref{basics:centerpoint} sum at most $n$ differences,
even if the candidate family is exponential. The center used
there determines only an order. The sign bases and the residual
minimizations use differences of these minima and subset sums.
\item All measured grids, dyadic factors and rounded activations
in \S\S\ref{sec:pilot} and~\ref{sec:boost}--\ref{sec:sparse}
can use $O(\log(2n))$ bits per primitive multiplier. The same
holds for lengths of profile pieces on the grids. Unrounded
geometric parameters choose discrete actions. If a rounded
transport norm is checked, the vertices in its dual have
polynomial bit size by Cramer's rule in at most $n+1$ variables.
\item On a branch, caps, samples and sums use polynomially many
additions and multiplications by these fixed rationals. The
mixture calculation in \S\ref{sec:pilot} cancels the measured
denominators. For a chosen expression, a common denominator
divides the product of the fixed denominators over its arithmetic
steps. Absolute sizes of its coefficients grow by at most a
polynomial number of bits as well. Taking a maximum selects a
branch. The bounded normalized readings in
\S\S\ref{sec:exterior}--\ref{sec:tilted} and the total $m$ in \S\ref{sec:pressure} require only
inverse-polynomial grid precision. Each selection in our probes
is from a list of polynomial length and all repetitions are capped.
Fix a polynomial allowance of ratio coins per test covering these
probes \emph{before} searching for a profitable policy, restricting
the search to this allowance. The polynomial horizon then gives
a polynomial bound on the total number $H$ of ratio coins. The
extra comparisons for rounding them also fit the bit bound.
\end{itemize}
This argument concerns the coefficients of operations on replies.
Probabilities used to plan a policy for a given finite prior can
have arbitrary precision.

Keep only distinct addresses, reusing earlier answers. In
dimension $d\le d_n+1$,
including a constant coordinate, there are at most
$2^{O(db)}$ possible normals for a given list of entries.
The comparison-tree bound of Kane, Lovett and
Moran~\cite[Corollary 1.9]{KLM} determines all their signs in
$O(d^2 b\log(d\,2^b))$ tests, using normals or
differences of normals. The distinction between a negative, zero
and positive value is preserved. Do this after each new query.
Once the random tape is fixed, the signs determine the next query
or answer. We have thus shown that for every finite prior there
exists a deterministic tree of total depth at most $h=n^{O(1)}$
with weighted error at most $1/4$, using at most $d_n$ oracle
calls per path. Increasing $b$ by one covers differences of normals.

\paragraph{A finite set of inputs for the search.}
Consider all tests of the resulting bit bound on any at most
$d_n$ table entries, including pairwise value comparisons.
Every realizable sign pattern on submodular tables has a rational
witness with at most $2^{O(n)}$ bits per entry. Indeed homogenize
all constraints in $D=2^n$ table variables by appending a positive
coordinate $x_0$. Include the submodularity inequalities. Bound
all coordinates in absolute value by one and require $x_0$ and
all strict slacks to be at least a common $\lambda\ge0$.
Rescaling a witness gives some $\lambda>0$. At a vertex maximizing
$\lambda$, Cramer's rule and the determinant bound give
$O(D(b+\log D))$ bits. Divide by $x_0$. Each resulting entry
is a ratio of two integer determinants of size $D+2$ whose
entries have absolute value at most $2^{b+2}$. Thus
$(D+2)(b+\ceil{\log_2(D+2)}+5)$ bits per numerator and
denominator suffice, including signs. This also handles ties.

Enumerate all submodular rational tables within this bound, allowing
repetitions. The number $m$ is at most $2^{2^{O(n)}}$. Use
the doubling rule of Lemma~\ref{transfer:tree}, with the least
power of two satisfying $(128/125)^k>m^3$. This gives
$k=O(1+\log m)$ trees. Agreement on the above tests preserves
the path and the optimality of its answer, so the guarantee
extends to every real input.

\paragraph{Finding a tree in each round.}
At a history of length at most $h$ minimize the weight of
mistakes on the consistent tables. One can output any set, ask
a supported sign question and add the three child minima, or
query a fresh address if the allowance permits. In the last case
append its address to the list of available entries. Subsequent
branches use only signs. At depth $h$ only output actions are
allowed. The finite-prior conclusion above bounds the minimum
at the root. No construction of a posterior policy is required.

There are at most $2^{n^{O(1)}}$ such histories and actions, since each
action has polynomial description length. At any leaf one can
scan the input enumeration, recomputing weights by evaluating
previous trees. Weights and their sums have $O(k+\log m)$ bits.
Each tree has at most $3^{h+1}$ nodes. These bounds give the
asserted time and library size.

One need not know the threshold for sufficiently large $n$.
Try $b=h=n^t$ for $t=1,\ldots,n$, restarting the construction
with the corresponding witness bound. Abandon a trial if
any round lacks a tree of weighted error at most $1/4$.
Accept the first completed library. If all trials fail, read
the table directly. Every trial is finite. For all large $n$
a fixed $t$ suffices by the bounds above, so this convention
preserves both estimates.
For execution, a uniform random index uses $\log_2 k$ bits and
each step follows one pointer of polynomial bit length.
\end{proof}

\clearpage
\phantomsection

\end{document}